\documentclass[12pt,oneside,openany]{book}
\usepackage[paperwidth=6.35in,paperheight=8.5in,inner=.74in,outer=.74in,top=.83in,bottom=.78in,headheight=16pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,array,tikz,fancyhdr}
\definecolor{sea}{HTML}{006C70}
\definecolor{rust}{HTML}{AD4825}
\definecolor{navy}{HTML}{15334B}
\usepackage[colorlinks,allcolors=sea,hypertexnames=false,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Ayu Tukimiya},pdftitle={Reflected Diffusion Limits and Sharp Mixing Times on Integer Fibers}}
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\N}{\mathbb Z_{\ge0}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathcal E}
\newcommand{\V}{\operatorname{Var}}
\newcommand{\D}{\operatorname{diam}}
\newcommand{\tv}{\mathrm{TV}}
\newcommand{\mix}{t_{\mathrm{mix}}}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert #1\rVert_\infty}

\newcommand{\fig}[2]{\begin{center}\begin{minipage}{\linewidth}\centering #1\par\smallskip\begin{minipage}{.97\linewidth}\small\color{navy}\refstepcounter{figure}\textbf{Figure \thefigure.} #2\end{minipage}\end{minipage}\end{center}}
\newcommand{\tab}[2]{\begin{center}\begin{minipage}{\linewidth}\centering \small\renewcommand{\arraystretch}{1.2}#1\par\smallskip\begin{minipage}{.97\linewidth}\refstepcounter{table}\textbf{Table \thetable.} #2\end{minipage}\end{minipage}\end{center}}
\makeatletter
\let\originalchapterhead\@makechapterhead
\newcommand{\division}[2]{%
  \clearpage\refstepcounter{part}\phantomsection
  \addcontentsline{toc}{part}{Part #1. #2}%
  \def\@makechapterhead##1{%
    {\noindent\color{sea}\large\bfseries Part #1\quad #2\par\smallskip
    \hrule\vspace{16pt}}
    {\noindent\large\bfseries Chapter \thechapter\par\medskip
    \raggedright\noindent\huge\bfseries ##1\par\bigskip}
    \global\let\@makechapterhead\originalchapterhead}}
\renewcommand*\l@part[2]{\par\vskip3pt{\noindent\color{sea}\bfseries #1\par}\nobreak}
\makeatother
\newcommand{\B}{\mathcal B_k}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\op}{o_{\mathbb P}}
\newcommand{\Op}{O_{\mathbb P}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\vol}{\operatorname{vol}}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\cL}{\mathcal L}
\newcommand{\J}{\mathbf J}

\newcommand{\XX}{\mathcal X}
\newcommand{\flathead}[1]{\par\medskip\noindent\textbf{\color{sea}#1}\quad}
\newcommand{\citeproof}[1]{\par\smallskip\noindent{\small\color{sea}Proof in Chapter~\ref{#1}.}\par}

\colorlet{ink}{navy}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\para}[1]{\par\medskip\noindent{\color{ink}\bfseries #1}\quad}

\newcommand{\cB}{\mathcal B}

\usepackage{listings}
\begin{document}
\raggedbottom
\begin{center}
{\Large\bfseries\color{ink}Reflected Diffusion Limits and\\Sharp Mixing Times on Integer Fibers\par}
\medskip Ayu Tukimiya
\end{center}
\noindent\textbf{Abstract.} 
A sequence of integer fibers can collapse to a single interval while its mixing time has several distinct leading constants. For connected walks with a fixed integer matrix and fixed symmetric moves, we identify the effective diffusion on each positive-dimensional limiting polytope along the specified subsequences. A finite minimization uses the joint projection onto bounded coordinates. Diverging transverse widths may grow at unrelated rates. We relate the resulting reflected heat flow to the worst-case mixing time, including accuracies that tend to zero.

\section*{How to read the results}
Chapter 1 gives a two-layer example. Chapter 4 gives the general formula. The end of Part I compares the leading times for tables with different margins. Part II proves the geometric estimates, limit theorems and model comparisons in that order. Readers interested in fixed dimension may stop before the study of growing squares.

\para{Sources.} The uniform bounds and width calculations adapt the author's companion work \cite{fib}. The square heat flow and its direct lattice approximation adapt \cite{birk}. The appendices give clock conversions, reproducible calculations and a guide to the proofs.

\para{Formal verification.} \hyperref[sec:lean-results]{Section~\ref*{sec:lean-results}} describes the Lean proofs of Theorems~A, B and~C and selected applications. The \href{https://github.com/satoof2/reflected-diffusion-integer-fibers/blob/main/lean/THEOREMS.md}{theorem index on GitHub} links the results to the proofs.

\begingroup
\small\linespread{1.0}\selectfont
\makeatletter
\renewcommand*\l@chapter{\@dottedtocline{0}{0pt}{2.2em}}
\makeatother
\tableofcontents
\endgroup
\division{I}{Results and applications}
\chapter{One interval, two speeds}
Consider nonnegative integer solutions of
\[
 j+j'=L,\qquad 2x+y=L,\qquad y+z=2.
\]
Write $a=(y-(L\bmod 2))/2$. In coordinates $(j,a)$ propose each sign of $(1,0),(0,1),(1,1)$ with probability $1/12$. Hold with the remaining probability and reject infeasible proposals. Every proposal costs one step. The stationary law is uniform.
\begin{center}
\begin{tikzpicture}[x=.69cm,y=.56cm]
\foreach \i in {0,...,6}{
 \foreach \b in {0,1}{\fill[ink] (\i,\b) circle (2pt);}
 \fill[ink] (\i+9,0) circle (2pt);
 \draw[sea] (\i,0)--(\i,1);
}
\foreach \i in {0,...,5}{
 \draw[ink] (\i,0)--(\i+1,0) (\i,1)--(\i+1,1) (\i+9,0)--(\i+10,0);
 \draw[sea] (\i,0)--(\i+1,1);
}
\node at (3,1.75){\small Even $L$};
\node at (12,1.75){\small Odd $L$};
\foreach \i in {0,9}{\draw[->] (\i+3,-.35)--(\i+3,-1.1);
\draw[very thick,sea] (\i,-1.45)--(\i+6,-1.45);}
\node at (3,-2.15){\small $[0,1]$, speed $5/48$};
\node at (12,-2.15){\small $[0,1]$, speed $1/12$};
\end{tikzpicture}

{\small\emph{Figure 1.1.} Local edges are shown schematically. Both layers project onto the same interval.}
\end{center}
For odd $L$ only $y=1$ occurs. For even $L$ the two values $0,2$ allow diagonal steps. The range of $j/L$ approaches the same interval in both cases. At any fixed accuracy the leading coefficient of the mixing time is $25\%$ larger for odd $L$. Which information about the integer constraints survives the collapse?
\chapter{How reflected diffusion enters the problem}
\para{From conditional sampling to a time scale.}
Diaconis and Sturmfels \cite[Section 2.3]{ds} study moves preserving sufficient statistics. A Markov basis connects every fiber. Here connectivity is needed only for the sequence under study, and the target gives equal weight to each integer point. In particular, conditioning a Poisson model on its margins generally gives a different target.

Windisch \cite{win} studies limitations of fixed moves on dilates. For fixed matrices and moves, the uniform geometry estimates in \cite{fib} give worst-case mixing of order $D_L^2\log(1/\eps)$ for $0<\eps\le 1/4$, for sufficiently large maximum coordinate range $D_L$. In Figure 1.1 both sequences have $D_L=L$ for large $L$. An order estimate allows both constants. To distinguish them we need the speed of motion on the interval.

\para{A classical example on an integer fiber.}
For $A=(1,\ldots,1)$, a state records how $L$ particles occupy a fixed number of sites. At a nonempty site a clock of constant rate can send one particle to a neighbor. The increment is $e_j-e_i$. This is the constant-rate zero-range process, also realized by a closed queueing network. In the balanced setting, the diffusion approximations of Chen and Mandelbaum \cite{cm} lead to reflected motion on a simplex. For the zero-range connection see also \cite{zr}. With symmetric rates each legal transfer has an equally likely reverse. For equal rates on the directed edges, a Poisson clock that also counts unsuccessful attempts embeds the proposal chain in continuous time.

This example already exhibits reflection on a scaled integer constraint set. The new question arises when some coordinates disappear in the scaling. A move in one of those coordinates can also displace a particle in a direction that survives.

\para{From a local proposal to a Neumann operator.}
Diaconis, Lebeau and Michel \cite[Theorems 2.1 and 3.1]{dlm} choose a direction from a finite list and a displacement uniformly on a short real interval. They relate the low spectrum on a fixed real polytope to a directional Neumann operator. For a fixed lattice step $g$ and its reverse, each proposed with probability $p$, the corresponding interior calculation is
\[
 L^2p\{f(x+g/L)+f(x-g/L)-2f(x)\}
 \longrightarrow p\,g^\top\nabla^2 f(x)g .
\]
In a full-dimensional interior one can sum this expression over the directions. In Figure 1.1 a diagonal proposal can be rejected even halfway along the interval. The layer occupied before the proposal matters. The next step is to compute the cost of moving through those layers.
\chapter{What a shrinking cross-section retains}
\para{The correction in the two-layer walk.}
Measure horizontal displacement by $j+\phi(a)$. The correction disappears after division by $L$, but its difference across an edge changes the squared increment. Put $t=\phi(1)-\phi(0)$. Each horizontal edge contributes one, the vertical edge contributes $t^2$, and the diagonal edge contributes $(1+t)^2$. Counting one orientation per edge and averaging over the two layers gives
\[
 C_{\rm even}=\frac{1}{24}\min_{t\in\R}\{2+t^2+(1+t)^2\}
 =\frac5{48},\qquad C_{\rm odd}=\frac1{12}.
\]
The minimizer $t=-1/2$ divides the displacement between the two kinds of interlayer moves. Setting the correction to zero would give $1/8$ on the even subsequence. For the unit interval with generator $\partial_x^2$, write $H(\eps)$ for the worst-case total variation mixing time. The two limits of $T_L(\eps)/L^2$ are $48H(\eps)/5$ and $12H(\eps)$.

\para{Which parts of the calculation generalize?}
The minimization is a cell problem. Donovan and Rathinam \cite[Theorems 6.5--6.6]{dr} give a variational formulation for symmetric walks on periodic graphs. Braides and D'Elia \cite[Theorem 6.1]{bd} derive a continuum energy on a lower-dimensional domain for periodic discrete structures with a fixed finite transverse cell. These results explain why the corrected increment is a natural quantity to minimize.

For an integer fiber the number of layers can itself tend to infinity. Several transverse widths can have unrelated growth rates. Even when all interior columns have the same cross-section, columns near a face may be incomplete. Applying a fixed-cell limit separately at each width would require control uniform in that width.

\para{The role of the fixed matrix.}
The same inequalities describe every cross-section, with only their offsets changing. After choosing lattice coordinates along the limiting span, all transverse labels occur together over compact subsets of the relative interior for large $L$. Among the disappearing directions, those with diverging width allow translates of any fixed finite pattern throughout almost all of the section. The bounded coordinates retain a finite list of jointly feasible values.

This distinction leads to two kinds of unknowns in the limiting energy. A linear functional absorbs displacements in the diverging directions. A function on the finite list corrects the remaining jumps. Only the second part has to remember congruences such as the parity in Figure 1.1.

\chapter{The effective diffusion and its mixing time}
\para{The walk.}
Fix an integer matrix $A$ with $n$ columns. Let $F_L=\{z\in\Z_{\ge0}^n:Az=b_L\}$ be finite and nonempty. Choose a fixed set $\mathcal B$ of $s\ge1$ nonzero integer kernel vectors, one per sign pair. Propose each signed move with probability $p=1/(4s)$ under the holding and rejection convention of Chapter 1. Assume connectivity on each $F_L$. Let $P_L$ be the transition matrix and $\mu_L$ the uniform law.

Let $L\to\infty$. Choose $z_L^0\in F_L$ so that $(F_L-z_L^0)/L$ converges in Hausdorff distance to a compact set $K$ containing at least two distinct points. Put $V=\operatorname{span} K$ with the inherited Euclidean metric. The fixed-matrix geometry yields a convex polytope $K$ with nonempty interior in $V$. Write $X_Lz$ for the nearest point in $K$ to $(z-z_L^0)/L$.

\para{Theorem A. Classification of the effective matrix.}
Pass to a subsequence on which each coordinate maximum $\max_{z\in F_L} z_i$ stays bounded or tends to infinity. Let $H$ index the bounded maxima and suppose the joint projection of $F_L$ onto $H$ is a fixed set $Y$ up to translation. Every sequence admits such a subsequence. For $v\in V$ the effective matrix $C$ on $V$ is positive definite and satisfies
\[
\boxed{\displaystyle
 v^\top Cv=\frac{p}{|Y|}
 \min_{\substack{\lambda\in\R^n,\ \Pi_V\lambda=v\\ f:Y\to\R}}
 \sum_{g\in\mathcal B}\;
 \sum_{\substack{y\in Y\\y+g_H\in Y}}
 \big(\lambda^\top g+f(y+g_H)-f(y)\big)^2 .}
\]
Here $\Pi_V$ is orthogonal projection. The empty coordinate projection is a singleton. Edges with $g_H=0$ still contribute. In particular, the relative rates of growth of diverging transverse widths do not enter the formula. Different bounded projections may give the same matrix.

\para{Theorem B. Heat flow and worst-case mixing.}
On this subsequence let $q_t$ be the heat kernel relative to normalized volume $\nu$ on $K$ for $\operatorname{div}_V(C\nabla_V)$ with conormal reflection. For every $b>0$,
\[
 \sup_{t\ge b}\max_{z,w\in F_L}
 \left||F_L|P_L^{\lfloor tL^2\rfloor}(z,w)-q_t(X_Lz,X_Lw)\right|\longrightarrow0.
\]
Write $T_L$ and $\tau_C$ for the worst-case mixing times of the walk and heat flow, each measured in total variation from its own stationary law. For every fixed $0<\eps_0<1$,
\[
 \sup_{0<\eps\le\eps_0}
 \left|\frac{T_L(\eps)}{L^2\tau_C(\eps)}-1\right|\longrightarrow0 .
\]

\chapter{From energy to worst-case mixing}
\para{Why a path limit alone leaves a gap.}
The measures on a finite grid and on a continuous polytope are mutually singular. Even weak convergence from every starting point does not by itself control probabilities of sets that vary on the lattice scale. We compare the two distances to equilibrium. On the discrete side the distance at step $n$ from $z$ is
\[
 \frac12\sum_{w\in F_L}\mu_L(w)
 \left||F_L|P_L^n(z,w)-1\right|.
\]
Its continuum counterpart replaces the sum by an integral against $\nu$ and the density by $q_t$. Uniform control in both endpoints allows the maximization over starting points to pass to the limit.

\para{Identifying the boundary condition.}
Chen, Croydon and Kumagai \cite{cck} combine Dirichlet forms and heat kernel estimates to identify reflected limits in media with boundary. In the present setting the discrete energy is the sum of squared increments along feasible edges, weighted by $L^2p/|F_L|$ when each edge is counted once. The limiting form is
\[
 \int_K \nabla_V f^\top C\nabla_V f\,d\nu,\qquad f\in H^1(K).
\]
The domain allows arbitrary boundary traces. This is how the conormal condition enters. In a collapsing fiber, small stationary mass near a face does not by itself rule out concentration of the squared norm there. Local Poincar\'e estimates control this concentration.

\para{Uniformity up to corners.}
Chen and Fan \cite[Theorem 2.12]{cf} prove a boundary-inclusive local limit theorem for specific lattice approximations of a fixed Lipschitz domain. Here two points from different layers can have the same limiting position. The uniform graph geometry of \cite{fib} and Gaussian bounds of the type proved by Delmotte \cite{del} let us couple walks from such points before a positive fraction of the diffusive time has elapsed. Smoothing over the remaining steps converts this comparison into control of the transition densities, including at incomplete boundary columns.

\para{Small error tolerances.}
Croydon, Hambly and Kumagai \cite[Theorem 1.4]{chk} give a general passage from convergence of spaces, measures and heat kernels to convergence of mixing times at a prescribed threshold. For the half-lazy walk we use the original discrete clock. On compact accuracy intervals, strict decay of the limiting profile suffices. At very small accuracies the first positive eigenvalue determines the exponential rate. Smoothing supplies a uniform prefactor for the upper bound, and maximizing over starts gives a matching lower bound on the exponential scale. This last step explains the worst-case qualification in Theorem B.

\chapter{Paths, eigenvalues and precision}
\section{The nondegenerate formula}
A useful first case has a strictly positive feasible point after scaling and no collapse in the kernel of $A$. Then $V=\ker_{\R}A$ and
\[
 C=p\sum_{g\in\cB}gg^\top\big|_V .
\]
For an exact coordinate face let $J_0$ be the coordinates fixed at zero on every fiber. Suppose $V=\{u:Au=0,\ u_{J_0}=0\}$ and every remaining coordinate has diverging maximum. Then $H=J_0$ and $Y=\{0\}$. Only moves with $g_{J_0}=0$ enter the sum. Each belongs to $V$, so every admissible $\lambda$ pairs with it exactly as $v$ does. Keep the original denominator $4s$. In either situation the covariance per unit time away from the boundary is $2C$. Inward reflection at a smooth face with inward unit normal $n$ is in direction $Cn$. At the intersections of faces the weak formulation in Chapter 5 specifies the process.

\para{Collapse to a point.}
If $K=\{0\}$, the positive-dimensional hypothesis in Chapter 4 fails. In this case the largest coordinate range is $o(L)$. Theorem~\ref{th:main} and monotonicity give $T_L(\eps)=o(L^2)$ at every fixed positive level, taking zero on singleton fibers. For widths below the variable-precision cutoff, iterate the quarter-time bound. After one such block the maximum distance between two transition laws is at most $1/2$ by the triangle inequality, so every additional block contracts TV by at least a factor of two by coupling. Every projected path is constant. The limiting equilibrium time is zero, so a relative threshold formula would divide by zero. Even absolute convergence of scaled times need not extend to varying accuracies. On the interval of Chapter~\ref{old22} with $n=\lfloor\sqrt L\rfloor$ and $\eps=e^{-L}$ the order estimate gives $T_L(\eps)=\Theta(L^2)$.

\section{Theorem C. The path and the low spectrum}
Under the hypotheses and subsequence of Theorems A and B, start at any $z_L$ with $X_Lz_L\to x$. Linearly interpolate the projected walk at multiples of $L^{-2}$. Its law on every bounded interval converges in the uniform topology to reflected diffusion from $x$. The starting point can be a vertex.

List eigenvalues of $L^2(I-P_L)$ in increasing order starting at zero, with multiplicities. Each fixed entry converges to the corresponding eigenvalue of the negative Neumann generator. For an isolated cluster, the kernel of the orthogonal projection relative to probability measure converges uniformly in both endpoints. The comparison uses the entire cluster even if the finite eigenvalues are distinct.

\section{What the spectral statement measures}
Write $\beta$ for the first positive limiting eigenvalue. For the relaxation time in proposals and the worst mixing time at precision $\eps_L\downarrow0$ the conclusions read
\[
 t_{\rm rel}\sim L^2/\beta,\qquad
 T_L(\eps_L)\sim (L^2/\beta)\log(1/\eps_L).
\]
At fixed accuracy the profile usually involves more than one eigenspace. A single gap estimate cannot recover the threshold in the triangular example. There is no worst-case cutoff along a fixed limiting problem of positive dimension. The ratio of mixing times at two distinct fixed accuracies converges to the ratio of two distinct positive numbers.

For a prescribed start, fixed-accuracy convergence still holds. Relative convergence over arbitrarily small tolerances can fail even on an interval. The first Neumann mode vanishes at the midpoint. A one-site perturbation of that start restores a small component in the slowest mode. Chapter~\ref{precision} computes when it matters.

\section{Affine right hand sides}
For $b_L=Lb+c$ with eventual feasibility and positive-dimensional bounded slope body, the coefficient at fixed accuracy is periodic up to $o(1)$ after division by $L^2$. A common denominator for the vertices of the slope body is a period. In particular total unimodularity gives a single limit. Conversely four nonnegative variables suffice to realize any prescribed minimal period with just two different coefficients. Chapter~\ref{period} gives the proof and a second example in which a triangular wedge of missing states leaves the limiting speed unchanged.

\section{Which scale should be used?}
A single dilation parameter can be replaced by any asymptotically proportional one. If $\widehat L/L\to a>0$, the new body has linear size $1/a$ times the old one. Its operator has the same coefficients and its times scale by $a^{-2}$. For example a table with total $3n$ and typical width $n$ has two natural numerical constants differing by nine. The eigenvalues of the rescaled positive operator change by the inverse factor.

For a family with diverging maximum cell range one can take that range as the scale. Translate by any feasible state and divide by this range. Compactness gives subsequential shapes of diameter bounded below. Each such subsequence admits a further extraction for Theorem A. This procedure describes every accumulation value of the normalized worst mixing time at fixed accuracy.

\section{Results proved in Lean}\label{sec:lean-results}

The \href{https://github.com/satoof2/reflected-diffusion-integer-fibers/tree/main/lean}{Lean proofs on GitHub} cover Theorems~A, B and~C. Starting from the data of Chapter~4, the proof of \href{https://github.com/satoof2/reflected-diffusion-integer-fibers/blob/main/lean/ReflectedFiber/Main.lean}{\texttt{mainTheorem}} constructs the subsequence of Theorem~A and proves the three conclusions on every subsequence satisfying its conditions. In particular, the mixing-time estimate remains uniform as the accuracy tends to zero, and the path limit allows starting points that converge to a vertex.

Separate proofs cover the reflection direction $Cn$ and the change of time scale above. For an example among the applications, consider the triangular family of Chapter~\ref{tri}. At accuracy $1/4$, \href{https://github.com/satoof2/reflected-diffusion-integer-fibers/blob/main/lean/ReflectedFiber/Applications/TriangleBracket.lean}{\texttt{TriangleBracket.bracket}} proves that the limit of $T/N^2$, where $T$ is the mixing time and $N$ the total count, lies strictly between $0.071266462$ and $0.071266463$. The proof gives no explicit size from which the corresponding finite bounds hold.

The \href{https://github.com/satoof2/reflected-diffusion-integer-fibers/blob/main/lean/THEOREMS.md}{theorem index on GitHub} links individual results to their Lean declarations and identifies passages that remain unformalized. \hyperref[sec:lean]{Appendix~D} gives the hypotheses and instructions for checking the main theorems independently of the applications.

\chapter{The question of scale}\label{old1}
This chapter and the next seven chapters collect the order results and motivating models from \cite{fib}. We use its local notation, with $B$ denoting the move set and $K$ the rejection kernel. The limit set of Theorem A will always be specified separately.
\section{From connectivity to a time estimate}
Suppose the margins of a nonnegative table are known. A legal operation adds one to two opposite corners of a rectangle and subtracts one from the other corners. The margins stay fixed. Repeating legal operations connects all tables with those margins. How many random attempts are needed before even the least favorable starting table has almost lost its influence?

There are three natural answers one might try to use. The first is the total number of observations. The second is the number of possible tables. The third is a distance within the set of tables. They can grow at very different rates.

For instance, every table with two rows of sum $n$ and two columns of sum $n$ has the form
\[
\begin{pmatrix}j&n-j\\n-j&j\end{pmatrix},
\qquad 0\le j\le n.
\]
The process moves on an interval. Its typical displacement after $t$ steps is of size $\sqrt t$ until the ends matter. A time of order $n^2$ is natural. The question is whether this argument survives high-dimensional constraints, corners and thin regions, and a list of moves that may omit all the obvious unit steps.

\section{A general fiber}
Fix $A\in\Z^{p\times m}$. Write
\[
 F_b=\{x\in\N^m:Ax=b\},\qquad M_b=|F_b|.
\]
The columns of $A$ are labeled. Two distinct vectors count as two states even if interchanging equal columns takes one vector to the other. We discard empty fibers and consider only finite fibers.

A move is a nonzero element of $\ker_{\Z} A$. Fix a nonempty finite set $B$ of moves with no pair $g,-g$ represented twice. Its signed version is $B^\pm=B\cup(-B)$. Write $s=|B|$. An edge joins $x$ and $y$ exactly when $y-x\in B^\pm$. Denote this graph by $G_b$ and its shortest path distance by $d_b$.

A Markov basis connects every fiber. A collection of observed right hand sides may have a smaller connecting set. This distinction is central to the examples on experimental designs and it is also useful when the constraints force some cells to be zero.

\paragraph{Scope of the hypotheses.}
All estimates below for individual fibers apply on the collection
\[
 \mathcal C(A,B)=\{b: 1<M_b<\infty,\ G_b\text{ connected}\}.
\]
No assumptions on the order, density or growth rate of the right hand sides in this collection are required.
Singletons have mixing time zero.

\section{The transition rule}
With $F=F_b$, our principal kernel is
\[
 P(x,y)=\begin{cases}
 1/(4s)&y-x\in B^\pm,\\
 1-\deg(x)/(4s)&y=x,\\
 0&\text{otherwise}.
 \end{cases}
\]
Equivalently $P=(I+K)/2$, where $K$ chooses one signed proposal uniformly and rejects it if any coordinate becomes negative. There is no second draw on rejection. The cost of finding a legal move is therefore included in the number of attempts.

Both kernels are symmetric. If $x\ne y$ are adjacent, the reverse move is offered with precisely the same probability. Thus $\pi(x)=1/M_b$ is stationary. Connectivity gives uniqueness. The additional holding makes all eigenvalues of $P$ nonnegative.

\fig{\begin{tikzpicture}[scale=.95]
\foreach \i in {0,...,4}{
\fill[navy] (2*\i,0) circle(2.5pt);
\node[below] at (2*\i,-.12) {$\i$};
\draw[sea,->] (2*\i-.1,.07) arc (210:-30:.32);
}
\foreach \i in {0,...,3}{\draw[sea,<->] (2*\i+.12,0)--++(1.76,0) node[midway,below] {$\frac14$};}
\foreach \i/\a in {0/3,1/2,2/2,3/2,4/3}
\node at (2*\i,1.1) {$\frac{\a}{4}$};
\end{tikzpicture}}{The five tables with all margins equal to four and one move direction. At the ends, half the active proposals are rejected.}

\section{Three descriptions of size}
For a fixed fiber write
\[
 D=\max_{x,y\in F}\norm{x-y},\quad
 R=\max_{x,y\in F}d_b(x,y),\quad M=|F|.
\]
The letter $R$ always denotes graph diameter in the general argument. Coordinate extrema are denoted by $l_i,u_i$. Then
\[
 D=\max_{1\le i\le m}(u_i-l_i).
\]
Different coordinates may achieve their extrema on unrelated states. Finding a table that simultaneously maximizes all coordinates is unnecessary.

\tab{\begin{tabular}{lll}\toprule
Symbol&Meaning&Access\\\midrule
$D$&largest coordinate width&optimization\\
$R$&longest shortest path&graph distances\\
$M$&number of states&counting\\
$N$&size parameter&model dependent\\
$q$&dimension of the real kernel&linear algebra\\
\bottomrule\end{tabular}}{The row labeled $N$ has no role in the general theorem. For example, an added forced coordinate may enlarge a total arbitrarily.}

In addition to the intrinsic dimension $q=m-\operatorname{rank}A$, a particular slice has a real affine dimension and the integer points have an affine dimension of their own. Either may be smaller than $q$. No lower bound on the fraction of the ambient dimension occupied by a slice enters the proof.

\section{Precision and time}
For two laws on the same finite set put
\[
 \|\mu-\nu\|_{\tv}=\tfrac12\sum_x|\mu(x)-\nu(x)|
 =\max_{S\subset F}|\mu(S)-\nu(S)|.
\]
Write
\[
 d_P(t)=\max_x\|P^t(x,\cdot)-\pi\|_{\tv},
 \quad \mix(\eps)=\min\{t:d_P(t)\le\eps\}.
\]
Time is integral, and all logarithms are natural. When no threshold is shown we mean $1/4$. Contraction of total variation makes the distance nonincreasing. A bound uniform over starting points also applies to every random start by convexity.

Let $1=\lambda_1>\lambda_2\ge\cdots\ge\lambda_M\ge0$ be the eigenvalues of $P$. Define
\[
 \gamma=1-\lambda_2,\qquad t_{\rm rel}=\gamma^{-1}.
\]
The gap describes the slowest exponential mode. A point mass can excite many modes at once. Controlling the time required to suppress their combined contribution is a separate problem.

For quantities $X,Y$ we write $X\lesssim Y$ if $X\le CY$ with $C$ depending only on $A,B$, unless other dependencies are displayed. The notation $X\asymp Y$ includes the reverse inequality. All constants are independent of $b$. This convention includes sequences on which the relative coordinate widths tend to zero.

\chapter{The uniform order estimates}\label{old2}
\section{The time scale}
\begin{theorem}[Uniform mixing estimates]\label{th:main}
Fix $A,B$ as above. There are positive constants $c,C,D_0$, depending only on $A,B$, such that on $\mathcal C(A,B)$
\[
 cD^{-2}\le \gamma\le CD^{-2}.
\]
Whenever $D\ge D_0$ and $0<\eps\le1/4$,
\[
 cD^2\log(1/\eps)\le\mix(\eps)
 \le CD^2\log(1/\eps).
\]
At threshold $1/4$ the two-sided bound by multiples of $D^2$ holds on every fiber in the collection.
\end{theorem}

The lower cutoff $D_0$ in the variable-precision assertion avoids special finite kernels in estimates involving $-\log\lambda_2$. For fixed precision a nontrivial fiber always needs at least one step. Constants can absorb any bounded range of widths.

The proof occupies Chapters~\ref{old10}--\ref{old17}. Its only finiteness input from algebra is the finiteness of certain minimal elements of subsets of $\N^m$. It uses neither a bound on the Markov degree in a growing family nor a prescribed system of facet normals in reduced coordinates.

\section{A more local statement}
Let $Q(x,r)=\{y:d_b(x,y)\le r\}$ and $V(x,r)=|Q(x,r)|$. Use counting measure. For a set $S$ write
\[
 f_S=\frac1{|S|}\sum_{z\in S}f(z),\qquad
 \E_S(f)=\frac12\sum_{u,v\in S}P(u,v)(f(u)-f(v))^2.
\]
Only edges with both endpoints in $S$ contribute.

\begin{theorem}[Uniform geometry]\label{th:geo}
There exist $H,C_V,C_P<\infty$ depending only on $A,B$ such that, with $L=\max_{g\in B}\norm g$,
\[
 \frac{\norm{x-y}}L\le d_b(x,y)\le H\norm{x-y}.
\]
For every $x$ and $r>0$ one has
\[
 V(x,2r)\le C_V V(x,r)
\]
and, writing $Q=Q(x,r)$,
\[
 \sum_{z\in Q}|f(z)-f_Q|^2
 \le C_P r^2\E_{Q(x,2r)}(f).
\]
\end{theorem}

Distance comparison alone would allow paths through a single narrow passage. Our proof controls how many paths can use an edge at a specified fraction of their length. This additional control gives the local variance inequality.

\section{Pointwise probabilities}
\begin{corollary}[Gaussian bounds]\label{co:heat}
There exist $c,C>0$ depending only on $A,B$ such that for $t\ge\max(1,d_b(x,y))$,
\begin{align*}
 P^t(x,y)&\ge \frac c{V(x,\sqrt t)}
       \exp\{-Cd_b(x,y)^2/t\},\\
 P^t(x,y)&\le \frac C{V(x,\sqrt t)}
       \exp\{-cd_b(x,y)^2/t\}.
\end{align*}
\end{corollary}

This is an application of Delmotte's heat kernel theorem \cite{del}. The diagonal probability at time $t$ is of order the reciprocal of the number of states accessible within distance $\sqrt t$. At times of order $R^2$ the entire graph contributes. For $t<d_b(x,y)$ the transition probability is exactly zero.

An advantage of retaining $V$ in the formula is that a long strip can behave like a plane at one scale and like an interval at another. A fixed power of $r$ need not approximate the ball volume over its entire range. A second proof of the mixing upper bound below avoids the heat kernel theorem completely.

\section{Rejection without added holding}
\begin{theorem}[Original rejection kernel]\label{th:raw}
Let $K=2P-I$, and write $\rho(K)$ for the maximum absolute value of its eigenvalues on mean-zero functions. Then
\[
 1-\rho(K)\asymp D^{-2}.
\]
The conclusion of Theorem~\ref{th:main} about mixing times holds also for $K$, with its own constants.
\end{theorem}

The negative spectrum requires an argument. A rejection at one endpoint of a long line is enough to break periodicity, but this qualitative observation does not quantify the remaining oscillation. We bound it by decomposing the graph into paths parallel to one move. The same paths furnish a useful check on the effect of boundary holding.

\begin{corollary}[Fixed proposal weights]
The conclusions about orders of mixing and relaxation remain valid if each direction has a fixed positive probability and the two signs are equally likely. The constants may depend on the smallest probability.
\end{corollary}

There is no uniformity as a proposal probability tends to zero. A move needed to leave a particular subset may become arbitrarily unlikely. Likewise, choosing only among feasible neighbors changes the measure unless one adds a correction. We distinguish these conventions in Chapter~\ref{tests}.
\chapter{Consequences for fixed moves}\label{old3}
\section{Changing a basis}
\begin{corollary}\label{co:basis}
Let $B_1,B_2$ be fixed lists that connect the same collection of fibers. Their mixing times are comparable throughout that collection at fixed precision, and uniformly for $0<\eps\le1/4$ at sufficiently large width.
\end{corollary}
The comparison constants may depend on both lists. See Section~\ref{sec:conseq} for the proof.

A reduced Gr\"obner basis of the toric ideal, a Graver basis, and a minimal Markov basis can have very different numbers of elements. Each gives a fixed list for a fixed matrix. When interpreted with our symmetric proposal rule they have the same growth order. This statement leaves room for large differences in the time per proposal and in the multiplicative constants. The assertion would have a different meaning if one followed only the decreasing orientation of a term order. That walk lacks the symmetry used here.

For testing a proposed reduction of a basis, the critical question is therefore whether paths remain available throughout the family of interest. Once this is known, a new mixing argument for each subfamily is unnecessary.

\section{Size alone gives a range}
\begin{corollary}\label{co:size}
Put $q=m-\operatorname{rank} A$. For nontrivial fibers,
\[
 M^{2/q}\lesssim \mix(1/4)\lesssim M^2.
\]
For every fixed positive $q$ there is a single choice of $A,B$ realizing both orders on different sequences.
\end{corollary}

The exponent $2/q$ also applies with the dimension of the affine span of the integer states in place of $q$.

\section{Sharpness with identical cardinality}
Two rectangular grids with the same number of states can realize very different mixing times. The construction in Part II realizes both extremes of Corollary~\ref{co:size} with the same matrix and move list.

\fig{\begin{tikzpicture}[scale=.43]
\foreach \x in {0,...,5}\foreach \y in {0,...,5}
\fill[sea] (\x,\y) circle(2.2pt);
\foreach \x in {0,...,17}\foreach \y in {0,1}
\fill[rust] (\x,\y-4) circle(2.2pt);
\node[anchor=west] at (7,2.5) {$6\times6,\ D=5$};
\node at (8.5,-5.6) {$18\times2,\ D=17$};
\end{tikzpicture}}{Two fibers with the same matrix, two directions, and 36 states. The width of the long rectangle exceeds that of the square by a factor of $17/5$.}

Every intermediate exponent between $2/q$ and $2$ can also occur.

\section{No total variation cutoff}
Consider a sequence with $D\to\infty$. A cutoff would mean that, for every pair of fixed thresholds $0<a<b<1$, the ratio $\mix(a)/\mix(b)$ tends to one.

\begin{corollary}
No such sequence exhibits total variation cutoff for either kernel.
\end{corollary}

The transition from large to small total variation distance cannot be confined to a window of negligible relative width.

This conclusion concerns a family and fixed choices of the two thresholds. It does not assert the existence of a limiting distance curve. Even alternating between two different shapes can prevent the convergence of rescaled curves.

\section{A scale for dilations}
Let $b_0$ be integral and
\[
 \mathcal P=\{u\in\R^m:u\ge0,\ Au=b_0\}
\]
be bounded and of positive dimension. Consider every feasible positive integer $N$ for which the fiber at $Nb_0$ is connected. Then
\[
 D_{Nb_0}\asymp N,\qquad
 \mix(\eps)\asymp N^2\log(1/\eps),
\]
where constants may also depend on the slice. No assumption that all its vertices are integral is needed.

If the dimension of $\mathcal P$ is $r$, the number of states is of order $N^r$ along these indices. Hence the smallest exponent in Corollary~\ref{co:size} is realized with $r$ in place of the ambient kernel dimension. We give a lattice argument in Chapter~\ref{old18}.

\tab{\begin{tabular}{ccc}\toprule
$r$ & states & time in terms of states\\\midrule
1 &$\Theta(N)$&$\Theta(M^2)$\\
2 &$\Theta(N^2)$&$\Theta(M)$\\
3 &$\Theta(N^3)$&$\Theta(M^{2/3})$\\
5 &$\Theta(N^5)$&$\Theta(M^{2/5})$\\
8 &$\Theta(N^8)$&$\Theta(M^{1/4})$\\
\bottomrule\end{tabular}}{One width scale and five different relations to the size of the state space. The precision is fixed.}

\chapter{Earlier results and distinctions}\label{old4}
\section{Contingency tables}
The fundamental theorem of Diaconis and Sturmfels \cite{ds} converts generation of a toric ideal by binomials into connectivity of every nonnegative integer fiber. It solves the choice of a universal move list at an algebraic level. The convergence question appears explicitly in Section 2.3 of the same paper.

Their statement of a theorem of Diaconis and Saloff-Coste gives exponential upper and lower estimates in time divided by squared graph diameter for fixed table dimensions. The constants can depend on the two dimensions but are independent of the positive margins. We use the published statement on pages 373--374 as our source. Chung, Graham and Yau \cite{cgy} also describe this result in their discussion of tables.

For ordinary rectangular unit moves, the theorem here recovers the diameter scale. The main issue in passing to general fibers is that an elementary coordinate move in reduced lattice coordinates may have no counterpart in the allowed list. A second issue is that shrinking a pair of states by their common part can lead to a right hand side on which the chosen list fails to connect.

\section{Expansion and the size parameter}
Windisch \cite{win} studies the fiber walk with a loop for each attempted move that leaves the fiber. Theorem 1.1 of that work gives nonexpansion for dominated sequences and failure of rapid mixing under an additional growth condition. In that terminology the spectral test uses the largest absolute nonconstant eigenvalue. The comparison scale is a polynomial in $\log M$.

For the original rejection kernel the estimate here is $1-\rho(K)\lesssim M^{-2/q}$. Unbounded state counts alone suffice to exclude both expansion and rapid mixing in this sense.

A time polynomial in a dilation parameter can therefore fail the rapid mixing criterion in \cite{win}. For a path with $M$ points a walk taking order $M^2$ steps is the simplest instance.

\section{Norm comparison}
Stanley and Windisch \cite{sw}, Proposition 3.7, show that Markov bases for a fixed matrix are norm-like on the corresponding family of fibers. Their argument replaces each conformal primitive displacement by a path obtained on a small right hand side.

Theorem~\ref{th:geo} contains this comparison for the ordinary unit-step graph. Our proof stores a finite list of possible starting configurations for each short displacement. This modification permits a connected family selected after the move list is specified. It also permits control of the distance from the real segment along the path.

The distinction from a heat bath matters even for one-dimensional fibers. If the chosen direction spans the entire fiber and an update draws uniformly over all allowable multiples of that direction, the first update produces exactly the stationary distribution. With a single unit proposal the time instead grows quadratically in the interval length. The heat-bath conclusions of \cite{sw} address that different transition rule.

\section{Convex lattice sets}
Diaconis and Saloff-Coste \cite{nash} study nearest-neighbor walks on lattice sets and discuss the difficulties with convex sections in dimension at least three. Vir\'ag \cite{virag} gives a quadratic upper bound for a class of lattice-convex sets. For precision we use the description in Diaconis, Houston-Edwards and Saloff-Coste \cite{dhs}, in the discussion following Figure 2.2. The lattice neighborhood there is of the form
\[
 U=\{z\in\Z^q:\operatorname{dist}_\infty(z,C)\le1/2\}
\]
for a convex $C$. A distinguishing property is the availability of nearest-neighbor paths of ambient lattice length.

Our state sets have a different presentation. Choose an integer lattice basis $T$ of $\ker_{\Z}A$ and one state $x_0$. The coordinates $x=x_0+Tz$ satisfy
\[
 z\in\Z^q,\qquad Tz\ge -x_0.
\]
Even changing $T$ can fail to provide connected coordinate-neighbor graphs. Chapter~\ref{old11} gives an explicit lattice-index obstruction. This excludes a direct identification of the two walks by a basis change. It leaves open comparisons that enlarge a domain and transfer analytic bounds. We do not rely on any particular boundary convention in \cite{virag}.

\section{Where the analysis enters}
General estimates on weighted graphs link doubling, local variance inequalities and heat kernels \cite{del}. Once the hypotheses have uniform constants, the passage to diffusive time is well understood. In a family of fibers the constants must be independent of each new right hand side. Obtaining those constants from a fixed list of integer moves is the main task of the geometric argument.

\tab{\begin{tabular}{@{}p{.31\linewidth}p{.60\linewidth}@{}}\toprule
Source&Connection to the present argument\\\midrule
Diaconis and Sturmfels \cite{ds}&Connectivity for all margins and the quoted diameter estimate for two-way tables.\\
Vir\'ag \cite{virag}&Quadratic convergence for a class with lattice convexity.\\
Windisch \cite{win}&Negative expansion and rapid mixing conclusions.\\
Stanley and Windisch \cite{sw}&Norm comparison for a universal move list.\\
Delmotte \cite{del}&Passage from local geometry to Gaussian estimates.\\
\bottomrule\end{tabular}}{The hypotheses used at different stages. The main mixing proof below is independent of the heat kernel implication.}

A useful way to read the results is to ask what data remain after $A$ and $B$ are chosen. The upper bound needs a single number $D$. The proofs are uniform even when the fiber moves through different faces of the cone of feasible right hand sides. They do not supply a dimension-free numerical bound on the cost of reaching stationarity.

\chapter{Two-way tables}\label{old5}
\section{The margin formula}
Let $I,J\ge2$ be fixed. Nonnegative integer margins $r_i,c_j$ have common total $N$. Write $r_*=\max_i r_i$ and $c_*=\max_j c_j$. Each proposal adds the signed rectangle
\[
 (e_i-e_k)(e_j-e_l)^\top,\quad i<k,\ j<l,
\]
to the current table. The two pairs are chosen uniformly and independently. All $IJ$ cells are available.

For fixed dimensions and positive margins, Diaconis and Saloff-Coste already obtained a quadratic time scale in the switch-graph diameter, as recorded in Section 2.3 of \cite{ds}. The cell ranges also have a classical description through the Fr\'echet bounds surveyed by Fienberg \cite{fienberg}. Combining these facts with the elementary distance comparison in Chapter~\ref{old19} gives the following useful way to read the time scale directly from the margins.

\begin{corollary}\label{co:two}
For the uniform unit-switch walk the maximum coordinate width is
\[
 W=\min\{r_*,c_*,N-r_*,N-c_*\}.
\]
On every nontrivial fiber,
\[
 \mix(1/4)\asymp_{I,J} W^2.
\]
\end{corollary}

Theorem~\ref{th:main} gives the same order directly and allows zero margins. For the triangular and hexagonal examples below, the quadratic order is already covered by the earlier table theorem. The formula is especially useful when the margins are so uneven that estimating the width by the total loses powers of the parameter.

\section{A large forced cell}
Consider identical row and column margins $(H,n,n)$ with $H\ge2n$. The upper left entry lies in $[H-2n,H]$. The rest of the row and column can absorb at most $2n$ units. Increasing $H$ further translates the fiber without changing the proposals.

\fig{\begin{tikzpicture}[scale=.92]
\foreach \i in {0,1,2}\foreach \j in {0,1,2}{
\fill[sea!9] (\i*1.9,-\j) rectangle ++(1.85,-.95);
\node at (\i*1.9+.925,-\j-.48) {$[0,n]$};}
\fill[rust!18] (0,0) rectangle (1.85,-.95);
\node at (.925,-.48) {$\scriptstyle[H-2n,H]$};
\foreach \i/\a in {0/H,1/n,2/n}{
\node at (\i*1.9+.925,.45) {$\a$};
\node at (6.15,-\i-.48) {$\a$};}
\end{tikzpicture}}{Cellwise ranges for a large first margin. The endpoints in different cells need not occur together. The width is $2n$.}

\tab{\begin{tabular}{lll}\toprule
$H$ & total & time as a function of total\\\midrule
$2n$ &$4n$ &$\Theta(N^2)$\\
$n^2$ &$n^2+2n$ &$\Theta(N)$\\
$n^3$ &$n^3+2n$ &$\Theta(N^{2/3})$\\
$n^6$ &$n^6+2n$ &$\Theta(N^{1/3})$\\
\bottomrule\end{tabular}}{In every row the time as a function of $n$ is $\Theta(n^2)$.}

\section{The triangular fiber}
For margins $(n,2n)$ and $(n,n,n)$ the first row is a weak composition of $n$ into three parts. The second row is then determined. Each move transfers a unit between two parts. In ordinary coordinates $(x,y)$ for the first two parts, the directions are
\[
 (1,0),\quad(0,1),\quad(1,-1).
\]
The embedding below uses axes at sixty degrees to show the symmetry of the three transfers.

\fig{\begin{tikzpicture}[scale=.74]
\foreach \i in {0,...,8}\foreach \j in {0,...,8}{
\ifnum\numexpr\i+\j<9
\coordinate (u) at ({\i+.5*\j},{.866*\j});
\ifnum\numexpr\i+\j<8
\draw[sea!40] (u)--++(1,0)--++(-.5,.866)--cycle;
\fi
\fill[navy] (u) circle(1.7pt);
\fi}
\draw[rust,very thick,<->] (0,-.32)--(8,-.32) node[midway,below] {$n$};
\node[above] at (4,6.98) {$(0,8,0)$};
\end{tikzpicture}}{The graph for $n=8$. Each point has six signed proposals before the feasibility check. The boundary creates holding probabilities.}

There are $(n+1)(n+2)/2$ states. The time is of order the number of states. The theorem does not identify the worst vertex or a leading constant.

\section{The hexagonal fiber}
With margins $(3n,3n)$ and $(2n,2n,2n)$ the first row is a composition of $3n$ with each entry at most $2n$. Subtracting $n$ in each coordinate places the center at zero. The graph is the triangular lattice clipped at the six inequalities
\[
 |x|\le n,\qquad |y|\le n,\qquad |x+y|\le n.
\]

\fig{\begin{tikzpicture}[scale=.72]
\foreach \i in {-4,...,4}\foreach \j in {-4,...,4}{
\pgfmathtruncatemacro{\ok}{abs(\i+\j)}
\ifnum\ok<5
\fill[sea] ({\i+.5*\j},{.866*\j}) circle(2pt);
\fi}
\draw[navy,thick] (4,0)--(2,3.464)--(-2,3.464)--(-4,0)--(-2,-3.464)--(2,-3.464)--cycle;
\draw[rust,very thick,<->] (-4,0)--(4,0);
\node[fill=white,inner sep=2pt] at (0,0) {$2n$};
\end{tikzpicture}}{A balanced two-row table with $n=4$. One coordinate changes by eight between the two marked extremes.}

There are $6j$ points on the shell of radius $j>0$ in these lattice coordinates. The state count is $1+3n(n+1)$. The maximum coordinate width is $2n$ and the total is $6n$. The same order theorem covers both the triangle and the hexagon without requiring their heat kernels.

\section{Forbidden cells}
In a table with structural zeros, let $E$ be the fixed set of allowed cells. View it as the edge set of a bipartite graph. A simple even cycle carries two alternating sign patterns. The list containing one orientation of every simple cycle suffices. For the complete graph, four-cycles already suffice.

Rapallo \cite{rapallo} used elimination to construct Markov bases in the presence of structural zeros. For a fixed support we take the full cycle list, which may contain redundant moves. The added conclusion from Theorem~\ref{th:main} is a time estimate for this list. The square of the largest feasible cell range gives the order of the mixing time, even as the margins vary. The support can reduce that range, so the unrestricted four-term formula need no longer apply. Chapter~\ref{old21} gives a residual network calculation for the restricted ranges.

\fig{\begin{tikzpicture}[scale=1.05]
\foreach \i in {1,2,3}{
\node[circle,fill=navy,text=white] (a\i) at (0,-1.5*\i) {$r_\i$};
\node[circle,fill=sea,text=white] (b\i) at (5,-1.5*\i) {$c_\i$};}
\foreach \i in {1,2,3}\draw[navy,very thick] (a\i)--(b\i);
\draw[rust,dashed,very thick] (a1)--(b2) (a2)--(b3) (a3)--(b1);
\end{tikzpicture}}{No rectangle is available. The solid and dashed edges alternate around a six-cycle. A single move of degree three connects the fiber. Crossings in the drawing are not vertices.}

If all six margins here equal $n$, every solid edge has value $j$ and every dashed edge has value $n-j$. The allowed cycle gives a path of length $n$. Retaining only rectangles would leave every state isolated. The proof for general supports is given with integer flows.

\chapter{Higher-order tables}\label{old6}
\section{Three one-way margins}
An $I\times J\times K$ array has one-way margins
\[
 a_i=x_{i++},\quad b_j=x_{+j+},\quad c_k=x_{++k}.
\]
The plus symbol means summation. All three vectors have total $N$. A move can exchange one of the labels between two observations. Moves producing zero change are omitted and identical directions are counted once.

The endpoints in the next display are the classical multiway Fr\'echet bounds for one-dimensional margins \cite{fienberg}. In the language of graphical models, mutual independence has an edgeless, hence decomposable, graph. Dobra \cite{dobra} established the sufficiency of primitive swaps for decomposable graphical models. Here we specify a single-label exchange list and use the largest of the classical cell ranges to quantify the number of proposals needed for uniform sampling.

\begin{corollary}\label{co:three}
For fixed dimensions and all cells available define
\begin{align*}
 U_{ijk}&=\min(a_i,b_j,c_k),\\
 L_{ijk}&=(a_i+b_j+c_k-2N)_+,\\
 W&=\max_{ijk}(U_{ijk}-L_{ijk}).
\end{align*}
The exchange walk has mixing time $\Theta(W^2)$ at fixed precision on nontrivial fibers.
\end{corollary}

A fixed list of exchanges between types is important. If one instead samples a pair of labeled observations from the current table, the proposal probabilities depend on the counts. The uniform law on assignments of labels induces multinomial weights on tables. The same feasible set can thus define distinct sampling questions.

\section{The effect of repeated exchanges}
Suppose each margin divided by the total tends to a positive limit. Write $a,b,c$ for the three dimensions and $s$ for the number of distinct unsigned exchanges. The limiting coefficient in the Frobenius metric on the contrast space for the first two factors is $ab(2c-1)/(4s)$, with the analogous values on the other pairs. On the three-factor interaction it is $(3abc-ab-ac-bc)/(4s)$. In a binary cube all four dimensions have speed $1/4$. Drawing instead from the three lists of flattened rectangles with duplicates gives speeds $2/9$ and $1/3$ on the pair and triple interactions. Chapter~\ref{threeop} gives the count and the proof.

\section{One example with rare labels}
Let each axis have two categories with counts $(H,n)$, $H\ge2n$. Here $N=H+n$. The common cell with three large labels has range
\[
 [H-2n,H].
\]
The largest coordinate width in this example is $D=2n$.

\fig{\begin{tikzpicture}[x=.76cm,y=.74cm]
\foreach \j/\a in {0/A,1/B,2/C}{
\node[left] at (0,-\j) {$\a$};
\draw[sea,thick] (0,-\j-.23) rectangle (10,-\j+.23);
\fill[rust!65] (2*\j,-\j-.21) rectangle ++(2,.42);}
\draw[navy,thick] (6,-2.6)--(6,-3)--(10,-3)--(10,-2.6);
\node at (8,-3.45) {common};
\end{tikzpicture}}{Ten labeled positions with two rare labels on each axis. Placing their complements in disjoint blocks leaves four positions with three common labels. Aligning the blocks would leave eight.}

Every nonnegative integer array corresponds to some labeling of the positions. We use this representation to prove attainability and connectivity. No random labeling is used in the Markov kernel.

\section{Three two-way margins}
For the no-three-factor-interaction configuration the constraints are
\[
 x_{ij+}=a_{ij},\quad x_{i+k}=b_{ik},\quad
 x_{+jk}=c_{jk}.
\]
The elementary label swaps above can disturb these margins. One must use a connecting list for this new matrix. The Graver construction in Chapter~\ref{old10} is one general choice. Computationally smaller bases can be substituted whenever their connectivity is known.

Aoki and Takemura \cite{at} studied minimal connecting moves for $3\times3\times K$ tables with fixed two-dimensional margins. Their work addresses the choice of moves for conditional testing. Our time estimate can be applied once the moves are chosen. For example, take a fixed connecting basis for $3\times3\times4$ tables and select its signed moves uniformly. With a uniform target, the walk takes order $D^2$ proposals across arbitrary feasible margins. The dilation in the table below specializes this estimate to order $N^2$. The distinction between the uniform and conditional laws is important here.

For a dilation with a strictly positive real solution, the dimension is $(I-1)(J-1)(K-1)$. In the table below $N$ is the dilation factor, so total count is a fixed multiple of $N$.

\tab{\begin{tabular}{lrrr}\toprule
Shape&dimension&states&steps\\\midrule
$2\times2\times2$&1&$\Theta(N)$&$\Theta(N^2)$\\
$2\times3\times3$&4&$\Theta(N^4)$&$\Theta(N^2)$\\
$3\times3\times3$&8&$\Theta(N^8)$&$\Theta(N^2)$\\
$3\times3\times4$&12&$\Theta(N^{12})$&$\Theta(N^2)$\\
$4\times4\times4$&27&$\Theta(N^{27})$&$\Theta(N^2)$\\
\bottomrule\end{tabular}}{The width grows linearly in each row. Constants in the last column can change with shape and move set.}

At arbitrary margins one can compute each coordinate range by a pair of integer programs. Feasibility of a real table alone is insufficient for this procedure.

\section{Hierarchical specifications}
Let $\mathcal I$ be a fixed Cartesian product of finite level sets. For a family $\mathcal H$ of subsets of factors, retain the marginal table on each $H\in\mathcal H$. Every retained cell is a sum of a fixed subset of the original cells. Stacking their indicators gives an integer matrix. Including one complete marginal fixes the total.

The algebraic criterion of Diaconis and Sturmfels \cite{ds}, Theorem 3.1, characterizes move lists that connect every fiber by generation of the associated toric ideal. In decomposable graphical models, the swap construction in \cite{dobra} makes this criterion concrete. The following consequence concerns a different choice faced by a sampler. If several fixed lists are available, how much can their mixing times differ as the same margins are scaled up?

\begin{corollary}
For a fixed hierarchical specification and fixed levels, every fixed Markov basis on a feasible dilation of a bounded positive-dimensional slice gives uniform mixing in $\Theta(N^2)$ proposals at threshold $1/4$.
\end{corollary}

The statement covers decomposable and nondecomposable specifications equally. Their difference matters in constructing or storing a move set. The proof allows constants depending on that choice.

For independent observations with Poisson cell counts, conditioning on sufficient statistics in the corresponding log-linear model typically yields
\[
 \pi_{\rm cond}(x)\propto\prod_{i\in\mathcal I}(x_i!)^{-1}.
\]
This measure can concentrate in a small fraction of the feasible set. The width of the full fiber need not be the scale of its fluctuations. A conditional test using these weights requires a different mixing analysis.

\chapter{Balanced binary designs}\label{old7}
\section{What is sampled}
A row is a vector $s\in\{-1,1\}^k$. A design with repetitions has a nonnegative integer count $x_s$ for each pattern. We distinguish the factors and the two labels, and ignore row ordering. The uniform distribution gives equal weight to feasible count vectors.

Strength two means that each pair of columns exhibits all four sign pairs equally often. With $N=4\lambda$ rows, the constraints in contrast coding are
\[
 \sum_s x_s=N,\qquad \sum_s s_i x_s=0,
 \qquad \sum_s s_i s_j x_s=0\quad(i<j).
\]
They are equivalent to the usual count formulation by expanding $(1+a s_i)(1+b s_j)/4$.

The rows of this constraint matrix are orthogonal under ordinary summation over signs. Hence the free dimension is
\[
 q=2^k-1-k-\binom k2.
\]
For $k\ge3$ the uniform real design is positive and the three-factor contrast is a nonzero free direction. By dilation, the mixing time is of order $N^2$ along feasible sizes, for every fixed list connecting these fibers.

Fontana and Rapallo \cite{fr} study the construction of orthogonal arrays by taking unions of smaller arrays, using Hilbert bases for the count vectors. Unions add their run counts. In the walk considered here, each transition keeps the run count fixed. This requires moves between designs of equal size. The quadratic time estimate applies as soon as such a list connects the balanced fibers.

\section{Why the four-factor case is useful}
A universal basis for the binary complete graph on four factors is described by Develin and Sullivant \cite{dev}. Their list has twenty degree-four moves and forty degree-six moves. Our target margins are balanced at every size. The twenty quartic directions are already present in that basis. The assertion below concerns their sufficiency on this restricted family and the time needed when these directions alone are used. It leaves the all-margin basis unchanged.

\begin{theorem}[Balanced four-factor fibers]\label{th:oa}
For four factors the balanced fiber is nonempty for every integer $\lambda\ge2$ and is empty for $\lambda=1$. Twenty quartic directions suffice for all the nonempty balanced fibers. In the original count coordinates,
\[
 D=\left\lfloor\frac{2\lambda}{3}\right\rfloor.
\]
The half-lazy walk with these directions therefore mixes in $\Theta(\lambda^2)$ proposals at fixed precision.
\end{theorem}

The directions are described by five contrasts. Up to sign they are the images of $e_i+e_j$ and $e_i-e_j$ in five dimensions, $i<j$. A proof of connectivity must respect both parity and the nonnegative boundary. We give the reduction algorithm in Chapter~\ref{old20}.

\tab{\begin{tabular}{rrrr}\toprule
Factors&dimension&directions used&width\\\midrule
2&0&0&0\\
3&1&1&$\lambda$\\
4&5&20&$\lfloor 2\lambda/3\rfloor$\\
\bottomrule\end{tabular}}{The listed directions suffice for balanced fibers. The statement does not address minimality of the last list.}

\section{An eight-run check}
For $k=3$ partition the eight patterns according to the sign of $s_1s_2s_3$. All four cells in one group have value $j$, and all four in the other have value $\lambda-j$. At $N=8$ the complete fiber can be displayed in three rows.

\tab{\begin{tabular}{cccc}\toprule
$j$&positive group&negative group&support\\\midrule
0&0,0,0,0&2,2,2,2&4\\
1&1,1,1,1&1,1,1,1&8\\
2&2,2,2,2&0,0,0,0&4\\
\bottomrule\end{tabular}}{All three count vectors receive probability $1/3$. A uniform ordering of labeled runs would weight the middle vector more heavily.}

At four factors there are five missing characters. Their columns take sixteen sign patterns of length five. This explains why the free coordinates in Theorem~\ref{th:oa} have a parity constraint and why moves changing two coordinates at once are convenient.

\chapter{Flows and integer programs}\label{old8}
\section{A capacitated network}
Let $G$ be a fixed finite loopless directed graph with labeled arcs. Permit parallel arcs. Given integer supplies $b_v$ and bounds $l_e\le u_e$, a feasible flow satisfies
\[
 \sum_{e\text{ out of }v}x_e-\sum_{e\text{ into }v}x_e=b_v,
 \qquad l_e\le x_e\le u_e.
\]
We assume integer feasibility. Set $w_e$ equal to the range of the flow on arc $e$ over the feasible integer solutions.

The max-flow min-cut theorem of Ford and Fulkerson \cite{ff} supplies the optimization tool for finding these extrema. Differences of feasible flows are circulations, and cycle decomposition supplies the connecting moves. Here the two classical constructions have complementary roles. The cuts determine the width, while the cycles specify the walk whose uniform mixing time is controlled by that width.

\begin{corollary}\label{co:flow}
Use every simple cycle of the underlying multigraph, assigning signs by traversal relative to the chosen orientations. Include cycles of two parallel arcs. For the fixed uniform signed proposal list on a nontrivial fiber,
\[
 \mix(1/4)\asymp_G (\max_e w_e)^2.
\]
The constants are independent of all capacities, lower bounds and supplies.
\end{corollary}

Only the ranges on the feasible set matter. An edge can have enormous capacity and zero width. The optimization needed to determine the widths reduces to ordinary residual network flow. Chapter~\ref{old21} gives a formula with a cut certificate.

\section{A bridge and two routes}
Consider arcs from $s$ to $a,b$, from $a,b$ to $t$, and a final bridge from $t$ to $z$. Send $H$ units from $s$ to $z$. All lower bounds vanish. Let the capacities of the upper route be $p$ and those of the lower route $q$. Give the bridge capacity $U\ge H$.

\fig{\begin{tikzpicture}[scale=1.1]
\foreach \i/\x/\y in {s/0/0,a/2/1.3,b/2/-1.3,t/4/0,z/6/0}
\node[circle,draw=navy,minimum size=7mm] (\i) at (\x,\y) {$\i$};
\draw[->,thick,sea] (s)--node[above]{$p$}(a);
\draw[->,thick,sea] (a)--node[above]{$p$}(t);
\draw[->,thick,sea] (s)--node[below]{$q$}(b);
\draw[->,thick,sea] (b)--node[below]{$q$}(t);
\draw[->,very thick,rust] (t)--node[above]{$U$}(z);
\end{tikzpicture}}{The bridge always carries $H$. Its unused capacity has no effect on convergence.}

The upper route carries an integer $j$ in
\[
 \max(0,H-q)\le j\le \min(p,H).
\]
The lower route carries $H-j$. A unit cycle update changes $j$ by one. With $p=q=H$ the width is $H$. With $p=q=H/2+1$ and even $H$ it is two. These examples have the same supply, graph and bridge capacity.

\section{Inequality descriptions}
For fixed $C\in\Z^{p\times m}$ let
\[
 S_h=\{x\in\N^m:Cx\le h\}
\]
be finite and nonempty. Introduce one nonnegative slack per inequality. The augmented matrix and fiber are
\[
 A=[C\ I_p],\qquad (x,s)=(x,h-Cx).
\]
Each original state has precisely one lift. Counting measure pushes forward to counting measure. If $W$ is the maximum original coordinate width, then
\[
 W\le D\le\max(1,\|C\|_{\infty\to\infty})W.
\]
Thus the general estimate holds in the original width for a fixed connecting list on the lifted space.

This includes fixed item weights and a varying capacity, or fixed production constraints with changing resources. For a fixed matrix one may precompute a finite universal move list. The theorem gives no small upper bound on the size of that list. It also gives no bound polynomial in the binary length of a capacity. For $0\le x\le 2^j$, the unit walk takes order $4^j$ attempts even though the bound has only $j+1$ binary digits.

Vir\'ag \cite{virag} obtained a quadratic upper bound for nearest-neighbor walks under a lattice convexity condition. The connection with inequality descriptions depends on the move graph. Coordinate steps need not connect the feasible integer points, even in a basis of the integer kernel, as the example in Chapter~\ref{old11} illustrates. For the slack formulation the hypothesis to verify is connectivity under the chosen fixed moves. The theorem then supplies both bounds in terms of the original coordinate widths.

\section{What a width computation buys}
For a new right hand side, solve the two integer optimization problems
\[
 l_i=\min_{x\in S_h}x_i,\qquad u_i=\max_{x\in S_h}x_i
\]
for each $i$. The maximum difference is a scale parameter for the walk. The computation does not produce an explicit tolerance certificate unless the constants are also controlled. For example, doubling all the widths need not multiply a particular mixing time by exactly four.

\tab{\begin{tabular}{>{\raggedright\arraybackslash}p{.36\linewidth}>{\raggedright\arraybackslash}p{.48\linewidth}}\toprule
Data available&Consequence\\\midrule
A connecting move list&Every state can be reached.\\
Coordinate ranges&Time scale up to fixed constants.\\
A positive feasible dilation&Polynomial order in the dilation factor.\\
A closed list of cycles&Residual flow computations suffice for network widths.\\
An explicit smoothing bound&An upper bound with a numerical tolerance can be computed.\\
\bottomrule\end{tabular}}{Several different levels of information about a sampler.}

In particular, solving a counting problem is not a prerequisite for evaluating the order of the mixing time. The sequence of linear objectives is especially convenient for network models, where integer endpoints follow from augmentation.

\chapter{Which bounds improve for two-row tables?}\label{tri}
\para{The benchmark.}
Take uniform nonnegative integer tables with all cells allowed. With probability $1/2$ hold. Otherwise choose a row pair, a column pair and a sign uniformly. Add one to opposite corners and subtract one from the other two, rejecting infeasible proposals. Count every attempt. Throughout this section $T$ is the worst-case total variation mixing time at accuracy $1/4$.

For fixed dimensions, Diaconis and Saloff-Coste obtained the quadratic diameter scale, as recorded in \cite[Section 2.3]{ds} and discussed in \cite[Section 5]{cgy}. The width estimate in \cite{fib} gives the same order directly from the margins. The maximum cell range is $n$ in the triangular family and $n+m$ in the rectangular family. Since $1\le m\le n$, both ranges lie between $n$ and $2n$. Thus the benchmark is
\[
 c n^2\le T\le C n^2 .
\]
The constants can be chosen independently of the short margin in the second family. The refinements below concern the coefficient and, in one regime, the next term. A heat-bath update that resamples an entire rectangle uses a different clock.

\para{A triangle with a numerical upper and lower bound.}
Take row sums $(n,2n)$ and column sums $(n,n,n)$. The first row ranges over triples of nonnegative integers summing to $n$. Each ordered transfer between two of the three sites has probability $1/12$. Thus the same result applies to the discrete constant-rate three-site particle chain with this clock.

Write $N=3n$ for the total count. The limiting coefficient satisfies
\[
 \boxed{\quad 0.071266462<\lim_{n\to\infty}\frac{T}{N^2}
                        <0.071266463 .\quad}
\]
Equivalently, $0.641398158<T/n^2<0.641398167$ for all sufficiently large $n$. This assertion gives no numerical starting value of $n$.

\para{What determines the two endpoints?}
The first row divided by $n$ lies in an equilateral triangle of side $\sqrt 2$. At time scale $N^2$ its limiting generator is $(9/4)\Delta$. Reflection folds a flat torus onto this triangle. A vertex attains the worst distance because the positive deviation of the torus density from equilibrium is invariant under the folding group at that start.

At the two displayed endpoints the computed distances minus $1/4$ are approximately $2.980\cdot10^{-9}$ and $-1.833\cdot10^{-9}$. The error budget is $1.70\cdot10^{-9}$ at each endpoint. The opposite signs locate the limiting mixing time. The calculation concerns the limiting heat kernel. It leaves open which states maximize the distance at each finite size.

\chapter{A short column and the second term}\label{thin}
Give a $2\times3$ table row sums $(n+m,2n)$ and column sums $(m,n,2n)$ with $1\le m\le n$. Its first row has the form
\[
 (a,j,n+m-a-j),\qquad 0\le a\le m,\quad 0\le j\le n.
\]
The six proposals are the two coordinate steps and the step $(1,-1)$, with both signs. The longitudinal coordinate $j$ has range $n$. The third entry ranges from zero at $(m,n)$ to $n+m$ at $(0,0)$. Each second-row entry is a fixed column sum minus its first-row partner, so the maximum range is exactly $n+m$. The quadratic bounds in Chapter~\ref{tri} cannot distinguish any of these widths.

\para{The leading term.}
Write $H=H(1/4)$ for the unit-interval time in Chapter 3. The cell problem on the $m+1$ layers gives speed $(3m+2)/(24(m+1))$ in the coordinate $j/n$. For $m=o(n)$ this yields
\[
 \frac{T}{n^2}=8H\left(1+\frac1{3m+2}\right)+o(1).
\]
For fixed $m$ the coefficient depends on the short column. For $m$ diverging, the displayed correction tends to zero, so an unspecified $o(1)$ error could conceal it.

\para{A two-sided remainder estimate.}
A separate estimate for this rectangular graph gives an absolute constant $C$ such that, uniformly for integers $1\le m\le n^{3/5}$,
\[
 \boxed{\displaystyle
 \left|\frac{T}{n^2}-8H\left(1+\frac1{3m+2}\right)\right|
 \le C\left(\frac1n+\left(\frac{m+1}{n+1}\right)^{3/2}\right).}
\]
In particular, for $m\to\infty$ with $m=o(n^{3/5})$,
\[
 T=8Hn^2+\frac{8H}{3}\frac{n^2}{m}+o(n^2/m).
\]
The rate uses cancellation in the endpoint errors of the corrected walk. The qualitative convergence in Theorem B alone would leave the second term undetermined.

\begin{center}
\small
\begin{tabular}{ll}
\toprule
Short margin & Consequence for $T$ at accuracy $1/4$\\
\midrule
$m=1$ & $(48/5)Hn^2+O(n)$\\
$m=\lfloor\sqrt n\rfloor$ & $8Hn^2+(8H/3)n^{3/2}+O(n^{5/4})$\\
$m=\lfloor n^{3/4}\rfloor$ & $8Hn^2+o(n^2)$\\
\bottomrule
\end{tabular}
\end{center}
The last row illustrates the limit of the estimate. At larger widths the leading term still follows from the diffusion limit, while the error control above no longer resolves the correction.

\chapter{The cost of adding a margin}\label{birkapp}
For a fixed table size with no structural zeros, choose a pair of rows, a pair of columns and one of the two signs uniformly after the holding step. Add one to opposite corners and subtract one from the others. The underlying moves are the rectangle switches in \cite{ds}. The uniform target weights tables equally, even when their entries have very different magnitudes.

Suppose the row and column sums divided by $L$ have positive limits on $r$ rows and $s$ columns, with $r,s\ge2$. All remaining margins are constant or diverge more slowly than $L$. The surviving block has a transportation polytope as its limit. The quadratic form in Theorem A is invariant under permutations of the surviving rows and columns. The original margins need not have those symmetries. The result on the space of matrices with zero row and column sums is a scalar multiple of the identity in the Frobenius metric.

\para{An extra row and column of sum one.}
For a $k\times k$ block with every margin equal to $L$, the limiting domain is the Birkhoff polytope. In the normalization of \cite{birk}, the unaugmented walk has speed $D_0=1/(k-1)^2$. Append one row and one column with sum one. Their intersection either contains the unit or is empty, in which case the two units have $k^2$ possible pairs of locations. The correction on these $k^2+1$ configurations gives
\[
 D_1=\frac{2k^2+5}{(k+1)^2(2k^2+1)}.
\]
For fixed $k\ge3$ and fixed $0<\eps<1$, the limiting domain and its heat mixing time are common to the two chains. The ratio therefore follows without locating the worst starting table.
\[
 \lim_{L\to\infty}\frac{T_{L,1}(\eps)}{T_{L,0}(\eps)}
 =\frac{D_0}{D_1}
 =\left(\frac{k+1}{k-1}\right)^2\frac{2k^2+1}{2k^2+5}.
\]
For $k=3$ this is $76/23$. The added margins carry a vanishing fraction of the mass, yet the augmented walk makes many proposals involving them. A rejected proposal consumes just as much time as a successful exchange.

\para{Scope.}
This comparison holds with $k$ fixed as $L$ grows. An estimate uniform in $k$ would be needed for a simultaneous limit. A second distinction concerns arithmetic. Ordinary transportation constraints are totally unimodular. For affine integer margins, adding an integral table with the prescribed slopes preserves every bounded cell. The bounded projection then stabilizes. The parity effect of Chapter 1 requires different constraints or a more general dependence on size.

\chapter{A lower bound when the dimension grows}\label{diag}
The fixed-dimensional estimates leave open how long an initially concentrated table can keep most of its mass on the diagonal. For a square table with $k$ margins equal to $k$ on either side, the diagonal obstruction in \cite{birk} gives a lower bound of order $k^3\log k$. We extend the same statistic to additional rows and columns and retain the probability of an individual signed proposal.

\para{A finite-size bound.}
Let an $R\times S$ table contain $k$ rows and $k$ columns of sum $k$. On each side the remaining margins have total $B$. Start with $kI_k$ in the distinguished block and put the remaining mass in the opposite block. Set
\[
 p=\frac{1}{R(R-1)S(S-1)} .
\]
For the worst TV distance after $j$ proposals we obtain
\[
 \boxed{\displaystyle d_{\rm TV}(j)\ge
 1-\frac{2}{k}-\frac{2(k+B)}{k^2}\big[(1+pk)^j-1\big].}
\]
The bound is useful while few entries outside the initial diagonal have become positive. For fixed accuracy $0<\eps<1-2/k$ it gives
\[
 T(\eps)\ge
 \frac{\log\!\left(1+(1-\eps-2/k)k^2/[2(k+B)]\right)}
 {\log(1+pk)} .
\]
For $R=S=k$ this recovers the earlier logarithmic obstruction. If $R/k\to r$, $S/k\to s$ with finite limits and $B=O(k^{2-\eta})$, $0<\eta\le1$, it gives
\[
 \liminf_{k\to\infty}\frac{T(\eps)}{k^3\log k}\ge \eta r^2s^2 .
\]

\para{The order of the limits matters.}
Add $k$ rows and $k$ columns of sum $\lfloor\sqrt L\rfloor$ to a $k\times k$ block of margins $L$. At fixed $k$ all $2k$ margins on either side diverge. The isotropic speed is $1/(2k-1)^2$. Combining Theorem B with $k\tau_k^*(\eps)\to1/2$ for the standard Birkhoff heat flow \cite{birk} gives
\[
 \lim_{k\to\infty}\lim_{L\to\infty}\frac{T(\eps)}{kL^2}=2 .
\]
Along $L=k$, the finite-size bound instead gives a liminf of at least $8$ on the scale $k^3\log k$, since $r=s=2$ and $\eta=1/2$. A matching upper bound in this simultaneous regime remains open here.

\chapter{Which conclusions require the diffusion limit?}
\section{A guide by model}
The connection and width results in the preceding chapters specify the scale. The table below gives the additional information supplied by the limit. The comparisons with external work in Chapters 2 and~\ref{old4} concern the specified transition rules. We make no claim of priority for each specialization.

\tab{\begin{tabular}{@{}p{.28\linewidth}p{.62\linewidth}@{}}
\toprule
Model&Conclusion for the half-lazy clock\\\midrule
Interval and box&An endpoint or corner attains the limiting worst distance. The product integral gives every fixed threshold.\\
Site transfers&The graph Laplacian times the signed proposal probability gives the simplex coefficient.\\
Four-factor design&With total $N=4\lambda$, the generator on the five contrasts is $(32/5)\Delta$ on the $N^2$ clock.\\
Network flows&The cycle outer products give the operator on a strict flow body. A fixed bridge contributes no variance.\\
Affine margins&Leading constants are periodic under the hypotheses in Chapter~\ref{period}. Total unimodularity gives period one.\\
Thin tables&Extra unit margins on the two sides of the triangle give a time ratio $78/17$. Adding also a diverging sublinear margin on each side changes it to $250/29$.\\
\bottomrule\end{tabular}}{The first four calculations use a nondegenerate body in the free coordinates. The last two allow collapse.}

\section{What a constant means}
For the design, the answer at level $1/4$ is a unique root of an integral on a five-dimensional simplex, bounded below by $25\log(2)/3024$ in total-count units. Chapter~\ref{design} gives the reduction. For the triangle the reflection group makes a numerical enclosure possible. For the hexagon in Chapter~\ref{old5} the operator is known from the same outer-product calculation, but an enclosure or a maximizing starting point does not follow from that calculation. The scalar speed comparisons avoid both questions when the two chains have a common limit body.

\section{Boundaries of the conclusions}
The choice of clock matters even for an unchanged polytope. The raw rejection walk in Chapter~\ref{old2} has an order theorem. The uniform heat-kernel statement here uses half-laziness, including at very late times. The maximum over starts is also important at decreasing tolerances. Finally, fixed-matrix constants may depend on the entire list of moves. The limit at fixed $k$ followed by a limit over square sizes cannot in general be replaced by a statement uniform over both parameters.

The examples leave three quantitative questions. Can one bound the approach to the heat profile in terms of the offsets and the smallest diverging margin? Which starting points maximize the profile for less symmetric polygons? How wide can a short column be before the second term in Chapter~\ref{thin} changes its form? The estimate proved here separates that term up to $m=o(n^{3/5})$.

\division{II}{Proofs}
\chapter{Finite displacement data}\label{old10}
We establish the uniform geometric estimates of \cite{fib} before turning to the limit. Throughout this argument $B$ is the move list, $M$ the fiber size, and $R$ its graph diameter.
\section{The order on the orthant}
The discrete part of the argument uses two kinds of minimality. A displacement is minimal if no smaller displacement points in the same orthant. A starting state for a prescribed displacement is minimal if a path realizing that displacement cannot be translated down to any smaller starting state, even after replacing the path. The two finite lists answer different questions.

On $\N^m$ write $a\preceq b$ for componentwise inequality.

\begin{lemma}[Dickson]
Every subset of $\N^m$ has finitely many minimal elements. Every point in the subset dominates one of them.
\end{lemma}
\begin{proof}
An infinite sequence of nonnegative integers has an infinite nondecreasing subsequence. If some value repeats infinitely often, take that value. Otherwise each bounded set of values occurs finitely often and we can select a strictly increasing subsequence. Apply this observation successively to each coordinate, retaining the earlier monotonicity. An infinite sequence of distinct minimal elements would contain a comparable pair. Finally the lower box of any given point is finite and a nonempty intersection with the subset has a minimal element.
\end{proof}

\section{A finite conformal list}
For $v,w\in\Z^m$ call $v$ conformal to $w$ if
\[
 v_iw_i\ge0,\qquad |v_i|\le |w_i|\quad(1\le i\le m).
\]
A zero coordinate of $w$ then forces the same zero in $v$. In each of the $2^m$ closed orthants take the nonzero integer kernel elements minimal under this partial order. Let $\mathcal G$ be the union with duplicates removed. These are the Graver moves, including both signs.

\begin{lemma}\label{le:conf}
The set $\mathcal G$ is finite. Every $w\in\ker_{\Z}A$ has a representation
\[
 w=\sum_{g\in\mathcal G} n_g g,\qquad n_g\in\N,
\]
with every summand conformal to $w$.
\end{lemma}
\begin{proof}
Absolute values identify each closed orthant with $\N^m$ on integer points. Apply Dickson's lemma. For $w\ne0$, choose a minimal nonzero kernel element below it in that orthant. Subtract it. The residual is still in the same orthant and has strictly smaller integer one-norm. Induction terminates. Group repeated terms. For zero take all coefficients zero.
\end{proof}

Every partial sum in any order has each coordinate between zero and the corresponding coordinate of $w$. This fact will protect nonnegativity even when both endpoints lie on the boundary.

\section{A universal connecting list}
Write $g=g^+-g^-$ with $g^+_i=\max(g_i,0)$ and $g^-_i=\max(-g_i,0)$. The equality
\[
 Ag^+=Ag^-
\]
gives the smallest nonnegative pair with displacement $g$ in the sense of coordinatewise translation. If $x+g\ge0$ then $x\ge g^-$.

Taking $w=y-x$ in Lemma~\ref{le:conf}, each partial sum added to $x$ stays nonnegative. This proves that $\mathcal G$, with signs identified, is a Markov basis. In particular every fixed matrix has some finite universal connecting list. The walk considered here may use a much smaller list $B$.

A common way to compare the two lists is to pick a path from $g^-$ to $g^+$ in the fiber of $Ag^-$ and then translate it. For a Markov basis $B$ the path is available. Without this universal property it may fail to exist. A state with extra resources can still realize the displacement. The next argument records exactly how much extra slack can be necessary without tying it to a particular right hand side.

\section{The set of legal starts}
For $h\in\Z^m$ put
\[
 S_h=\{u\in\N^m:u\leadsto u+h\text{ by signed }B\text{ steps in }\N^m\}.
\]
Feasibility of the endpoint is part of the definition. A path automatically stays in the fiber of $Au$. If $S_h$ is empty we have no requirement for this displacement.

\begin{lemma}[Local replacement]\label{le:replace}
For each finite $J$ there is $T_J<\infty$ such that whenever $\norm h\le J$ and $u\in S_h$, one can reach $u+h$ from $u$ in at most $T_J$ steps. All states on this route lie within maximum-norm distance $LT_J$ of $u$.
\end{lemma}
\begin{proof}
Translating an entire legal path by any $v\in\N^m$ gives another legal path. Hence $S_h$ is upward closed. Choose one witnessing path at each of its finitely many minimal elements. There are only finitely many $h$ to consider. Take $T_J$ to be the largest length chosen, or one if larger. For $u\in S_h$, select a minimal $a\preceq u$ and translate its path by $u-a$. Each step changes each coordinate by at most $L$, proving the last assertion.
\end{proof}

The witnessing paths are chosen across all right hand sides simultaneously. No bound on their total number or their length is assumed in advance.

\section{When a move needs slack}
Take $A=(1,1)$ and use the two moves
\[
 2(1,-1),\qquad 3(1,-1).
\]
At total one the two states cannot communicate. At total three the first coordinate follows the graph below.

\fig{\begin{tikzpicture}[scale=1.14]
\foreach \i in {0,1,2,3}{
\fill[navy] (2*\i,0) circle(2.5pt);
\node[below] at (2*\i,0) {$\i$};}
\draw[sea,thick] (0,0) .. controls (1,1.6) and (3,1.6) .. (4,0);
\draw[sea,thick] (2,0) .. controls (3,-2) and (5,-2) .. (6,0);
\draw[rust,thick] (0,0) .. controls (1,3) and (5,3) .. (6,0);
\end{tikzpicture}}{The path from 0 to 1 can use the intermediate state 3. At total one this state is absent.}

The interval remains connected at every larger total because the new right endpoint connects back by subtracting two. In particular, starting at $(0,3)$ one can gain one in the first coordinate via $(3,0)$. Subtracting the common part $(0,2)$ of the endpoints would force a path in the disconnected fiber of total one.

This demonstrates why taking minimal elements among all attainable starts is essential. Merely checking nonnegativity of the two proposed endpoints after a downward translation would lose information about the allowed paths.

\chapter{Following a real segment}\label{old11}
\section{Rounding without leaving a fiber}
Let $x,y\in F$ and fix a conformal decomposition of $y-x$. Use the same decomposition at every time parameter $u\in[0,1]$. Set
\[
 z(u)=x+\sum_g\lfloor u n_g\rfloor g,
 \qquad \ell(u)=(1-u)x+uy.
\]
Since the coefficients of $z(u)-x$ are bounded by the original counts, $z(u)$ lies in the coordinate box between the endpoints. The equality constraints hold exactly. Consequently
\[
 z(0)=x,\quad z(1)=y,\quad z(u)\in F.
\]
With $J_0=\sum_{g\in\mathcal G}\norm g$ we have
\[
 \norm{z(u)-\ell(u)}
 \le\sum_g\{un_g\}\norm g\le J_0,
\]
where braces denote fractional part. The error depends on the number of distinct primitive directions and their lengths. The multiplicities do not enter. Rounding each coordinate of $\ell(u)$ separately would generally violate $Az=b$.

The rounded point need not lie on the path ultimately used by a random walk. Its role is to specify checkpoints which are legal states. The actual path from one checkpoint to the next will use only moves from $B$.

\section{A common clock}
\begin{lemma}[Paths in a fixed tube]\label{le:tube}
Let $q_0$ be any positive integer at least $\norm{x-y}$. There is a path divided into $q_0$ successive blocks of length at most a fixed $T$. Every vertex of block $i$, $0\le i<q_0$, is within
\[
 W_0=J_0+LT
\]
in maximum norm of $\ell(i/q_0)$. Empty blocks are allowed.
\end{lemma}
\begin{proof}
At times $i/q_0$ the real segment advances by at most one in maximum norm. The rounded points thus differ by at most $1+2J_0$. They belong to the same connected fiber, so their displacement is attainable from the earlier point. Apply Lemma~\ref{le:replace} with $J=1+2J_0$ and set $T=T_J$. The distance bound follows by adding the rounding error and the possible excursion within the block.
\end{proof}

\fig{\begin{tikzpicture}[scale=.82]
\fill[sea!10] (0,-.75)--(8,2.25)--(8,3.75)--(0,.75)--cycle;
\draw[sea,dashed,thick] (0,0)--(8,3);
\draw[navy,thick] (0,0)--(1,0)--(1,.6)--(3,.6)--(3,1.4)--(5,1.4)--(5,2)--(6,2)--(6,2.8)--(8,2.8)--(8,3);
\foreach \x/\y in {0/0,1/.6,3/1.4,5/2,6/2.8,8/3}\fill[rust] (\x,\y) circle(2.8pt);
\end{tikzpicture}}{Schematic path with checkpoints. The width of the shaded tube is independent of the length of the segment.}

\section{Metric consequences}
Every step travels at most $L$ in maximum norm. Conversely take $q_0=\norm{x-y}$ for distinct integer states. The tube lemma gives
\[
 \norm{x-y}/L\le d_b(x,y)\le T\norm{x-y}.
\]
In particular $R\asymp D$. We use $H=T$ henceforth.

The assertion also has a local version. If $x,y$ lie in $Q(o,r)$, both are within maximum-norm distance $Lr$ of $o$. Convexity of the real norm ball places the segment there too. The block construction stays within $Lr+W_0$ in that norm. Applying the metric estimate between $o$ and each visited vertex places the path in
\[
 Q(o,A_0r),\quad A_0=\max(1,H(L+W_0)),
 \qquad r\ge1.
\]
This conversion uses the global distance on the whole graph. It makes no claim about a shortest path in the smaller induced subgraph.

The ability to choose the same $q_0$ for all pairs in a ball will be used in the variance estimate. If paths were parametrized only by their individual lengths, counting incidences at a prescribed time could incur an extra summation over those lengths.

\section{A coordinate obstruction}
We record a limitation on changes of lattice basis. For an integer $a\ge2$ take the simplex with vertices
\[
 0,\quad e_1,\quad e_2,\quad(1,1,a)
\]
in three dimensions. In coordinates $(u,v,w)$ it is cut out by
\[
 w\ge0,\quad au-w\ge0,\quad av-w\ge0,\quad
 a-au-av+w\ge0.
\]
Indeed $w/a$, $u-w/a$, $v-w/a$ and $1-u-v+w/a$ are its barycentric weights. If $0<w<a$ is integral then $u,v\ge1$ while $u+v<2$. At $w=0$ the first three vertices remain, and at $w=a$ only the last one. Thus the four vertices exhaust the lattice points.

The three differences from zero form a matrix of determinant $a$. The subgroup of all differences has index $a$ in $\Z^3$. An integral change of basis preserves this index. If the coordinate-neighbor graph were connected, its paths would express all differences using the coordinate axes that occur as edges. Full real affine dimension requires that all three axes occur. The difference subgroup would then contain all unit vectors, contradicting the index.

\section{An obstruction at unbounded width}
Introduce a vector $s$ of four nonnegative slacks equal to the four left sides of the preceding inequalities. With $v_0=(u,v,w)$ this gives
\[
 s-Hv_0=(0,0,0,a)^\top,
 \quad H=\begin{pmatrix}
 0&0&1\\ a&0&-1\\ 0&a&-1\\ -a&-a&1
 \end{pmatrix}.
\]
The integer kernel of this matrix presentation is exactly $\{(z,Hz):z\in\Z^3\}$. Projection onto the original coordinates is a lattice isomorphism. The index obstruction therefore survives in the slack presentation.

Adjoin a pair $j+j'=N$. The resulting product has integer kernel rank four and integer states of full affine dimension for $N\ge1$. Their difference subgroup still has index $a$. The width diverges with $N$ for the same fixed matrix. Use a Graver list to obtain connectivity for every right hand side.

This example distinguishes the intrinsic move graph from nearest-neighbor graphs after changes of coordinates. It does not exclude proving estimates by comparison to a different lattice domain with additional points. The distinction matters in reading the lattice convexity discussion of \cite{dhs}. The proof of the fiber estimates uses only the two finiteness lemmas and the path construction given here.

\chapter{Volumes at all scales}\label{old12}
\section{The contraction argument}
Let
\[
 U(x,r)=\{y\in F:\norm{x-y}\le r\}.
\]
To compare radii $r$ and $2r$, contract each point toward $x$ by the same factor. The rounded segment construction makes the image integral.

\begin{lemma}
For a constant $C_U$ depending only on $A$,
\[
 |U(x,2r)|\le C_U|U(x,r)|,\qquad r>0.
\]
\end{lemma}
\begin{proof}
If $r\ge2J_0$, choose for each $y\in U(x,2r)$ its rounded point at time $1/4$. It lies within $r/2+J_0\le r$ of $x$. Two points with the same image have one-quarter of their difference bounded by $2J_0$ in maximum norm. Their distance is at most $8J_0$. A set of integer points of that diameter contains at most $(8J_0+1)^m$ points. Counting preimages proves the inequality. When $r<2J_0$, count all points of the enclosing box of radius $2r$ and use $|U(x,r)|\ge1$.
\end{proof}

This argument needs no lower bound on the volume of a real slice. A slice may lie in a face of the orthant, or its integer points may occupy only a few layers.

\section{Changing the metric}
The two inclusions
\[
 U(x,r/H)\subseteq Q(x,r)\subseteq U(x,Lr)
\]
give the desired doubling in graph distance. Indeed, with $j=\lceil\log_2(2LH)\rceil$,
\begin{align*}
 V(x,2r)&\le |U(x,2Lr)|\\
 &\le C_U^j |U(x,r/H)|\le C_U^j V(x,r).
\end{align*}
Enlarge $C_V$ if necessary so $C_V\ge2$, and set $p=\log_2 C_V$. Iterating with the least integer number of doublings gives
\[
 V(x,a r)\le C_V a^p V(x,r),\qquad a\ge1.
\]
This exponent need not be an actual dimension. It only records an upper rate of volume growth. We obtain
\[
 V(x,r)\ge C_V^{-1} M (r/R)^p,\quad 0<r\le R.
\]
At radius one a vertex has at most $2s$ neighbors, so
\[
 M\le C_V(1+2s)R^p.
\]
This last inequality will ensure that a radius selected by a smoothing argument never has to be smaller than one.

\section{Packing and overlap}
Fix $r\ge1$. Choose a maximal family $x_i$ with pairwise distances greater than $r$. Since the graph is finite this can be done greedily. The balls $Q_i=Q(x_i,r)$ cover the graph. The balls of radius $r/2$ about the same centers are disjoint.

\begin{lemma}\label{le:pack}
Every point belongs to at most $C_V^4$ of the balls $Q(x_i,2r)$.
\end{lemma}
\begin{proof}
If $z\in Q(x_i,2r)$, the ball of radius $r/2$ about $x_i$ lies in $Q(z,3r)$. Conversely $Q(z,3r)\subseteq Q(x_i,5r)$. Four doublings from $r/2$ suffice to reach $5r$. Thus each disjoint small ball has at least $C_V^{-4}V(z,3r)$ points. Summing proves the claim.
\end{proof}

The same overlap bound works for edges counted in the induced subgraphs. Any ball containing the two ends contains the first end. For nonnegative numbers $a_x$ we will also use
\[
 \sum_i\Big(\sum_{x\in Q_i}a_x\Big)^2
 \le C_V^8\Big(\sum_x a_x\Big)^2.
\]
Here the overlap constant can enter twice, once for each copy of the sum.

\section{A thin rectangular example}
Consider the counting measure on a rectangle with side lengths $h$ and $n$, $1\ll h\ll n$. At a corner the maximum-norm ball has exact volume
\[
 (1+\min(h,\lfloor r\rfloor))(1+\min(n,\lfloor r\rfloor)).
\]
Each factor doubles at most twice in size when the radius doubles. The growth exponent changes across the two side scales.

\fig{\begin{tikzpicture}[scale=.92]
\draw[->] (0,0)--(8,0) node[below] {$\log r$};
\draw[->] (0,0)--(0,5.5);
\node[anchor=west] at (.1,5.35) {$\log |U|$};
\draw[sea,very thick] (0,0)--(2,2.4)--(6,4.8)--(7.8,4.8);
\draw[navy,dashed] (2,0) node[below]{$\log h$}--(2,2.4);
\draw[navy,dashed] (6,0) node[below]{$\log n$}--(6,4.8);
\node[rust] at (1.9,1) [right] {two free axes};
\node[rust] at (4,4.45) {one free axis};
\end{tikzpicture}}{Schematic log-volume plot. The two slopes have ratio two. The final plateau is the whole state space.}

A lower estimate based on a uniform full-dimensional inscribed ball would deteriorate with $h/n$. The bounded multiplicity proof retains a fixed constant throughout.

\chapter{A local variance bound}\label{old13}
\section{An identity for ordered pairs}
Fix $Q=Q(o,r)$, $r\ge1$, and write $v=|Q|$. Expanding both sides gives
\[
 \sum_{x\in Q}(f(x)-f_Q)^2
 =\frac1{2v}\sum_{x,y\in Q}(f(x)-f(y))^2.
\]
The sum on the right is over ordered pairs. Set $q_0=\lceil 2Lr\rceil$ and invoke the tube lemma for each such pair. The resulting paths lie in $S=Q(o,A_0r)$ and have length at most $Tq_0$.

For an unoriented edge $e$ let $N_i(e)$ count traversals, including repetitions, in block $i$ over all ordered pairs. We claim
\[
 N_i(e)\le C v.
\]
This estimate controls a path family rather than a single path. The key is that fixing just one endpoint of a path restricts the choice of the other endpoint to a bounded set. Which endpoint to fix changes at the halfway time.

\section{Counting traversals}
Let $z$ be one endpoint of $e$ and write $u=i/q_0$. If block $i$ uses $e$ then
\[
 \norm{(1-u)x+uy-z}\le W_0.
\]
For $u\le1/2$, fix $y$. The possible first endpoints satisfy
\[
 \left\|x-\frac{z-uy}{1-u}\right\|_\infty
 \le 2W_0.
\]
There are at most $(4W_0+2)^m$ such integer vectors. There are $v$ choices for $y$. Each block can traverse the edge at most $T$ times. For $u>1/2$ fix $x$ instead and solve for $y$. It follows that
\[
 \sum_{i=0}^{q_0-1}N_i(e)\le q_0 T (4W_0+2)^m v.
\]

\fig{\begin{tikzpicture}[scale=.9]
\fill[sea!15] (1,1) rectangle (2,2);
\foreach \a in {1,1.25,1.5,1.75,2}
\draw[sea] (1.5,\a)--(8,1.5);
\fill[rust] (8,1.5) circle(3pt) node[right]{$y$};
\draw[navy,dashed] (3.5,.5)--(3.5,2.5);
\node at (1.5,.6) {$x$};
\node at (3.5,2.9) {fixed block};
\end{tikzpicture}}{At an early block the segment still retains at least half of a change in the first endpoint. A bounded target window permits a bounded set of starting points.}

\section{Summing along paths}
Let $\nabla_e f=f(u)-f(v)$ after giving each edge an arbitrary orientation. For the path $\eta_{xy}$, telescoping and Cauchy--Schwarz yield
\[
 (f(x)-f(y))^2\le Tq_0\sum_{e\in\eta_{xy}}|\nabla_e f|^2.
\]
An empty path contributes zero. Insert the traversal count in the pair identity to get
\begin{align*}
 \sum_Q|f-f_Q|^2
 &\le \tfrac12 T^2 q_0^2 (4W_0+2)^m
 \sum_{e\subset S}|\nabla_e f|^2\\
 &\le C r^2\E_S(f).
\end{align*}
The second step uses $q_0\le(2L+1)r$ and the edge weight $1/(4s)$. Each of the two powers of $r$ has a different origin. One comes from the length of a path and one from the number of possible blocks at which an edge is used.

The estimate already suffices on the entire graph. When $r=R$ the energy on the right is global and no enlargement needs to be tracked. To obtain the stated local theorem we next reduce the enlargement from $A_0$ to two.

\section{Joining neighboring averages}
Put $a=r/(4A_0)$. Suppose first $a\ge2$. Take a maximal subset of centers in $Q$ at pairwise distance greater than $a$. Balls $S_i$ of radius $a$ cover $Q$. Disjoint balls of radius $a/2$ lie in $2Q=Q(o,2r)$. Each has volume at least a fixed multiple of $v$, by doubling from $a/2$ to $2r$ at its center. Thus there are boundedly many centers.

Link centers at distance at most $3a$. To see connectivity, take any shortest path from a center to $o$. It remains in $Q$. Map each of its vertices to a nearest center using a fixed tie rule. Consecutive images have distance at most $2a+1\le3a$. All paths terminate at the same image of $o$.

For a link $i,j$, both $S_i,S_j$ lie in $U_i=Q(x_i,4a)$. The previous inequality at radius $4a$ uses edges within $Q(x_i,r)\subseteq2Q$. Jensen's inequality gives
\begin{align*}
 |f_{S_i}-f_{S_j}|^2
 &\le \frac C v\sum_{U_i}|f-f_{U_i}|^2\\
 &\le \frac{Cr^2}{v}\E_{2Q}(f).
\end{align*}
The constants depend on $A_0$ through a fixed number of doublings.

\section{Completing the local estimate}
Choose a reference center $x_1$. Chaining the last bound along a shortest path of links and using the bounded number of centers gives
\[
 |f_{S_i}-f_{S_1}|^2\le Cr^2\E_{2Q}(f)/v.
\]
Also $\sum_{S_i}|f-f_{S_i}|^2$ is no larger than the error around $f_{U_i}$, hence at most $Cr^2\E_{2Q}(f)$. Since $S_i\subseteq 2Q$, its size is at most $C_Vv$. Therefore
\begin{align*}
 \sum_Q |f-f_Q|^2
 &\le \sum_i\sum_{S_i}|f-f_{S_1}|^2\\
 &\le Cr^2\E_{2Q}(f).
\end{align*}
In the first line we used that the mean minimizes squared error.

When $1\le r<8A_0$, the number of states in the ball is bounded by the number of integer points in a box of radius $8LA_0$. Join each state to $o$ by a shortest path inside $Q$. Cauchy--Schwarz and bounded edge multiplicity give the same bound around $f(o)$, hence around the mean. When $r<1$ the variance is zero.

This proves Theorem~\ref{th:geo}. All preceding bounds hold without any global Markov basis condition beyond connectivity for the fiber being estimated.

\chapter{Relaxation and slow coordinates}\label{old14}
\section{Energy conventions}
Let $\langle f,g\rangle=\sum_{x\in F}f(x)g(x)$ and $\|f\|_p$ denote the counting-measure norms in Chapters~\ref{old14}--\ref{old17}. We use a subscript $\pi$ when averaging against $1/M$. For any real function $f$,
\begin{align*}
 \langle f,(I-P)f\rangle
 &=\tfrac12\sum_{x,y}P(x,y)(f(x)-f(y))^2\\
 &=\E_F(f).
\end{align*}
Symmetry permits exchange of the two endpoints in the squared terms. The diagonal cancels. The normalized form is $\E_F(f)/M$. Writing $\bar f=M^{-1}\sum_x f(x)$, diagonalization yields
\[
 \gamma=\inf_{f\ \mathrm{nonconstant}}
 \frac{\E_F(f)}{\sum_x(f(x)-\bar f)^2}.
\]
To see this explicitly, expand $f-\bar f$ in an orthonormal eigenbasis on the perpendicular complement of the constants. The quotient is a weighted mean of $1-\lambda_j$, $j\ge2$. The smallest value occurs for a second eigenfunction.

Taking radius $R$ in the local inequality makes both balls the full graph. Hence $\gamma\ge1/(C_PR^2)$. The metric comparison turns this into $\gamma\gtrsim D^{-2}$.

\section{A matching test function}
Choose a coordinate $i$ and states $x_-,x_+$ with
\[
 (x_+)_i-(x_-)_i=D.
\]
Set $U_-=U(x_-,D/4)$ and $U_+=U(x_+,D/4)$. Doubling twice at each center gives
\[
 |U_-|,\ |U_+|\ge M/C_U^2.
\]
For $f(x)=x_i$ we have $f(v)-f(u)\ge D/2$ whenever $u\in U_-$ and $v\in U_+$. Taking independent uniform states and retaining both orders of these two events gives
\[
 \V_\pi f=\frac1{2M^2}\sum_{u,v}(f(v)-f(u))^2
 \ge \frac{D^2}{4C_U^4}.
\]
An accepted proposal changes $f$ by at most $L$, and a rejection leaves it unchanged. Thus $\E_F(f)/M\le L^2/2$. Inserting this function in the quotient gives
\[
 \gamma\le 2L^2 C_U^4 / D^2.
\]

An exceptional outlier could in principle carry the entire diameter of a general graph. The doubling inequality at the two extrema rules out such an outlier for these fibers. The argument uses the distribution of the coordinate, with no assumption about where its mean lies.

\section{From a slow mode to a time lower bound}
Choose a real eigenfunction $\phi$ at $\lambda_2$, normalized by $\max|\phi|=1$, and a state $x_*$ where $\phi(x_*)=1$, changing its sign if needed. Its mean vanishes, so
\[
 \lambda_2^t=\sum_y\phi(y)(P^t(x_*,y)-\pi(y))
 \le2d_P(t).
\]
When $D$ is large, $0<\gamma\le1/2$ and
\[
 -\log(1-\gamma)=\int_0^\gamma\frac{du}{1-u}\le2\gamma.
\]
At a mixing time for $\eps$ it follows that
\[
 \mix(\eps)\ge \frac{\log(1/(2\eps))}{2\gamma}
 \ge \frac{\log(1/\eps)}{4\gamma}.
\]
The last step is exactly where the choice $\eps\le1/4$ is convenient.

This proof does not identify the worst state. In particular, an extremum of the slowest eigenfunction is only a witness for the lower bound. A mixture of faster modes may make another point worse at a particular finite time. The distinction matters when attempting a leading constant calculation.

\chapter{Smoothing a point mass}\label{old15}
\section{The logarithm to remove}
At a fixed starting state $x$, set $f_t(y)=P^t(x,y)$ and
\[
 u_t=M\|f_t\|_2^2.
\]
We have $u_0=M$, $u_t\ge1$ and
\[
 u_t-1=M\sum_y(f_t(y)-1/M)^2.
\]
Contraction on mean-zero functions gives
\[
 d_P(t)\le\tfrac12\sqrt{M-1}(1-\gamma)^t.
\]
This is useful after the initial concentration has dissipated. Used at time zero it gives an unnecessary factor of order $\log M$ in the upper bound for fixed precision.

The plan is to control $u_t$ while it is large by estimating $f_t$ on many small balls. At a given radius the local inequality controls the fluctuation about a local mean. The total mass controls those means. Small balls give a favorable coefficient of the energy. Large balls give a favorable coefficient of the total mass. Choosing the radius at each time trades these two errors against each other.

\section{A family of interpolation inequalities}
\begin{lemma}\label{le:nash}
There are constants $C,p$ such that, simultaneously for $1\le r\le R$ and all real $f$,
\[
 \|f\|_2^2\le C\left(r^2\E_F(f)
 +\frac1M(R/r)^p\|f\|_1^2\right).
\]
\end{lemma}
\begin{proof}
Cover $F$ by the balls of Lemma~\ref{le:pack}. On each ball use the exact decomposition
\[
 \sum_{Q_i}f^2=\sum_{Q_i}(f-f_{Q_i})^2+
 \frac1{|Q_i|}\Big(\sum_{Q_i}f\Big)^2.
\]
Summing the first terms costs at most $C_PC_V^4r^2\E_F(f)$ by edge overlap. In the second terms replace $f$ by $|f|$ before squaring. The inverse ball volume is bounded by $C_V(R/r)^p/M$ from uniform growth. The sum of squared masses is at most $C_V^8\|f\|_1^2$. Combining gives the claim.
\end{proof}

This family is a finite-volume version of a Nash inequality. At scales close to the diameter the mass term cannot be discarded, as is seen by substituting a constant function.

\section{Dissipation in one step}
For a probability vector $f_t$, symmetry gives $f_{t+1}=Pf_t$ when written as a column. Thus
\begin{align*}
 u_t-u_{t+1}
 &=M\langle f_t,(I-P^2)f_t\rangle\\
 &\ge M\langle f_t,(I-P)f_t\rangle
 =M\E_F(f_t).
\end{align*}
The scalar inequality is $1-z^2\ge1-z$ for $z\in[0,1]$. This is why additional holding is convenient for the first proof.

Increase the constant $C$ in Lemma~\ref{le:nash} so that $M\le 2CR^p$ and $C\ge1$. If $u_t>2C$, choose
\[
 r_t=R(2C/u_t)^{1/p}.
\]
Then $1\le r_t<R$ because $u_t\le M$. As $\|f_t\|_1=1$, the mass contribution to the inequality after multiplication by $M$ is exactly $u_t/2$. Rearranging leaves
\[
 u_t-u_{t+1}\ge\frac{u_t}{2Cr_t^2}
 =\frac{u_t^{1+2/p}}{2C(2C)^{2/p} R^2}.
\]
The numerator grows superlinearly with the concentration. This compensates for the size of the starting value.

\section{Summing without a volume loss}
Write $a=2/p$ and $c_0=(2C)^{-1-a}$. Since $u_t$ is nonincreasing and positive, whenever $u_t>2C$,
\begin{align*}
 u_{t+1}^{-a}-u_t^{-a}
 &=a\int_{u_{t+1}}^{u_t}s^{-a-1}\,ds\\
 &\ge a u_t^{-a-1}(u_t-u_{t+1})\\
 &\ge ac_0/R^2.
\end{align*}
The left side telescopes and $u_t^{-a}\le1$. It follows that after at most $t_0=\lceil R^2/(ac_0)\rceil+1$ steps we have $u_{t_0}\le 2C$ uniformly in the initial point.

\fig{\begin{tikzpicture}[scale=.88]
\draw[->] (0,0)--(8,0) node[below] {$t/R^2$};
\draw[->] (0,0)--(0,4.2);
\node[right] at (0,4.1) {$u_t^{-a}$};
\draw[dashed,navy] (0,2.3) node[left] {$\scriptstyle(2C)^{-a}$}--(7.6,2.3);
\draw[thick,sea] (0,.16)--(4,2.3);
\draw[very thick,rust] (0,.16) .. controls (1,1.7) and (2,2.7) .. (3,3.1) .. controls (5,3.8) and (6,3.8) .. (7.5,3.8);
\end{tikzpicture}}{The green line illustrates the lower bound on the transformed concentration up to its first threshold crossing. The orange trajectory is schematic.}

\section{Contraction after smoothing}
Let $h=f_{t_0}-1/M$. Its mean is zero and
\[
 M\|h\|_2^2=u_{t_0}-1\le 2C-1.
\]
After another $j$ steps,
\begin{align*}
 \|P^{t_0+j}(x,\cdot)-\pi\|_{\tv}
 &\le \tfrac12\sqrt M\|P^j h\|_2\\
 &\le \tfrac12\sqrt{2C-1}\,e^{-\gamma j}.
\end{align*}
This holds for every $x$, with the same $t_0,C$. Taking
\[
 j=\left\lceil\gamma^{-1}\log\frac{\sqrt{2C}}{2\eps}\right\rceil
\]
and using $R\asymp D$ gives the upper bound of Theorem~\ref{th:main}. The earlier coordinate argument proves the lower bound for large $D$. For the remaining bounded widths the initial distance is $1-1/M\ge1/2$. This suffices for the fixed-threshold lower bound and completes the proof.

The estimate also implies the useful return probability bound
\[
 \max_x P^{2t_0}(x,x)\le 2C/M.
\]
Indeed symmetry makes this diagonal entry equal to $\sum_y P^{t_0}(x,y)^2$. It will transfer directly to the original rejection walk.

\chapter{Removing the extra holding}\label{old16}
\section{Why the lower spectral edge matters}
An alternating eigenfunction can have small mean yet survive many iterations if the corresponding eigenvalue lies close to $-1$. The gap $1-\lambda_2(K)$ alone would miss this phenomenon. For a fiber with two states and a single unit direction, rejection already produces a loop at each state. In a large fiber, loops may occur on a small part of the boundary. We have to show that even there the damping of an alternating mode is fast enough.

Consider the signless quadratic form
\[
 \mathcal S(f)=\langle f,(I+K)f\rangle
 =\tfrac12\sum_{x,y} K(x,y)(f(x)+f(y))^2.
\]
An off-diagonal edge contributes its transition probability times the squared sum. At a loop the contribution is $2K(x,x)f(x)^2$. The latter term controls the boundary value needed for a one-dimensional telescoping argument.

\section{Chains along a direction}
Fix one $g\in B$. Decompose the states into maximal strings
\[
 v_1,v_2,\ldots,v_l,\qquad v_{j+1}=v_j+g.
\]
Each string belongs to a coset of $\Z g$. The allowable integer coefficients form an interval by the coordinate inequalities. A nonzero integer coordinate of $g$ gives $l\le D+1$. A singleton is allowed. At $v_1$ the proposal $-g$ fails, so $K(v_1,v_1)\ge1/(2s)$.

For $a_j=(-1)^{j-1}f(v_j)$,
\[
 a_j=a_1+\sum_{i=1}^{j-1}(a_{i+1}-a_i).
\]
Cauchy--Schwarz, followed by summation in $j$, gives
\[
 \sum_{j=1}^l f(v_j)^2\le
 l^2\left[f(v_1)^2+\sum_{i<l}(f(v_i)+f(v_{i+1}))^2\right].
\]
Distinct strings share no vertices and none of these edges. Summing and comparing with $\mathcal S$ yields
\[
 \|f\|_2^2\le2s(D+1)^2\mathcal S(f).
\]
In particular $1+\lambda_{\min}(K)\gtrsim D^{-2}$. Together with $1-\lambda_2(K)=2\gamma$ this proves the desired absolute gap estimate.

\section{A diagonal comparison}
A second obstacle is removing the factor $\sqrt M$ for $K$. Its one-step dissipation need not dominate the form of $I-K$. Use instead the symmetric matrix
\[
 T_-=(I-K)/2.
\]
It has possibly negative entries, but entrywise $|T_-|\le P$. Expanding a product along paths gives $|T_-^j(x,y)|\le P^j(x,y)$.

For $-1\le z\le1$,
\[
 z^{2j}\le\left(\frac{1+z}2\right)^j
          +\left(\frac{1-z}2\right)^j.
\]
Indeed $z^2\le (1+|z|)/2$. By applying the scalar inequality in an orthonormal eigenbasis, the matrix $P^j+T_-^j-K^{2j}$ is positive semidefinite. In particular,
\[
 K^{2j}(x,x)\le P^j(x,x)+T_-^j(x,x)\le 2P^j(x,x).
\]
The first inequality is required only on the diagonal. Positive semidefinite order alone would not imply a comparison of all the individual entries.

\section{Finishing the rejection theorem}
Take $j=2t_0$ in the last estimate. By the diagonal bound for $P$,
\[
 M\sum_y K^j(x,y)^2=MK^{2j}(x,x)\le4C.
\]
Applying absolute spectral contraction on the mean-zero subspace now gives
\[
 d_K(j+u)\le\tfrac12\sqrt{4C-1}\,\rho(K)^u.
\]
The lower bound follows by applying the eigenfunction argument to an eigenvalue of modulus $\rho(K)$. This proves Theorem~\ref{th:raw}. In particular, every connected finite fiber is aperiodic for this rejection rule.

If direction $g$ has fixed weight $p_g>0$, set $p_*= \min_g p_g$. The off-diagonal weights of $P$ are bounded below by $p_*/4$. The energy comparison in the path proof and the string bound at a rejected endpoint therefore change only by fixed factors. Symmetry, positivity of the lazy spectrum and the diagonal comparison are unchanged. This proves the weighted assertion.

\tab{\begin{tabular}{lll}\toprule
Step&Lazy walk&Rejection walk\\\midrule
Gap at $+1$&global variance&affine identity\\
Gap at $-1$&automatic&alternating strings\\
Initial smoothing&local variance&diagonal bound\\
Final decay&$1-\gamma$&$\rho(K)$\\
\bottomrule\end{tabular}}{The rejection argument uses both ends of the spectrum.}

\chapter{A heat kernel interpretation}\label{old17}
\section{Checking the graph hypotheses}
We give the deduction of Corollary~\ref{co:heat}. In the weighted graph formulation take $\mu_{xy}=P(x,y)$, retaining loops. Each vertex has weight $\sum_y\mu_{xy}=1$. The measure of a ball is therefore exactly its cardinality. There are at most $2s$ distinct other neighbors. Every positive off-diagonal transition is $1/(4s)$, and every loop has weight at least $1/2$.

The two geometric estimates of Theorem~\ref{th:geo} give volume doubling and the scale-invariant ball Poincar\'e inequality. The factors of two used in summing over oriented or unoriented edges are constants. The counting measure means in that theorem are precisely the weighted graph means. Thus the two-sided Gaussian estimate of \cite{del} gives the corollary with constants controlled by the data in those hypotheses. Balls with radius at least $R$ already contain every vertex.

This route gives pointwise information beyond what is required for mixing. The direct proof in the preceding chapters gives the time bound without relying on the form in which an infinite-volume heat kernel result is stated.

\section{Finite volume in the Gaussian estimate}
There is a technical point concerning the use of \cite{del}. Its infinite graph formulation suffices. Give the product of the fiber and $\Z$ the independent simultaneous transition rule. Use probabilities $1/4,1/2,1/4$ on the integer line. Each ball is the product of balls of the same radius because holding is available in both factors. Averaging first in the fiber and then along the interval proves the product Poincar\'e inequality by variance decomposition. The interval estimate follows by telescoping. Every horizontal and vertical edge retains a fixed fraction of its weight.

For precision, the complete transfer argument is given in Lemma~\ref{lem:transfer} below. Substitute $F,P$ for the square table graph and kernel there, and use Theorem~\ref{th:geo} for the two geometric estimates. No lower volume power with a prescribed dimension occurs in that argument. This distinction matters when a ball grows in several dimensions up to a transverse scale and in fewer dimensions thereafter.

\section{A second mixing argument}
For $t=R^2$ and every $x,y$, the Gaussian lower estimate implies
\[
 P^t(x,y)\ge\alpha/M
\]
for a fixed $0<\alpha<1$. In fact $V(x,R)=M$ and the exponent is at worst a fixed negative constant. With $\Pi(x,y)=1/M$, write
\[
 P^t=\alpha\Pi+(1-\alpha)S.
\]
The residual $S$ is stochastic and preserves $\pi$. Since $S\Pi=\Pi S=\Pi$, the distance after $j$ blocks is bounded by $(1-\alpha)^j$. This gives the same precision dependence as in Theorem~\ref{th:main}.

One may read this calculation as a coupling. At each block boundary toss a coin of success probability $\alpha$. On success give both walks a common uniform state. On failure use their respective rows of $S$. This construction certifies a rate of convergence. Implementing the coupling literally would require access to the very uniform sampler being studied.

\section{What remains uniform}
The proof gives uniform estimates over an entire class of right hand sides. It is useful to list the quantities that enter the comparison constants.

\tab{\begin{tabular}{p{.25\linewidth}p{.57\linewidth}}\toprule
Quantity&Origin\\\midrule
$L$&Largest displacement in one step.\\
$J_0$&Sum of the lengths of finitely many conformal primitive moves.\\
$T$&Longest selected witness for a start minimal at a displacement of size at most $1+2J_0$.\\
$C_U$&Multiplicity of rounded contractions.\\
$C_V$&Change from coordinate balls to graph balls.\\
$C_P$&Tube width, path length, proposal weights and covering constants.\\
\bottomrule\end{tabular}}{No right hand side occurs in the definitions of the uniform bounds. The minimal starts can live on several different fibers.}

For a universal list one could compute some witness paths by solving small fiber problems. The proof with minimal attainable starts is an existence argument. It gives no efficient enumeration of every minimal start or economical value of $T$. This is one reason to treat a theorem about orders separately from a prescription for choosing a burn-in length.
\section{Changing the move list}\label{sec:conseq}
The common quantity in Theorem~\ref{th:main} is geometric. The coordinate ranges are independent of the moves. Dividing the upper bound for either chain by the lower bound for the other proves the claim.

\section{The range of exponents}
To see the lower bound, select $q$ coordinate functionals whose restrictions to the real kernel form a dual basis. On any affine translate the resulting projection is injective. Each projected coordinate takes at most $D+1$ integer values, so
\[
 M\le (D+1)^q.
\]
For the upper bound take a simple path between the states achieving the largest coordinate difference. It has at most $M-1$ edges and each contributes at most $L$. Thus $D\le L(M-1)$.

Here and below a statement involving $q$ presupposes a nontrivial fiber, hence $q\ge1$. For a thin family a smaller dimension bound can sometimes be used. The same reasoning works with the dimension of the affine span of the integer states. Coordinate functionals can be chosen separately on each fiber, with no loss in the counting estimate.

Use $q$ independent pairs with equations
\[
 x_i+y_i=a_i-1,\quad 1\le i\le q.
\]
One move exchanges one unit within one pair. The values of $a_i$ belong to the right hand side. The matrix does not change. Directly,
\[
 M=\prod_i a_i,\qquad D=\max_i(a_i-1).
\]
For even $n$, take either $a_i=n$ for all $i$, or $a_1=n^q/2^{q-1}$ and $a_i=2$ for $i>1$. Both have $M=n^q$, with the full affine dimension $q$.

In the first case $D=n-1$ and in the second $D=n^q/2^{q-1}-1$. Substitution in Theorem~\ref{th:main} proves sharpness in Corollary~\ref{co:size}.
Intermediate powers also occur. Given $1/q\le\alpha<1$, let $M=2^j$, choose the largest exponent $\lceil\alpha j\rceil$, and split the remaining exponent as evenly as possible among the other $q-1$ pairs. For $q>1$ and large $j$ this gives time of order $M^{2\alpha}$.

\section{Expansion and rapid mixing}
Write $\rho$ for this eigenvalue modulus for the original kernel. The eigenvalues of $P$ and $K$ satisfy $\lambda_j(K)=2\lambda_j(P)-1$. Therefore
\[
 1-\rho\le 1-\lambda_2(K)=2\gamma\lesssim M^{-2/q}.
\]
Whenever the state counts are unbounded, this excludes expansion. It also excludes any common upper bound on $(1-\rho)^{-1}$ by a polynomial in $\log M$. For every fixed $j$,
\[
 \lim_{M\to\infty}\frac{M^{2/q}}{(1+\log M)^j}=\infty.
\]
These negative conclusions already follow from the upper bound on the gap. The estimate of the negative spectrum is needed for a matching positive assertion about convergence of $K$.

\section{Excluding cutoff}
Here is a direct argument. At a point of largest absolute value of a normalized second eigenfunction,
\[
 d_P(t)\ge \tfrac12(1-\gamma)^t.
\]
For large widths, $\gamma\le C/D^2\le1/2$. At time $2\mix(1/4)$ the right hand side is bounded below by a positive constant independent of the fiber since $\mix(1/4)\le C'D^2$. Choose $a$ below this constant and below $1/4$. The ratio at thresholds $a,1/4$ then exceeds two. The argument for $K$ uses its positive slow mode.

\chapter{The limiting span}\label{structure}
\section{Extracting offsets}
Return to the notation of Chapter 4. In particular $L$ is now the spatial scale and $\cB$ is the move list. We work along the subsequence specified in Theorem A. We may extract further whenever needed, provided that the answer at the end is independent of those extra choices. Write $z^0=z_L^0$.
Pass to extended limits
\[
 z^0_i/L\longrightarrow a_i\in[0,\infty].
\]
A coordinate with infinite limit cannot impose a restriction on a bounded displacement after scaling. Let $J$ denote the indices with finite limits. Every limit point $x$ satisfies
\[
 Ax=0,\qquad x_i+a_i\ge0\quad(i\in J).
\]
The converse requires some care. An arbitrarily small rounding error could violate several constraints that are tight throughout the slice.

Let $I$ consist of those indices in $J$ for which equality holds at every point of $K$. The origin belongs to $K$, so $a_i=0$ on $I$. Introduce the rational space
\[
 W=\{x:Ax=0,\ x_I=0\}.
\]
We claim that $K$ is precisely the intersection in $W$ defined by the remaining inequalities.

\section{A strict point without assuming convexity}
For each $i\in J\setminus I$, choose a point of $K$ strict in that inequality. Their average $x_*$ is strict in all of them and belongs to $W$. If the list is empty take zero. We have used only linearity and nonnegativity of each slack in forming this average. Its membership in $K$ will follow from rounding.

Choose an integer basis of $W\cap\Z^n$ spanning $W$ over the reals. Such a basis exists by rational row reduction and the subgroup theorem for free abelian groups. For any strict point $x$ in $W$, round the coefficients of $Lx$ in this basis to nearest integers. The resulting $u_L$ satisfies
\[
 Au_L=0,\quad (u_L)_I=0,\quad |u_L-Lx|\le c_W.
\]
On $I$ the vector $z^0+u_L$ keeps its original coordinates. On $J\setminus I$ its coordinates grow at least linearly and on the other rows they grow faster than $L$. It therefore belongs to $F_L$ for large $L$. Hausdorff convergence implies $x\in K$.

For any weakly feasible $x\in W$, the points $(1-t)x+tx_*$ with $0<t\le1$ are strict. Closedness proves the claim. The inequalities describe a bounded set since $K$ was assumed compact. They contain a relatively open ball about $x_*$, so $V=W$. This also proves rationality of the direction space even for irrational limiting offsets.

\section{The intrinsic lattice}
Write $\Lambda=\ker_{\Z}A$ and $d=\dim V$. The kernel of restriction $\Lambda\to\Z^I$ is $V\cap\Z^n$. The image is free. Lift a basis of this image and adjoin it to a basis of the kernel. Denote the corresponding column matrices by $U$ and $B$ respectively. Every state has a unique expression
\[
 z=z^0+Bj+Ua,\qquad (j,a)\in\Z^d\times\Z^e .
\]
Here and below the transverse variable $a$ is a lattice label. The limiting offsets have already served their purpose. Define
\[
 D=\{x\in\R^d:Bx\in K\},\quad
 S=S_L=\{a:\exists j,\ z^0+Bj+Ua\in F_L\}.
\]
Write $h=|S|$ and $w=1+\max_{a\in S}|a|_\infty$. With no transverse directions use the single empty label. Since the inverse coordinate map is a fixed linear map on the real kernel, Hausdorff convergence gives
\[
 w=o(L),\quad \sup_{(j,a)}\dist(j/L,D)=o(1).
\]
Here the supremum runs over states. Conversely every point of $D$ is approximated by some $j/L$.

The map $a\mapsto U_Ia$ is injective. On the rows $I$ there is no dependence on $j$. In particular every label satisfies $z^0_I+U_Ia\ge0$. Conversely every integer $a$ satisfying this inequality and $|a|_\infty\le w$ occurs for large $L$. To see this, fix an interior point $x$ of $D$ and take $j$ nearest to $Lx$. Each row outside $I$ has a slack of order at least $L$ before adding $Ua$. The perturbation is uniformly $o(L)$.

\chapter{Complete columns and boundary losses}\label{columns}
\section{A common interior}
Call $j$ a complete column when every $a\in S$ is present. For each compact subset $D'$ of the interior of $D$, all $j$ with $j/L\in D'$ are complete for large $L$. Indeed a finite inequality which is tight at an interior point must be tight on the whole body or have zero normal and constant zero slack. Both possibilities are included in $I$. Compactness gives a common lower bound on the remaining scaled slacks. This argument permits any fixed finite list of shifts of $j$ at the same time.

For $g\in\cB$ write $g=Br_g+U\sigma_g$. A type $e=(a,g)$ has end label $c=a+\sigma_g\in S$. Even if $c=a$, the displacement $r_g$ can be nonzero. Let $J_e$ denote the initial columns on which this edge actually exists. For a single label $a$ use $J_a$ for its columns. With $D_{-\delta}$ the points of $D$ at distance at least $\delta$ from its boundary and $D_{+\delta}$ its closed $\delta$-neighborhood, we have
\[
 LD_{-\delta}\cap\Z^d\ \subseteq\ J_e,J_a\
 \subseteq LD_{+\delta}\cap\Z^d
\]
for each fixed sufficiently small $\delta>0$ and all large $L$. Both inclusions are uniform in the varying labels and types.

\section{Counting with varying weights}
Let $b$ be continuous on a fixed compact neighborhood of $D$. Comparing the grid sums on the two parallel bodies gives
\[
 \sup_e\left|L^{-d}\sum_{j\in J_e} b(j/L)
                -\int_D b(x)\dd x\right|\longrightarrow0.
\]
For signed $b$, bound the missing or added terms by $\|b\|_\infty$ times the grid count of the boundary band. At fixed $\delta$ the ordinary Riemann sums converge because these convex bodies have null boundary. Then let $\delta$ decrease to zero. The same proof works for $J_a$ and for finitely many entries of a matrix function. In particular
\[
 M=|F_L|\sim hL^d|D|.
\]
If weights $t_e$ satisfy $h^{-1}\sum_e|t_e|\le C$, the total replacement error after averaging with these weights still tends to zero. No maximum bound on a single $t_e$ is required.

\section{Two maps onto the limit}
Put $\pi_L(z)=\operatorname{proj}_D(j/L)$, where projection is Euclidean in the intrinsic coordinates. Uniformly on the states,
\[
 |B\pi_L(z)-X_Lz|\longrightarrow0.
\]
Indeed both points are within $o(1)$ of $(z-z^0)/L$. The projections can differ at finite size since $B$ need not preserve angles. The counting argument shows that the law of $\pi_L$ under $\mu_L$ converges to $\nu_D=\dd x/|D|$. The constant Jacobian $\sqrt{\det(B^\top B)}$ cancels after normalization, so the ambient image converges to normalized volume on $K$.

The path estimates in Chapter~\ref{old11} and the fixed inverse coordinate map give constants $c,C>0$ with
\[
 c|\pi_L(z)-\pi_L(y)|\le d_G(z,y)/L
 \le C|\pi_L(z)-\pi_L(y)|+o(1).
\]
The first bound uses nonexpansiveness of projection. The second uses the maximum transverse displacement $2w$ and the uniform distances of $j/L$ to $D$. Thus the graph diameter is comparable to $L$. The estimate is uniform even for states in incomplete columns.

\section{Why counting alone is insufficient}
On the path with $L+1$ points, put mass in a function taking value $\sqrt{L+1}$ at the left endpoint and zero elsewhere. Its normalized squared norm is one. Against any fixed continuous test it tends weakly to zero, and its entire squared norm lies in a column of vanishing mass. Its accelerated energy is $pL^2$. The compactness argument below uses a uniform energy bound to exclude precisely this behavior. A small count of missing sites alone would say nothing about it.

\chapter{The transverse minimization}\label{correct}
\section{Projection in edge space}
At a complete interior column consider all the types from Chapter~\ref{columns}. Use $a,c$ for their initial and final labels and $r_e=r_g$ for the longitudinal increment. Suppress the index $L$ on the label graph. Each edge is stored once with its chosen orientation. The reverse is available when traversing the graph. Projection of any full walk onto the labels proves connectedness. We retain loops and parallel edges.

For a vector potential $\chi:S\to\R^d$ minimize
\[
 \sum_e p|r_e+\chi_c-\chi_a|^2,
 \qquad \sum_{a\in S}\chi_a=0 .
\]
This is orthogonal projection onto the complement of the space of gradients in a weighted Euclidean space. The mean condition gives a unique representative since the kernel of the difference map consists of constants. Put
\[
 q_e=r_e+\chi_c-\chi_a,\qquad
 T_L^{\rm cell}=\frac1h\sum_e p q_e q_e^\top .
\]
In this chapter abbreviate the matrix to $T$ to distinguish it from a threshold time. Each component minimizes independently. Testing against an arbitrary scalar function $v$ yields
\[
 \sum_e p q_e(v_c-v_a)=0,\qquad
 T=\frac1h\sum_e p q_e r_e^\top.
\]
The first equation is conservation of the vector current at every label. The second follows by choosing each component of $\chi$ in turn. The trial potential zero bounds the trace of $T$ by $\sum_g p|r_g|^2$. The same projection identity gives
\[
 \sum_e p|\chi_c-\chi_a|^2\le h\sum_g p|r_g|^2 .
\]

\section{A lower bound uniform in the number of layers}
Fix a column $j$ with $j/L$ tending to an interior point. For each coordinate vector $e_i$ of $\R^d$, the states $(j,a)$ and $(j+e_i,a)$ exist for every label. Their displacement $Be_i$ is fixed. Lemma~\ref{le:replace} gives paths of length at most $C$ independent of the label, width and right hand side.
Along such a path telescope the scalar function
\[
 (l,b)\mapsto \xi^\top(l+\chi_b).
\]
Its endpoint difference is $\xi_i$. Each edge increment is $\pm\xi^\top q_e$. Cauchy--Schwarz bounds $\xi_i^2$ by $C$ times the sum of their squares along the path.

For a fixed type in these paths the starting label of the path lies within a constant lattice distance of its initial or final label. Indeed each step changes that label by a bounded vector. There are a bounded number of possible starting labels and each path has bounded length. Summing first over $a$, then over $i$, proves
\[
 h|\xi|^2\le C'\sum_e p|\xi^\top q_e|^2 .
\]
Thus $T$ is uniformly positive definite. This proof uses paths joining actual states. Merely spanning the macroscopic space by formal moves would allow a displacement to be the gradient of a layer potential.

\section{A variance inequality on the label graph}
We need a bound on the potential itself because the recovery functions will multiply it by a spatially varying derivative. For any scalar $v$ write $\bar v=h^{-1}\sum_a v_a$. We claim
\[
 \sum_a|v_a-\bar v|^2
 \le C w^2\sum_e p|v_c-v_a|^2 .
\]
By Chapter~\ref{structure} the labels are precisely the integer points of the box of radius $w$ satisfying $z^0_I+U_Ia\ge0$. We prove a segment property for this description.

Consider lattice vectors $(b,U_I b)$ with $b\in\Z^e$. In each closed orthant the nonzero minimal absolute vectors form a finite list by the argument of Chapter~\ref{old10}. Decompose the difference of the lifted endpoints conformally into this list. For a fraction $\theta$ of the segment take the floor of $\theta$ times each multiplicity. Each of the coordinates in the lifted space stays between its endpoint values. Hence the rounded point lies in the label set, at bounded error from the real segment.

Subdivide all segments into the same $m=\lceil 2w\rceil$ pieces. Consecutive rounded labels differ by a bounded amount. Realize both at the same complete column and join by a bounded path in the full graph. Project back to labels. Each piece now uses at most $C$ edges, each at bounded distance from the corresponding real subdivision point.

For a fixed piece index and fixed traversed type, the real subdivision point is confined to a fixed ball. If $\theta\le1/2$, fix the second endpoint. The coefficient of the first endpoint is at least $1/2$, so there are at most $C$ choices for it. If $\theta>1/2$, fix the first endpoint. This gives at most $Ch$ uses per type per piece, counting repeated traversals. Telescope, apply Cauchy--Schwarz with total length at most $Cm$ and sum over pairs. The identity
\[
 \sum_a|v_a-\bar v|^2=\frac1{2h}\sum_{a,b}|v_a-v_b|^2
\]
proves the inequality. In particular,
\[
 h^{-1}\sum_a|\chi_a|^2\le Cw^2 .
\]
A pointwise estimate on the largest corrector could incur a factor depending on $h$. All subsequent uses are in squared mean.

\chapter{Eliminating diverging widths}\label{classify}
\section{What must be kept}
Let $H$ be as in Theorem A. A bounded maximum forces the corresponding scaled displacement to vanish, so $H\subset I$. We can pass to a fixed actual projection $Y$ since each bounded coordinate has finitely many possible values. If only the translation class is fixed, the final expression is unchanged by relabeling. We can also take $z^0_H$ fixed. These extractions will disappear from the answer.

Extend a basis $E$ of $\ker_{\Z} U_H$ to a unimodular matrix $(E,F)$ on the labels. This is possible since the image under $U_H$ is free. Write
\[
 a=Eu+Ft,\qquad \sigma_g=Ek_g+Fl_g .
\]
The bounded coordinates now read $z^0_H+U_HFt$. Since $U_HF$ is injective, the possible $t$ form a fixed finite set $Y'$ in bijection with $Y$. The free coordinate $u$ has dimension $b$. A reduced edge $e=(t,g)$ exists when $t'=t+l_g$ belongs to $Y'$. It carries increments $(r_g,k_g)$.

The candidate limiting quadratic form on an intrinsic covector $\xi$ is
\[
 \frac{1}{|Y'|}\min_{\beta,G}\sum_e p
 \big(\xi^\top r_g+\beta^\top k_g+G(t')-G(t)\big)^2 .
 \tag{*}
\]
For $b=0$ this already equals the transverse minimum at every sufficiently large size. For $b>0$ we need to account for the varying domains of $u$.

\section{A common set of translations}
First $w\to\infty$ if $b>0$. Otherwise along a bounded subsequence each coordinate in $I\setminus H$ has value diverging even at $z^0$, since the difference from its maximum is $O(w)$. For a fixed multiple of a nonzero column of $E$, the corresponding label preserves the rows in $H$ and changes the other rows by bounded amounts. Together with an interior column it is feasible eventually. Taking the multiple larger than the assumed bound contradicts the definition of $w$.

Use the label description with box radius $2w$. It is still exact by the same interior-column argument. In each layer $t$ the remaining conditions, including the box, have the form
\[
 h_i^\top u+d_{i,L,t}\ge0 .
\]
The vectors $h_i$ are fixed and the offsets for different layers differ by $O(1)$ uniformly in $L$. Each row has maximum slack over the union tending to infinity. For a row in $I\setminus H$ this is the original coordinate maximum, and for a box row the slack at zero is $2w$.

For each row choose a maximizing witness, then average their free coordinates. At every layer each witness has slack at least $-C$ in every row. In its chosen row it has diverging slack. There are finitely many rows, so the resulting real point $v$ has minimum slack $\rho_L\to\infty$ simultaneously over all rows and layers.

Let $Q$ be the union of the free integer sections and $Q_J$ the set of integer points having slack at least $J$ in every layer and row. For every fixed $J>0$,
\[
 |Q_J|/|Q|\longrightarrow1 .
\]
To prove this take the union of the disjoint half-open unit cubes centered at $Q$. Throughout these cubes all slacks are at least $-c$, with $c$ covering both layer changes and rounding. Contract the union toward $v$ by the factor
\[
 \theta=1-\frac{J+2c}{\rho_L+c}.
\]
The new slacks are at least $J+c$. The centers of all unit cubes containing image points therefore lie in $Q_J$. Comparing volumes gives $|Q_J|\ge\theta^b|Q|$. In particular $h\sim |Y'||Q|$. Any prescribed finite pattern of free displacements is feasible from every point of $Q_J$ once $J$ is chosen sufficiently large. No ratio of transverse widths enters this estimate.

\section{The upper bound}
Let $M_*$ denote the unnormalized minimum in $(*)$. Use an optimizing pair and put $\phi(a)=\beta^\top u+G(t)$ in the scalar transverse problem. For each reduced type the corrected increment is constant and there are at most $|Q|$ edges. Division by $h$ yields
\[
 \limsup_L \xi^\top T_L^{\rm cell}\xi\le M_*/|Y'|.
\]
The finite minimum exists even if some variables are redundant, since the linear image of a finite-dimensional space is closed.

\chapter{The reverse inequality by closed walks}\label{flux}
\section{Two conservation laws}
Write $b_e=\xi^\top r_g$ and let $d_e$ denote the optimal residual inside the square in $(*)$. Set $j_e=p d_e$. Differentiating in $G$ and in $\beta$ gives respectively
\[
 \sum_{e:\,t'=v}j_e=\sum_{e:\,t=v}j_e,\qquad
 \sum_e j_e k_g=0 .
\]
The first identity holds at every vertex. The second holds only after summing over the whole graph. By orthogonality,
\[
 \sum_e j_e b_e=\sum_e j_e^2/p=M_* .
\]
A loop contributes to both sides of the vertex equation. Its free displacement can still contribute to the second equation.

We will realize these data by a finitely supported current on the graph of all pairs $(u,t)\in\Z^b\times Y'$. Each edge goes from $(u,t)$ to $(u+k_g,t')$. We seek divergence zero at each pair and total current $j_e$ over all translates of each type. Simply following a single cycle of the reduced graph may end away from its starting free coordinate.

\section{Lifting an integer solution}
Both conservation laws have integer coefficient matrices. Rational elimination followed by clearing denominators gives a basis of their real solution space consisting of integer solutions. It suffices to construct the lift for each basis vector. This step does not require rational proposal weights.

Reverse edges with negative coefficient and repeat edges according to their absolute multiplicity. The resulting balanced directed multigraph splits into closed tours. Indeed, follow unused outgoing edges until a vertex repeats, erase the intervening cycle and iterate. The undirected reduced graph is connected by projection of the original connected walk. Fix one root and connect it by a path to the start of each tour. Concatenate the path, the tour and the path in reverse, returning to the root each time.

The connecting paths have zero signed count by type. The full concatenation has total free displacement zero by the second conservation law. Lift it starting at free coordinate zero, adding $k_g$ for each forward traversal and subtracting it for a reverse one. This gives a closed walk in the infinite graph. Record reverse traversals with a negative sign at the initial point of the corresponding forward edge. The resulting finite current has zero divergence. Its signed sums over the free coordinate give exactly the required integer vector.

Taking the original real linear combination gives a current $F_e(u)$ with
\[
 \sum_u F_e(u)=j_e .
\]
All its endpoints lie in a fixed finite pattern. The return part of a connecting path can visit different free coordinates from the outward part. Cancellation of these paths was used only after summation over $u$.

\section{Averaging the lift}
Translate the current by every point of $Q_J$, choosing $J$ so all copies lie in the true label graph. Sum the copies without normalization and call the result $G_e(u)$. It is divergence free and
\[
 \sum_u G_e(u)=|Q_J|j_e,\qquad
 \sup_u |G_e(u)|\le\sum_u|F_e(u)|.
\]
For a larger fixed $J'$ every $u\in Q_{J'}$ has $u-v\in Q_J$ for every support point $v$ of $F$. There $G_e(u)=j_e$. All remaining initial coordinates lie in $Q\setminus Q_{J'}$, of size $o(|Q|)$. Consequently
\[
 \sum_{e,u}G_e(u)^2/p=|Q|M_*+o(|Q|).
\]
This estimate uses a fixed finite support before passage to the limit. Its constant may depend on $\xi$.

For any transverse potential $\phi$ complete the square on each actual edge with $x=b_e+\Delta\phi$,
\[
 p x^2\ge 2G_e(u)x-G_e(u)^2/p .
\]
The terms involving $\Delta\phi$ cancel exactly. Summing, minimizing and dividing by $h$ gives the lower limit $M_*/|Y'|$. This proves $(*)$.

\section{Returning to the original coordinates}
Choose $\lambda$ with $B^\top\lambda=\xi$. Then
\[
 \lambda^\top g=\xi^\top r_g+
       \lambda^\top UE k_g+\lambda^\top UF l_g .
\]
The last summand is a gradient on $Y'$ and can be absorbed into $G$. The columns of $(B,UE,UF)$ are independent. Thus $(UE)^\top\lambda$ can be chosen arbitrarily while keeping $B^\top\lambda$ fixed. Relabeling $t$ by $y$ proves the formula of Theorem A for $\xi=B^\top v$. The constraint on $\lambda$ is equivalent to $\Pi_V\lambda=v$ for $v\in V$.

Write $T_\infty$ for the matrix obtained by polarization of $(*)$. The ambient form is $C=BT_\infty B^\top$ restricted to $V$. Its positivity follows from Chapter~\ref{correct}. For clarity, $I$ can depend on the extracted offsets, but $B$ can be fixed once for all extractions. It is a basis of $V\cap\Z^n$ and $V=\operatorname{span}K$ is fixed. Even a single complement $U$ in $\Lambda$ works throughout, since the kernel of restriction to $I$ is always that same lattice. With these choices the chart $D$ is fixed, and so is the limit of the intrinsic matrices since $B^\top:V\to\R^d$ is bijective. Every auxiliary extraction gave the same expression in ambient coordinates. Hence convergence holds on the subsequence of Theorem A itself. Existence of such subsequences follows by successive extraction of the finitely many integer maxima and then of the finite projection. This completes the classification.

\chapter{Compactness of bounded-energy functions}\label{compact}
\section{Comparing different spaces}
Work with $\pi_L$ and $D$ from Chapter~\ref{columns}. Write $\langle\cdot,\cdot\rangle_L$ for the probability inner product and drop the subscript in the limit. Set
\[
 A_L=L^2(I-P_L),\qquad
 \E_L(f)=\frac{p}{M}\sum_e\sum_{j\in J_e}
       |L(f(j+r_e,c)-f(j,a))|^2 .
\]
Thus $\E_L(f)=\langle f,A_Lf\rangle_L$. We count each unoriented edge once. The two copies in the symmetric double sum cancel the usual factor $1/2$.

Write $R_Lg=g\circ\pi_L$ for continuous $g$. We say that $f_L$ converges weakly to $f$ if the norms are bounded and the pairings with every $R_Lg$ converge to $\langle f,g\rangle$. Strong convergence means that for each $\delta>0$ a continuous $g$ can be found with
\[
 \|g-f\|_2+\limsup_L\|R_Lg-f_L\|_{2,L}<\delta .
\]
The latter definition makes sense for equivalence classes, even when a limit function has no specified values on the grid.

For fixed continuous functions the inner products of their restrictions converge by the counting lemma. Approximating one factor at a time and using Cauchy--Schwarz shows that a weakly converging sequence paired with a strongly converging one gives the limiting inner product. Strong convergence implies convergence of norms. Conversely, weak convergence together with convergence of norms implies strong convergence by expanding the squared distance to $R_Lg$. The weak lower bound on norms follows by testing against continuous unit vectors and using their density.

\section{Approximating by finitely many averages}
Suppose $\|f_L\|_{2,L}^2+\E_L(f_L)\le1$. Fix $\delta\in(0,1)$ and take a maximal $\delta$-separated net $x_i$ in $D$. Tent functions $(2\delta-|x-x_i|)_+$ divided by their sum give a continuous partition $\psi_i$ of unity. Choose states $z_i$ with $\pi_L(z_i)\to x_i$. Write $Q_i$ for the graph ball about $z_i$ of radius $R\delta L$, where $R$ is a sufficiently large fixed constant.

For large $L$ membership in the support of $R_L\psi_i$ implies membership in $Q_i$, by the upper metric estimate in Chapter~\ref{columns}. Conversely any state of $2Q_i$ projects within $C\delta$ of $x_i$ by the lower metric estimate. At most a fixed number of such Euclidean balls cover any point, by packing disjoint balls of radius $\delta/2$. This number is independent of $\delta$.

Let $b_i$ be the mean of $f_L$ over $Q_i$. Jensen's inequality gives
\begin{align*}
 \left\|f_L-\sum_i b_i R_L\psi_i\right\|_{2,L}^2
 &\le M^{-1}\sum_i\sum_{z\in Q_i}|f_L(z)-b_i|^2\\
 &\le C\delta^2 \E_L(f_L).
\end{align*}
The last step uses Theorem~\ref{th:geo} on each ball, followed by bounded overlap on the doubled balls. Doubling up to the diameter gives each $Q_i$ probability at least $c(\delta)>0$. Thus $|b_i|\le c(\delta)^{-1/2}$.

\section{The diagonal extraction}
Choose the nets once for $\delta=2^{-l}$, $l\ge1$. Pass to a diagonal subsequence on which each coefficient has a limit. Call the corresponding continuous functions $g_l$. Then
\[
 \limsup_L\|f_L-R_Lg_l\|_{2,L}\le C2^{-l}.
\]
Applying the triangle inequality before taking limits shows
$\|g_l-g_m\|_2\le C(2^{-l}+2^{-m})$. Completeness produces a limit $f$ and the displayed bound proves strong convergence.

For any sets $E_L$ with $\mu_L(E_L)\to0$, use
\[
 \|\one_{E_L} f_L\|_{2,L}
 \le\|f_L-R_Lg_l\|_{2,L}
       +\|g_l\|_\infty\sqrt{\mu_L(E_L)} .
\]
First let $L$ tend to infinity, then $l$. This proves absence of squared mass concentration at incomplete columns. The argument also identifies all layers with the same macroscopic function. It does not require a uniform extension operator from the changing domains.

\chapter{The two energy inequalities}\label{energy}
\section{The proposed closed form}
Write $T=T_\infty$ and $\nu=\nu_D$ in this chapter. The proposed energy is
\[
 \E(f)=\int_D \nabla f^\top T\nabla f\,\dd\nu
\]
on $H^1(D)$, extended to $+\infty$ otherwise. Weak derivatives are taken on the interior. Positive definiteness makes the form norm equivalent to the usual Sobolev norm. In particular the form is closed. We prove a lower bound for weak convergence and a matching upper bound along a strongly converging sequence.

\section{Testing the increments}
Suppose $f_L$ converges weakly to $f$ and take a subsequence attaining a finite lower limit $J$ of the energies. Chapter~\ref{compact} permits a further strongly converging subsequence, necessarily with the same weak limit. Fix a smooth vector field $\eta$ compactly supported in the interior of $D$, extended by zero. For every actual edge put
\[
 D_e f_L(j)=L(f_L(j+r_e,c)-f_L(j,a)),\qquad
 b_e(j)=q_e^\top\eta(j/L).
\]
Here $q_e$ is the finite corrector increment and can depend on $L$. The inequality $x^2\ge2xy-y^2$ gives the energy lower bound $2I_L-J_L$ with
\[
 I_L=\frac pM\sum_{e,j}D_e f_L(j)b_e(j),\qquad
 J_L=\frac pM\sum_{e,j} b_e(j)^2 .
\]
By the weighted counting statement and the trace bound,
$J_L\to\int\eta^\top T\eta\,\dd\nu$.

\section{Summation by parts before approximation}
All columns near the support are complete, even after translating by any one of the finitely many increments. Shift the positive term to its terminal index. At each column the terms without a spatial difference cancel by the vertex equations for $q_e$. The remaining expression is
\[
 I_L=\frac pM\sum_{j,e} f_L(j,c)q_e^\top
 L\{\eta((j-r_e)/L)-\eta(j/L)\}.
\]
The bracket multiplied by $L$ is uniformly bounded. Replacing $f_L$ by $R_Lg$ now costs at most $C_\eta\|f_L-R_Lg\|_{2,L}$ by Cauchy--Schwarz. In fact each state is a terminal point for at most $s$ types and the normalized sum of the squared $q_e$ is bounded. Replacing the function in the original expression before cancellation would have introduced an uncontrolled factor $L$.

Taylor's formula gives the vector $-(\nabla\eta)r_e$ with uniform error $O(L^{-1})$, using the convention $(\nabla\eta)_{ij}=\partial_j\eta_i$. For fixed continuous $g$ the weighted grid sums converge. The mixed identity
\[
 h^{-1}\sum_e p q_e r_e^\top=T_L^{\rm cell}
\]
identifies the contraction as $\operatorname{div}(T\eta)$. Finally approximate $f$ strongly. We have proved
\[
 J\ge -2\int f\,\operatorname{div}(T\eta)\,\dd\nu
          -\int\eta^\top T\eta\,\dd\nu .
\]

\section{Recovering a weak derivative}
Replace $\eta$ by any real multiple and optimize the resulting scalar quadratic. The functional $-\int f\operatorname{div}(T\eta)$ has norm at most $\sqrt J$ in the vector norm $\|T^{1/2}\eta\|_2$. Smooth compactly supported vector fields are dense in that norm. Riesz representation yields a vector $v$ with $\int v^\top T v\le J$ representing the functional by $\int v^\top T\eta$. Testing with $\eta=T^{-1}e_i\phi$ gives $v_i=\partial_i f$ in distributions. Thus $f\in H^1(D)$ and $\E(f)\le J$.

\section{Smooth recovery}
Take $g$ smooth in a neighborhood of $D$, and define
\[
 g_L(j,a)=g(j/L)+L^{-1}\chi_a^\top\nabla g(j/L).
\]
Each label occurs in $O(L^d)$ columns. The squared mean of the second term is $O_g(w^2/L^2)$. Uniform closeness of $j/L$ to its projection therefore gives strong convergence.

For an actual edge the scaled difference has leading term $q_e^\top\nabla g(j/L)$. The Taylor error from the first term is $O_g(1/L)$ and the additional error from the terminal gradient is at most $C_g|\chi_c|/L$. Bounded incidence and the potential variance estimate show that the normalized sum of squared errors is $O_g(w^2/L^2)$. The leading term has bounded squared mean. Hence the cross term also tends to zero. Counting the initial columns of each type proves
\[
 \lim_L\E_L(g_L)=\int_D\nabla g^\top T\nabla g\,\dd\nu .
\]
The count is over actual edges all the way to the boundary. No gradient test was imposed on $g$ at a face.

\section{Approximation up to the boundary}
For $f\in H^1(D)$ fix an interior ball and contract the argument toward its center by a factor $1-\delta$. The resulting function is defined on an open neighborhood of $D$. Its gradient is the contracted gradient times $1-\delta$. Both converge in $L^2(D)$ to the original quantities. Indeed approximate each by continuous functions in $L^2$ and use the change of variables bound $(1-\delta)^{-d}$ for the squared error. Convolution on a sufficiently small ball then gives smooth approximants converging in $H^1$. For an explicit diagonal choice let $g_i\to f$ in form norm. On block $i$ use the recovery of $g_i$, starting the block so late that its distance to $R_Lg_i$ and its absolute energy error are below $1/i$. Also require
\[
 \|R_L(g_i-g_j)\|_{2,L}\le \|g_i-g_j\|_2+1/i
 \qquad(1\le j\le i).
\]
Only finitely many grid tests are required at this stage. For each fixed $j$ the resulting sequence has limiting upper distance from $R_Lg_j$ at most $\|f-g_j\|_2$. This proves strong convergence in the stated sense, and the energies converge by construction. For infinite target energy only strong approximation is needed.

These are the two Mosco inequalities, with the additional compactness proved earlier. On smooth functions integration by parts leaves the face term with coefficient $n^\top T\nabla f$. Free boundary traces give conormal reflection in the weak generator. Changing variables by $B$ gives precisely the form on $K$ in Chapter 5. This argument includes nonsimple vertices without choosing a unique face normal there.

\chapter{From forms to transition operators}\label{resolvent}
\section{Resolvent minimizers}
Let $A_\infty$ be the nonnegative self-adjoint operator of the limiting form and $S_t=\exp(-tA_\infty)$. For $\alpha>0$ and data $g_L$ converging strongly to $g$, minimize
\[
 \E_L(u)+\alpha\|u\|_{2,L}^2-2\langle g_L,u\rangle_L .
\]
The minimizer is $(\alpha+A_L)^{-1}g_L$. Comparison to zero gives uniform norm and energy bounds. Any subsequence admits a strongly converging further subsequence. The lower inequality of Chapter~\ref{energy} bounds the limiting objective below by its continuum value at the limit. Comparing to recovery sequences of arbitrary competitors gives the opposite comparison with the continuum infimum. Strict convexity identifies the limit as $(\alpha+A_\infty)^{-1}g$ and proves convergence of the entire sequence.

The limiting resolvent is compact. For example, a sequence with bounded form norms admits recovery functions at increasing discretizations with uniformly bounded discrete form norms. To see compactness directly in the continuum one may also use the compact Sobolev embedding on a bounded Lipschitz domain. The polytope has this property in its intrinsic coordinates. Constants are its only zero modes by connectedness.

\section{Continuous functional calculus}
Iterate the strong resolvent statement with $\alpha=1$ to handle every polynomial in $(1+A_L)^{-1}$. A continuous function $F$ on $[0,\infty)$ with a finite limit at infinity becomes continuous on $[0,1]$ under $s=(1+x)^{-1}$, including at $s=0$. Polynomial approximation and the operator norm bound by the scalar supremum therefore give strong convergence for $F(A_L)$ on strongly converging data.

Apply this result to $F(x)=e^{-tx}$. To compare with the original clock, note that the spectrum of $A_L$ lies in $[0,L^2]$ by half-laziness. For $m_L/L^2\to t>0$,
\[
 \sup_{0\le x\le L^2}
 |(1-x/L^2)^{m_L}-e^{-tx}|\longrightarrow0 .
\]
On bounded $x$ use the logarithmic expansion. Beyond a fixed cutoff both terms are bounded by $e^{-tx/2}$ for large $L$. Thus $P_L^{m_L}g_L$ converges strongly to $S_tg$. At this stage convergence concerns averages. Passing from such averages to a worst starting point requires spatial regularity.

\chapter{Uniform control of the heat kernels}\label{heat}
\section{Tails of a single transition}
Write $H_m(z,y)=MP_L^m(z,y)$ and $V(z,r)$ for the cardinality of the graph ball. The Gaussian estimates yield for all $m\ge1$ and $R\ge1$
\[
 \mathbb P_z\{d_G(Z_m,z)>R\sqrt m\}
                 \le C e^{-cR^2}.
\]
Indeed group the possible endpoints into annuli between $2^j R\sqrt m$ and $2^{j+1}R\sqrt m$. Doubling bounds the ratio of the larger volume to $V(z,\sqrt m)$ by $C(2^{j+1}R)^\gamma$ with fixed $\gamma$. The exponential factor is at most $C\exp(-c4^j R^2)$. Summing proves the assertion. Integration also bounds the expected distance by $C\sqrt m$.

For $0<a<b<\infty$ and $aL^2\le m\le bL^2$ the diameter is at most $CL$ and the ball of radius $\sqrt m$ has mass bounded below by doubling. Every site is reachable within $m$ steps for large $L$. Hence
\[
 0<c_{a,b}\le H_m(z,y)\le C_a .
\]
The upper bound remains valid for all later times by averaging. The positive lower bound at one time gives a uniform minorization and geometric contraction over successive blocks.

\section{A coupling estimate at vanishing distance}
Start two copies at distance $r=o(L)$. Choose an integer $R_0\ge\max(1,r)$ with $R_0=o(L)$ and use blocks of length $R_i^2$, $R_i=2^iR_0$. Couple the two endpoint laws maximally at each block as long as the starting states of that block differ. Once equal at a block endpoint use a common future. Ignore any earlier encounters inside a block. Intermediate paths can be sampled conditionally on the endpoints, retaining the correct one-walk laws.

Let $D_i$ be their distance at the start of block $i$. The triangle inequality and the first-moment bound imply
\[
 \mathbb E D_i\le r+2C\sum_{j<i} R_j\le C'R_i .
\]
For fixed $A>1$ the probability $D_i>AR_i$ is therefore at most $C'/A$. If $D_i\le AR_i$ and $R_i\ge A+2$, every point within $R_i$ of the first copy is reachable by both in $R_i^2$ steps. The two lower Gaussian bounds and doubling give common mass at least $\eta_A>0$ on this ball. All constants here are uniform over centers and fiber sizes.

Writing $u_i$ for the probability of unequal copies gives
\[
 u_{i+1}\le (1-\eta_A)u_i+\eta_A C'/A .
\]
For any fixed $a>0$ the number of usable blocks before $aL^2$ tends to infinity. At most a fixed number fail the size requirement for each $A$. Iteration gives a limiting upper bound $C'/A$. Let $A$ increase. The TV distance at time $\lfloor aL^2\rfloor$ therefore tends to zero for every pair of starts separated by $o(L)$. The order of limits avoids any required estimate on the decay of $\eta_A$.

\section{From coupling to two endpoints}
For $m\ge aL^2$ split off $l=\lfloor aL^2/2\rfloor$ steps. Summing the difference of the first two laws against the remaining density gives
\[
 |H_m(z,y)-H_m(z',y)|
 \le 2 C_{a/2}\|P_L^l(z,\cdot)-P_L^l(z',\cdot)\|_{\TV}.
\]
This tends uniformly to zero along any sequence with $|\pi_Lz-\pi_Lz'|\to0$ by Chapter~\ref{columns}. Symmetry gives the same result in the second variable. In particular a pair of points in different microscopic layers cannot retain different limiting densities at a positive time.

For regularity in time put $h_z=M\one_{\{z\}}$. Then
$\|P_L^l h_z\|_{2,L}^2=H_{2l}(z,z)$. With $l=\lfloor aL^2/4\rfloor$ and $m\ge aL^2$, the difference of two successive densities is bounded by
\[
 \sqrt{H_{2l}(z,z)H_{2l}(y,y)}
       \max_{0\le u\le1}(1-u)u^{m-2l}
 \le C_a/L^2 .
\]
This uses self-adjointness and the nonnegative spectrum. Telescoping gives a time modulus $C_a(|t-t'|+L^{-2})$ for the scaled step functions.

\section{Identification everywhere}
Choose approximating states for a countable dense subset of $D$ and use rational positive times. Uniform boundedness permits diagonal extraction there. The two spatial moduli and the time bound extend the limit to a continuous kernel $q_t(x,y)$ and give uniform convergence on each compact positive time interval by finite nets. If uniform convergence failed, pairs witnessing failure would have convergent projected subsequences, contradicting the moduli.

Test against continuous functions in both variables. Weak convergence of the projected measures and the strong operator limit imply
\[
 \iint g(x)q_t(x,y)f(y)\dd\nu_D(x)\dd\nu_D(y)
                 =\langle g,S_tf\rangle .
\]
The measure has full support, so two continuous kernels giving the same integrals agree everywhere. This identifies every extraction. It also transfers symmetry, the semigroup identity and conservation to all endpoints. The Gaussian lower bound gives a strictly positive minimum at each positive time.

For convergence on $[a,\infty)$ first choose a block of time one. The common lower bound gives a decomposition of its kernel into a fixed positive multiple of equilibrium and a residual Markov kernel preserving equilibrium. Applying successive blocks to the bounded centered density at time one gives uniform geometric decay for both spaces. In the discrete case take blocks of $\lfloor L^2\rfloor$ steps. Compact time convergence and this tail estimate prove the kernel assertion of Theorem B.

\chapter{The process from a corner}\label{paths}
\section{Uniform moment control}
The nearest-point projection onto $K$ is nonexpansive. A move has bounded Euclidean length in unscaled units. For the projected process observed at mesh times and any integer $p_0\ge4$, the annulus estimate gives
\[
 \mathbb E|X_L Z_m-X_L Z_l|^{p_0}
 \le C_{p_0}(|m-l|/L^2)^{p_0/2}.
\]
Condition on the earlier state to get the bound for arbitrary initial laws. Between successive mesh times connect the endpoints linearly. Convexity keeps the entire interpolated path in $K$.

When $|t-s|\le L^{-2}$ the speed on each segment is at most $CL$, so even across a mesh point the increment has size at most $CL|t-s|\le C\sqrt{|t-s|}$. For larger differences the two partial segments cost at most $2C/L$ and the intervening complete steps satisfy the preceding moment estimate. The fourth moment is therefore bounded by $C|t-s|^2$ for all $s,t$.

For completeness, on the dyadic grid of level $j$ in a fixed time interval, the probability of an adjacent increment exceeding $2^{-\gamma j}$ is at most $C2^{-(1-4\gamma)j}$ after summing over edges. Choose $0<\gamma<1/4$. The tail over levels tends to zero. Approximating any pair of nearby times by successive dyadic endpoints bounds their increment by a convergent geometric sum on the complementary event. This proves tightness in the uniform topology.

\section{Identification of path laws}
At finitely many strictly increasing positive times write the joint expectation of a product of continuous tests as successive sums of transition densities against $\mu_L$. Replace each density by its continuous limit for the corresponding time difference. The error tends to zero because there are finitely many bounded factors and every positive time difference is fixed. The product measures converge by approximation with sums of product tests. The initial argument converges to the prescribed $x$. Interpolation alters each test by a vanishing uniform modulus.

Every subsequential continuous path law thus has the finite-dimensional distributions of the Neumann semigroup with initial point $x$. Values at rational times determine the law on continuous paths, proving uniqueness. This constructs a continuous version at each boundary point as well as in the interior. The generator and boundary condition were identified by the form, independently of pointwise smoothness of the heat equation at vertices. This proves the path assertion of Theorem C.

\chapter{Eigenvalues and projection kernels}\label{spectra}
\section{Minimax with moving inner products}
Use the intrinsic formulation of Chapter~\ref{energy}. Write $\lambda_{L,i}$ for the eigenvalues of $A_L$ and $\beta_i$ for those of $A_\infty$, starting with $i=0$. For fixed $k$, approximate an orthonormal basis of the first $k+1$ limit modes in form norm by smooth restrictions. Their Gram matrix is arbitrarily close to the identity and their energy matrix arbitrarily close to $\operatorname{diag}(\beta_0,\ldots,\beta_k)$.

Apply the smooth recovery formula to each approximant. The formula is linear on smooth functions, so polarization gives convergence of all entries of the discrete Gram and energy matrices. The Gram matrix stays invertible. Maximizing the quotient on this fixed coefficient sphere and then improving the smooth approximations gives
\[
 \limsup_L\lambda_{L,k}\le\beta_k .
\]
The number of states diverges, so all these discrete spaces exist eventually.

For the reverse inequality take a subsequence attaining the lower limit and extract strong limits of the first $k+1$ orthonormal eigenfunctions by compactness. The limiting functions remain orthonormal. For a unit vector of coefficients $a$, the energy of its discrete combination is at most $\lambda_{L,k}$. The lower inequality for this combination puts the limiting energy below the lower limit of $\lambda_{L,k}$. The continuum minimax principle on the span proves the reverse inequality. The argument is unaffected by ties.

\section{Identifying limiting eigenfunctions}
Take a sequence of unit eigenfunctions with bounded eigenvalues tending to $\beta$. Every strong subsequential limit $u$ has norm one. Applying the resolvent convergence to the eigenfunctions themselves gives
\[
 (1+A_\infty)^{-1}u=(1+\beta)^{-1}u .
\]
Thus $u$ belongs to the desired eigenspace. For $m=\lfloor L^2\rfloor$ the eigenfunction identity reads
\[
 u_L(z)=(1-\lambda_L/L^2)^{-m}
        \sum_y\mu_L(y) H_m(z,y)u_L(y).
\]
The prefactor tends to $e^\beta$. Uniform kernel convergence and strong approximation give uniform convergence of the right side to $e^\beta S_1u$ evaluated at the projected point. For uniformity one can approximate the compact family $q_1(x,\cdot)$ by finitely many continuous tests in supremum norm. We choose this continuous representative of $u$.

\section{Multiplicity and cancellation}
Choose an interval isolating a positive eigenvalue with both endpoints outside the spectrum. The minimax result at the first and last indices inside and the adjacent indices outside shows that the number of discrete modes in this interval is eventually the continuum multiplicity. Extract their orthonormal basis simultaneously. The limits form an orthonormal basis of the entire eigenspace. Thus
\[
 \sum_{i\ {\rm in\ cluster}} u_{L,i}(z)u_{L,i}(y)
 \longrightarrow \sum_{i\ {\rm in\ cluster}} u_i(\pi_Lz)u_i(\pi_Ly)
\]
uniformly, in the sense of a difference tending to zero. Orthogonal changes of basis preserve the sum. This gives the same limit on every extraction, proving the remaining assertion of Theorem C. For a fixed bounded interval with endpoints off the spectrum one can sum over its finitely many distinct eigenvalues. The zero mode, if included, has projection kernel one in both spaces. The adjacent-index argument excludes any additional modes in the gaps. A comparison of individual eigenvectors without a choice of frame could fail even on an unchanged graph with repeated eigenvalues.

\section{The large-time coefficient on the limit body}
Let $\beta=\beta_1$ and let $J(x,y)$ denote its projection kernel. If $\beta'$ is the next distinct eigenvalue, splitting a unit of smoothing from each end of the transition gives
\[
 q_t(x,y)-1=e^{-\beta t}J(x,y)+O(e^{-\beta'(t-2)})
 \qquad(t\ge2).
\]
Indeed the remainder pairs the two bounded time-one densities through the semigroup on the orthogonal complement of constants and the first eigenspace. The operator norm there is $e^{-\beta'(t-2)}$. Consequently the worst distance has leading amplitude
\[
 a_*=\tfrac12\max_x\int|J(x,y)|\dd\nu_D(y)>0.
\]
Positivity follows because an orthogonal projection onto a nonzero subspace cannot have identically zero kernel. This coefficient describes the continuum tail. If a cluster splits in finite volume, convergence of the projection alone gives no uniform control on its individual exponential factors for arbitrarily long times.

\chapter{Inverting the distance profile}\label{precision}
\section{Compact intervals of time}
Define
\[
 d(x,t)=\tfrac12\int |q_t(x,y)-1|\dd\nu_D(y),\quad
 d_*(t)=\max_{x\in D}d(x,t).
\]
On every positive compact time interval the integrands form a compact family in the uniform norm as $x,t$ vary. Finite approximation in this norm gives uniform convergence of the corresponding grid integrals. Combining this observation with Chapter~\ref{heat} proves convergence of all the starting distances to their projected counterparts. Taking the maximum gives uniform convergence of the worst distances since the projected points become dense.

For small times, the mass outside any ball of projected radius $\delta$ tends uniformly to zero as time decreases, by the graph tail bound. The mass of that ball at stationarity is small uniformly as $\delta\downarrow0$. For the discrete measures cover the possible centers by a finite $\delta$-net and bound the masses by those of closed balls of radius $2\delta$ under weak convergence. Their limiting upper bound is $C\delta^d$. For the limiting laws pass the same tail bound using a continuous cutoff outside a slightly smaller ball. Testing membership of the ball shows convergence of the distances to one uniformly in starts as $t\downarrow0$, with the discrete assertion understood after a limit inferior in $L$. At time zero the discrete value is $1-1/M$. Together with the late-time contraction this gives uniform absolute profile convergence on the entire time axis.

\section{Strict crossing}
For every $s>0$ positivity gives $q_s(x,y)\ge c_s>0$. Subtracting the common stationary component contracts any centered signed measure in TV by at most $1-c_s$. Hence
\[
 d(x,t+s)\le(1-c_s)d(x,t).
\]
The distance cannot reach zero at a finite time. If it did, applying the spectral theorem to the centered density at half that time and using injectivity of $S_{t/2}$ would give zero distance at half time. Iterating contradicts the small-time assertion. This proves strict decrease both pointwise and for the maximum.

The inverse time is continuous jointly in $x$ and the level in $(0,1)$. Indeed a convergent sequence of arguments has inverse times in a common positive compact interval, and every limit of those times solves the same unique level equation. The analogous argument for the discrete curves uses the values at the first crossing and one step earlier. Their scaled time difference is $L^{-2}$. It follows that absolute threshold convergence is uniform over starts and levels in any compact subinterval of $(0,1)$. At these levels the limiting times are bounded below, so convergence is also relative.

\section{No lower cutoff on the accuracy}
Write $\theta_L=1-\lambda_{L,1}/L^2$ and $\rho_L=-L^2\log\theta_L$. For all sufficiently large $L$, $\theta_L$ is positive and $\rho_L\to\beta>0$. Take a first eigenfunction with supremum norm one and start where its absolute value is one. The bounded test inequality and mean zero give
\[
 \tfrac12 e^{-\rho_L m/L^2}\le d_{L,*}(m).
\]
For the reverse inequality run $\lceil L^2\rceil$ steps. The density from every start then has a bounded centered $L^2$ norm by smoothing. The remaining steps contract this norm by the corresponding power of $\theta_L$ because the spectrum is nonnegative. Enlarging a constant to absorb the initial block and earlier times gives
\[
 d_{L,*}(m)\le C e^{-\rho_L m/L^2}.
\]
The same argument applies to the continuum with $\beta$ replacing $\rho_L$, using continuous eigenfunctions. In particular
\[
 \left|\rho_L T_L(\eps)/L^2-\log(1/\eps)\right|\le C',
\quad
 \left|\beta\tau_C(\eps)-\log(1/\eps)\right|\le C'.
\]
The integer rounding error is absorbed in $C'$. In particular, with $u=\log(1/\eps)>C'$ the ratio $T_L(\eps)/(L^2\tau_C(\eps))$ lies between
\[
 \frac{\beta}{\rho_L}\frac{u-C'}{u+C'}
 \quad\text{and}\quad
 \frac{\beta}{\rho_L}\frac{u+C'}{u-C'}.
\]
Both bounds tend to one along every sequence of levels tending to zero, with no restriction on how fast $u$ grows. Any violation of Theorem B has a subsequence of levels converging in $[0,\eps_0]$. A positive limit contradicts compact inversion and a zero limit contradicts the exponential bounds. This finishes the proof.

\section{A prescribed start one site off center}
Use the half-lazy interval $0,\dots,n$ with $n$ even. The exact basis from Chapter~\ref{old22} has first two nonconstant eigenvalues
$\cos^2(\pi/(2(n+1)))$ and $\cos^2(\pi/(n+1))$ for $P$. Start at $i=n/2+1$. The first cosine has magnitude $\sin(\pi/(n+1))\asymp n^{-1}$, the second tends in magnitude to one. Put $\beta=\pi^2/4$ and take $m=\lfloor a n^2\log n\rfloor$ with $a>0$ fixed.

Testing each of the two bounded eigenfunctions gives a lower bound of constant order times the larger of $n^{-1-a\beta}$ and $n^{-4a\beta}$. For the upper bound take absolute values in the cosine expansion. The first mode contributes at most $C n^{-1-a\beta}$. The remaining sum is bounded by
\[
 C\sum_{j\ge2}\exp\{-m\pi^2 j^2/(4(n+1)^2)\}
       =O(n^{-4a\beta}).
\]
The errors in the exponents for fixed modes are $O((\log n)/n)$. The series after its first term is bounded by a geometric series. Thus for level $n^{-p}$ with $p>0$ the scaled time divided by $n^2\log n$ tends to
\[
 \max\{(p-1)/\beta,\ p/(4\beta)\}.
\]
At the exact continuum midpoint the first mode is absent and the coefficient is $p/(4\beta)$. The crossover is $p=4/3$. For larger $p$ the vanishing initial component therefore affects the leading time. This is why the small-accuracy conclusion is stated for the worst start.

\chapter{Affine margins and arithmetic periods}\label{period}
\section{An integral shift along a ray}
Suppose $b_L=Lb+c$ for fixed integer vectors, with nonempty finite fibers eventually. The recession cone $\{x\ge0:Ax=0\}$ is trivial. Indeed a nonzero rational vector there could be cleared to an integer direction giving infinitely many points, and any nontrivial rational polyhedral cone has such a vector. Consequently $|z|\le C|Az|$ for $z\ge0$ by compactness of the positive unit sphere.

The real slope slice $P=\{x\ge0:Ax=b\}$ is nonempty by scaling and taking limits. It is a bounded rational polytope. Take a common denominator $q$ for its vertices. Adding $qv$ for any vertex $v$ maps $F_L$ into $F_{L+q}$. If a coordinate is positive at some vertex, its maximum grows at least linearly on every residue, by iteration from a fixed feasible size. If it vanishes throughout $P$, its maximum is bounded. To verify the latter assertion, maximize over the real slice at $L$. A maximizing vertex can be taken with independent support columns, since a dependence allows motion until one positive variable vanishes without decreasing the objective. Each possible support gives a fixed linear function of $Lb+c$ by a left inverse. On an unbounded sequence of feasible sizes its slope is feasible in $P$, so the coordinate has zero slope. There are only finitely many supports.

\section{Stabilization}
Every shift $qv$ vanishes on the bounded indices $H$. The projected sets therefore increase on each residue class and lie in a fixed finite box. They stabilize. The same shifts prove convergence of $F_L/L$ to $P$. Every limit point is feasible, and each vertex is approximated by repeated addition from a fixed seed in the residue. For a convex combination of vertices, allocate the available number of shifts in proportions approximating the coefficients to within a bounded integer rounding error. The resulting sum approximates the combination after division by $L$, uniformly over the simplex of coefficients.

Choose base points tending after scaling to a common point of $P$ by that construction. For positive-dimensional $P$ and connected chains Theorem B gives a leading coefficient periodic with period dividing $q$. If $A$ is totally unimodular, each independent support can be solved using a nonsingular square minor with determinant $\pm1$, so $q=1$. The argument also works with a single integral nonnegative slope solution for stabilization of the bounded projection. In that case add it at each step. For a singleton slope body a different spatial scale may be needed.

\section{Every period from four variables}
Fix an integer $d\ge2$. Take
\[
 d(x+y)+u=L+d,\qquad u+v=d
\]
in nonnegative integers. The three directions are $B=(1,-1,0,0)$, $U=(-1,0,d,-d)$ and $B+U$. Write $L=dq+r$ with $0\le r<d$. Every state is
\[
 (0,q+1,r,d-r)+jB+a(B+U),
 \qquad 0\le j\le q+1-a .
\]
Indeed $u=r+da$ and $x=j$. The label $a=0$ is always possible. The label $a=1$ occurs precisely for $r=0$. Horizontal paths connect every layer and $B+U$ joins the two layers at common columns. The scaled intrinsic interval has length $1/d$ on every residue.

In these coordinates the increments are $(1,0),(-1,1),(0,1)$. The single-layer speed is $1/12$, and with two layers the extra unit of length on the lower layer affects no limiting proportion. The minimum of $2+t^2+(1-t)^2$ is $5/2$. Thus
\[
 \frac{T_L(\eps)}{L^2}=
 \frac{H(\eps)}{d^2}
 \begin{cases}
 48/5&d\mid L,\\
 12&d\nmid L
 \end{cases}
 +o(1).
\]
Any eventual period of these leading coefficients must take all large multiples of $d$ to multiples of $d$, hence be divisible by $d$. Two distinct values suffice for arbitrary minimal period. The example also shows why the number of possible coefficients need not equal the number of residues used in a proof of periodicity.
\section{A missing wedge at the boundary}
A different test keeps all interior labels and changes the end geometry. Take the nonnegative variables $(j,k,a,b,s)$ with
\[
 j+k=L-1,\qquad a+b=h-1,\qquad s=j-a .
\]
In the free coordinates $(j,a)$ the state space is $0\le a<h$, $a\le j<L$. Give each sign of $(1,0),(0,1),(1,1)$ probability $1/12$, with the other coordinates updated by the equations. Each point can move down to $a=0$ and then along the bottom, so the graph is connected. Suppose $h=o(L)$ and $1/h\to\rho$.

The state count is $M=hL-h(h-1)/2$. The scaled interval in $j/L$ has length one, since the entire bottom row is present. In a complete column the cell problem is
\[
 \frac1{12h}\min_\phi\bigg[
 h+\sum_{a<h-1}\{(\phi_{a+1}-\phi_a)^2+
                  (1+\phi_{a+1}-\phi_a)^2\}\bigg].
\]
It is solved by $\phi_a=-a/2$ and has value $(3-1/h)/24$. If $\rho>0$, the integer width is eventually constant. If $\rho=0$, the diverging width gives the same limiting matrix by Chapter~\ref{flux}. Thus $D=(3-\rho)/24$ in the $j$ chart. The ambient projection may change $j/L$ by $O(h/L)$ because $s=j-a$. Continuity at positive times makes that change immaterial.

Theorems B and C now identify the kernel uniformly over all pairs of starts and ends, even $(0,0)$ whose column contains a single point. At time $tL^2$ the limiting normalized density is
\[
 1+2\sum_{l\ge1}e^{-D\pi^2 l^2t}
              \cos(l\pi x)\cos(l\pi y).
\]
The threshold is $H(\eps)/D$. In this example a triangular set of $h(h-1)/2$ missing points leaves the leading constant unchanged from a rectangular strip of the same width. Applying the rectangular second-order estimate here would require a new bound on the errors at the slanted end.

\chapter{Dilation and counting}\label{old18}
\section{Feasible residue classes}
Let $\mathcal P=\{u\ge0:Au=b_0\}$ have dimension $r>0$ and be bounded. All vertices are rational since the defining data are integral. Choose $r+1$ affinely independent vertices $v_0,\ldots,v_r$ and an integer $h>0$ clearing all their denominators. Then
\[
 w_i=hv_i\in F_{hb_0},\qquad 0\le i\le r.
\]
The rational vertices need not all be integer points at unit scale. We handle all feasible dilations with the same argument.

For each residue class $a$ modulo $h$ containing a positive feasible integer, take its smallest such value $n_a$. Fix $z_a\in F_{n_a b_0}$. For any feasible $N$ in this class there is a nonnegative integer $j$ with
\[
 N=n_a+jh.
\]
Every combination of $j$ of the $w_i$, allowing repetition, added to $z_a$ belongs to $F_{Nb_0}$. This construction is purely arithmetic. It does not appeal to the existence of paths in the smaller fibers used to make the sum.

\section{Counting a simplex of states}
For nonnegative integers $k_i$ with sum $j$, define
\[
 z(k)=z_a+\sum_{i=0}^r k_i w_i.
\]
If $z(k)=z(l)$, subtract the two expressions and eliminate the coefficient of $w_0$. This gives
\[
 \sum_{i=1}^r(k_i-l_i)(w_i-w_0)=0.
\]
Affine independence forces equality of every coefficient. Thus the displayed states are distinct and
\[
 M_N\ge\binom{j+r}{r}.
\]
For large feasible $N$, the finitely many offsets $n_a$ are bounded independently of $N$. Hence $M_N\gtrsim N^r$. Also $z_a+jw_0$ and $z_a+jw_1$ are separated by $j\norm{w_1-w_0}$, giving $D_N\gtrsim N$.

In the other direction $D_N\le N\D_\infty(\mathcal P)$, and projection onto $r$ independent coordinates of the direction space bounds $M_N$ by $(1+D_N)^r$. This proves both orders, including the claims for nonintegral vertices. If $r=0$, every feasible dilation has one state. An empty real slice gives no positive feasible dilation.

\section{Beyond a ray}
A right hand side may admit a growing translated copy of a fixed slice without being proportional to it. Suppose
\[
 b_j=j b_0+c_j,\qquad c_j\in A\N^m.
\]
Whenever $F_{jb_0}$ is feasible, fix $y_j\in F_{c_j}$. The translation $x\mapsto x+y_j$ is injective and preserves all coordinate differences. Hence
\[
 D_{b_j}\ge D_{jb_0}.
\]
When $F_{b_0}$ is nonempty and the real slice has positive dimension, the right hand side is at least a constant times $j$ for large $j$. No support restriction on $y_j$ is used.

An upper bound needs additional information. For the constraints $x_1+x_2=j$, $x_3+x_4=j^3$, the first pair supplies a copy of a growing interval. The second forces time of order $j^6$. An embedded subfamily supplies a lower bound through its width, but it need not see the longest direction.

\chapter{Cell bounds and connecting moves}\label{old19}
\section{Two margins}
We prove Corollary~\ref{co:two}. Take $N$ labeled positions. Assign each a row label with the prescribed multiplicities. Independently choose an assignment of column labels with the given multiplicities. Counting label pairs gives an integer table. Conversely any table can be expanded into such a list.

For a fixed cell $(i,j)$ write $A_i$ for the positions assigned row $i$ and $C_j$ for the positions assigned column $j$. Then
\[
 x_{ij}=|A_i\cap C_j|.
\]
The largest intersection occurs by nesting the smaller set inside the larger. The smallest occurs by using opposite ends of the ordered positions. In both cases complete the remaining labels independently. Thus
\begin{align*}
 u_{ij}&=\min(r_i,c_j),\\
 l_{ij}&=\max(0,r_i+c_j-N),\\
 u_{ij}-l_{ij}&=\min(r_i,c_j,N-r_i,N-c_j).
\end{align*}
This proof handles zero margins as well. There is no obstacle to completion because all cells are allowed.

\section{Maximizing the width}
For any nonnegative vector $v$ of total $N$ with largest entry $v_*$,
\[
 \max_i\min(v_i,N-v_i)=\min(v_*,N-v_*).
\]
If $v_*\le N/2$ the left hand side is simply the maximum entry. If $v_*>N/2$, every other entry is bounded by their sum $N-v_*$. Thus a largest entry attains the displayed maximum in both cases.

Apply this identity to the two margins separately. The row and column can be selected independently, so taking both at maxima gives exactly the width $W$ of Corollary~\ref{co:two}.

For example let $r=(11,4,1)$ and $c=(9,5,2)$. The lower and upper endpoint matrices are
\[
 l=\begin{pmatrix}4&0&0\\0&0&0\\0&0&0\end{pmatrix},
 \quad
 u=\begin{pmatrix}9&5&2\\4&4&2\\1&1&1\end{pmatrix}.
\]
The width is five. Neither matrix is itself a feasible table. Each entry records the answer to a separate optimization problem.

\section{A monotone path for rectangles}
Let $x,y$ have the same margins. If they differ, choose a row $i$ in which $x_{ij}>y_{ij}$ for some $j$ and $x_{il}<y_{il}$ for some $l$. Column $l$ then has another row $k$ with $x_{kl}>y_{kl}$. Perform the switch
\[
 \begin{array}{c|rr}
   &j&l\\\hline
 i&-1&+1\\
 k&+1&-1
 \end{array}
\]
The two decreased entries are positive. Three cells move one unit toward their targets. The fourth can increase its distance by at most one. Consequently the total one-norm distance to $y$ drops by at least two. Repetition must terminate at $y$.

Every move changes a cell by at most one. For this graph one obtains directly
\[
 D\le R\le IJ D/2.
\]
Connectivity and the exact range formula prove Corollary~\ref{co:two}. The elementary distance argument is useful for comparing the graph diameter in \cite{ds} with the coordinate scale of our theorem. A four-cycle need not exist inside an arbitrary prescribed support, which is why the argument used unrestricted cells.

\section{One-way margins in several dimensions}
Suppose there are $k$ axes. For a prescribed cell let $m_1,\ldots,m_k$ be the multiplicities of its labels. Expanding an array into $N$ labeled positions gives $k$ subsets of sizes $m_j$. We claim the range is
\[
 \left[\Big(\sum_{j=1}^k m_j-(k-1)N\Big)_+,\ \min_j m_j\right].
\]
The nested arrangement attains the upper endpoint. For the lower endpoint, the complement of the intersection is the union of $k$ complements with lengths $N-m_j$. Their union has size at most
\[
 \min\{N,\sum_j(N-m_j)\}.
\]
Place intervals of those lengths successively on a cyclic list of $N$ positions, starting each interval immediately after the preceding one. Each has length at most $N$ and visits that many distinct positions. Their union attains the bound, whether or not the cursor makes a complete turn. Complete the other labels on each axis arbitrarily. When $N=0$ the assertion is immediate.

At $k=3$ this proves the range formula of Corollary~\ref{co:three}. The cyclic construction is for one chosen cell only. It requires no assertion that a single arrangement optimizes all cells.

\section{Exchanging labels}
To prove connectivity, expand two tables with the same one-way margins into ordered lists of $N$ labeled tuples. In coordinate one, use a permutation of the positions to match the first list to the second in that coordinate. Implement it by transpositions. Such a transposition changes only the labels of that coordinate in two tuples. It preserves the remaining coordinates at their positions.

Proceed through all axes. Every transposition induces a legal table move of the form
\[
 e_{u'}+e_{v'}-e_u-e_v,
\]
where $u',v'$ exchange a single label between $u,v$. Both old tuples were present. A transposition that leaves the table unchanged can be dropped from the projected path. The final ordered lists agree, so the tables do as well. This proves Corollary~\ref{co:three}.

The positions have disappeared from the final chain. Its proposals are indexed by the finite set of possible changes of types, independently of the number of pairs realizing a particular change at the current state. This is the step at which a walk on labeled assignments and a walk uniform on tables separate.

\section{Fixed two-way margins in three dimensions}
For the difference of two tables with the same two-way margins, every line sum is zero. Choose arbitrary entries $u_{ijk}$ for $i<I,j<J,k<K$. The array
\[
 \sum_{i<I,j<J,k<K}u_{ijk}
 (e_i-e_I)\otimes(e_j-e_J)\otimes(e_k-e_K)
\]
has exactly those entries and zero line sums. Uniqueness follows by solving first for entries with one final index, then two, then three. Thus the kernel dimension is $(I-1)(J-1)(K-1)$.

The tensor differences form a lattice basis. The argument does not show that individual tensor steps connect a nonnegative fiber. An integer linear combination may pass through negative intermediate values. To apply the time estimate choose a Markov basis or prove connectivity for the particular right hand sides. For a strictly positive real solution the affine dimension is the kernel dimension, and the dilation argument yields the exponents in Chapter~\ref{old6}.

A useful exception is the $2\times2\times2$ case. The lattice kernel has one generator with entries $\pm1$ and the nonnegative coefficient interval contains all intervening integers. Here the single signed direction does connect every feasible fiber.

\section{An exact recursion for line sums}
There is a finite width computation even without a simple cell formula. Write the $K$ layers as matrices $X^{(j)}$. Their row and column sums are prescribed, as is their matrix sum $S$. Let $\mathcal L_j$ be the list of nonnegative integer layers with those layer margins. For a chosen cell $(a,b,k_0)$ define
\[
 w_j(X)=\mathbf1_{j=k_0} X_{ab}.
\]
Let $U_j(T)$ be the maximum total reward from layers $j$ through $K$ with residual sum $T$. Use $U_{K+1}(0)=0$ and $U_{K+1}(T)=-\infty$ otherwise. Then
\[
 U_j(T)=\max_{X\in\mathcal L_j,\ X\le T}
 \{w_j(X)+U_{j+1}(T-X)\}.
\]
Every completion has one first layer and a residual completion, which proves this identity by induction. Replacing maximum by minimum and the impossible value by $+\infty$ gives the lower endpoint. The difference at $j=1,T=S$ yields the chosen cell width. Maximizing over cells computes $D$.

This can involve an enormous number of residual matrices. It is a characterization of the geometric input, without a claim of practical efficiency for large margins.

\chapter{The balanced four-factor fiber}\label{old20}
\section{The three-factor comparison}
For three factors the balanced design has just the constant and the triple product in its Walsh expansion. Thus the counts are constant on each sign class of the triple product. The two values add to $\lambda$ by any pair margin. Their difference changes by two when a unit is transferred from one group to the other, giving exactly the path of Chapter~\ref{old7}.

\section{Five free characters}
We prove Theorem~\ref{th:oa}. For $s\in\{-1,1\}^4$ let $p=s_1s_2s_3s_4$ and put
\[
 u=p(1,s_1,s_2,s_3,s_4).
\]
The product of the five coordinates is one. The map is injective because its first entry determines $p$ and hence every $s_i$. Thus it indexes all sixteen five-sign vectors of positive product.

Let $U$ be the matrix whose rows are these $u$. Its five columns are the fourth-order Walsh character and the four third-order characters. Together with the constant, the four main effects and the six pair effects they form an orthogonal basis of $\R^{16}$, each column having square norm sixteen. Indeed the product of two different characters is a nonconstant character, whose sum vanishes by changing a single sign.

Write $t=\lambda/2$. The real solutions of the balance equations are exactly
\[
 x_u=(t+u\cdot z)/2,\qquad z\in\R^5.
\]
The average entry $t/2$ is $4\lambda/16$. All remaining freedom lies in the five columns of $U$.

\section{The lattice coset}
\begin{lemma}
The sixteen entries are integers precisely when
\[
 t+\sum_i z_i\in2\Z
\]
and all $z_i$ are integers or all are half-integers in $\Z+1/2$. The first case occurs for even $\lambda$, the second for odd $\lambda$.
\end{lemma}
\begin{proof}
Changing two signs of a row gives another row. The difference of the two corresponding entries is $u_i z_i+u_j z_j$. All four sign choices at the specified positions are possible. We obtain $z_i+z_j,z_i-z_j\in\Z$ for each pair. Therefore $2z_i\in\Z$ and their fractional parts agree. The all-positive row gives the displayed parity constraint. Conversely any allowed row can be reached by changing pairs of signs, and the differences just computed are integral. Finally five half-integers sum to a half-integer while five integers sum to an integer.
\end{proof}

There are in fact two parity choices within each of the two types. For a given $t$ the displayed congruence selects one. Ignoring this distinction in the reduction algorithm would allow terminal points that cannot be joined by the proposed moves.

\section{The boundary in five coordinates}
Put
\[
 S=\sum_i |z_i|,\qquad a=\min_i |z_i|,\qquad
 h(z)=S-2a\, \mathbf1_{\prod_i z_i>0}.
\]
The smallest possible value of $u\cdot z$ is $-h(z)$. To make every contribution negative one chooses the signs opposite to those of $z$. If the resulting product is negative, the least expensive correction reverses a coordinate of smallest absolute value. A zero coordinate permits a free sign choice. It follows that
\[
 x\ge0\quad\Longleftrightarrow\quad h(z)\le t.
\]
Since $a\le S/5$, this implies $S\le5t/3$.

\fig{\begin{tikzpicture}[scale=.82]
\foreach \i/\h in {0/3,1/2,2/1,3/1.5,4/2.5}{
\fill[sea!55] (1.4*\i,0) rectangle ++(.82,\h);
\node[below] at (1.4*\i+.41,0) {$|z_{\the\numexpr\i+1\relax}|$};}
\draw[rust,very thick] (2.8,1)--(3.62,1);
\draw[rust,->] (4,3.5)--(3.25,1.15);
\node at (4.3,3.95) {least sign penalty};
\end{tikzpicture}}{The parity restriction may require one sign to agree with the coordinate. Its extra cost in the dot product is twice the shortest bar.}

\section{Exact extrema}
Each count obeys
\[
 x_u\le(t+S)/2\le4t/3.
\]
Half-integer coordinates have $S\ge5/2$, so $h\ge3/2$ and the case $\lambda=1$ is impossible.

Let $m_0=\lfloor4t/3\rfloor$, $b=m_0-t$ and $a_0=4t-3m_0$. For integer or half-integer $t\ge1$ one has $b\ge0$. This follows immediately for $t\ge3$ from the floor bound and by inspection for $1,3/2,2,5/2$. Consider
\[
 z=(b+a_0,b,b,b,b).
\]
The coordinate sum is $5b+a_0=2m_0-t$. Thus the all-positive cell equals $m_0$ and the integrality conditions hold. When $b>0$, $h=3b+a_0=t$. When $b=0$ the same equality follows from $a_0=t$. A minimum cell is zero.

Even sign reversals act transitively on the sixteen indices and preserve the solution set. They therefore transfer this zero to the originally maximizing cell in a second table. Its width equals $m_0$, proving
\[
 D=\lfloor 4t/3\rfloor=\lfloor2\lambda/3\rfloor.
\]

\section{Twenty directions}
In the $z$ coordinates take
\[
 e_i+e_j,\quad e_i-e_j,\qquad 1\le i<j\le5.
\]
In counts these give $(U_i+U_j)/2$ or $(U_i-U_j)/2$ for columns $U_i,U_j$. Each ordered pair of signs occurs four times, so every count displacement has four entries $+1$, four entries $-1$ and eight zeros. This is a degree-four squarefree move. Orthogonality makes the twenty directions distinct up to sign.

Each step changes two coordinates by units, with any combination of signs. It preserves the congruence $t+\sum z_i\in2\Z$. To prove connectivity we reduce every vector to a small central set. The quantity $h$ need only stay below $t$. It may stay constant even when the vector moves toward the center.

\tab{\begin{tabular}{lll}\toprule
Class&terminal vectors&connection\\\midrule
Integral, $t$ even&zero&trivial\\
Integral, $t$ odd&$\pm e_i$&change axis\\
Half-integral&$|z_i|=1/2$&flip two signs\\
\bottomrule\end{tabular}}{The parity condition specifies the terminal class. In the last row it specifies the parity of the number of minus signs.}

\section{Reduction on the integral coset}
If at least two coordinates are nonzero, shrink two of them by one in absolute value. This lowers $S$ by two. As long as no coordinate vanishes, the sign product is unchanged and the minimum decreases by at most one. The possible loss of the correction $2a$ is therefore at most two. If a coordinate becomes zero, the old minimum was at most one and the same bound holds. Thus $h$ never increases.

If only one coordinate of magnitude $j\ge2$ remains, move to magnitudes $(j-1,1,0,0,0)$ in suitable order. The intermediate $h$ equals $j$. Now shrink both nonzero coordinates, leaving magnitude $j-2$ on the original axis. Repeat until reaching zero or a signed unit vector.

Two signed unit vectors on different axes are adjacent. Opposite unit vectors on one axis are joined in two steps through another axis. All these states satisfy $h\le1\le t$ and the same congruence when they occur. This connects the terminal set and hence the integral class.

\section{Reduction on the half-integral coset}
If two magnitudes are at least $3/2$, shrink both toward zero by one. Their signs remain fixed. The previous $S$ and $a$ estimate still applies. If only one magnitude is at least $3/2$, shrink it by one and reverse the sign of a coordinate of magnitude $1/2$. This reduces $S$ by one and costs at most one in the correction term. Thus the path remains feasible.

After finitely many such steps, every magnitude is $1/2$. Let $j$ be the number of minus signs. The coordinate sum is $5/2-j$, so the parity condition fixes $j$ modulo two. Any two terminal vectors differ in an even number of signs. Flip pairs of differing signs until the vectors agree. Both the sum of magnitudes and the sign product stay fixed, so $h$ is constant.

Combining the two classes proves connectivity for every feasible balanced right hand side. Theorem~\ref{th:main} now gives the asserted time. This argument uses the equal prescribed pair counts at the very first step, in writing the solution as a constant vector plus the five characters. It does not establish the same reduction on an arbitrary translate of their span.

\chapter{Residual capacities and cycles}\label{old21}
\section{Lifting a network to a fiber}
Let $B_G$ denote the signed vertex-arc incidence matrix, with the tail positive. Subtract lower bounds and introduce complementary capacities.
\[
 y=x-l,\quad s=u-x,\quad
 B_G y=b-B_G l,\quad y+s=u-l.
\]
The last two equations have a fixed coefficient matrix. A change $h$ of the original flow lifts to $(h,-h)$, preserving the maximum norm. The choice of lower bounds has no effect on differences.

For every simple undirected cycle choose a traversal and write $h_e=+1$ if arc $e$ is used forward, $-1$ if backward, and zero otherwise. Each vertex has one incoming and one outgoing traversal, so $B_G h=0$. The proposed updates of $y,s$ retain their sum. A failed bound check is precisely a negative coordinate of the lifted state.

\section{Conformal cycle decomposition}
Take the difference $z=x'-x$ of feasible integer flows. For each arc with $z_e>0$ create $z_e$ copies in the given orientation. For negative $z_e$ create $-z_e$ copies reversed. Every vertex has equal indegree and outdegree. If any edges remain, follow unused edges until a vertex repeats. The portion between its first and next visits contains a directed simple cycle, by stopping at the first repetition.

Remove that cycle and repeat. Removal preserves balance and decreases the number of copies. Since one original arc has copies of only one sign, a two-edge cycle must use two distinct original arcs. Each step moves the original flow toward its target on every used coordinate. Consequently every intermediate state satisfies all lower and upper bounds.

This proves connectivity and gives
\[
 \norm{x'-x}\le d(x,x')\le\tfrac12\|x'-x\|_1.
\]
For an allowed-cell bipartite support, orient edges from rows to columns and use nonnegative flows with supply equal to row sums and demand equal to column sums. An upper bound of $N$ on each edge changes no feasible state. The same argument proves the support claim in Chapter~\ref{old5}.

\section{An exact width formula}
Choose a feasible base flow $x$. Give each original arc $a$ two residual arcs with capacities $u_a-x_a$ forward and $x_a-l_a$ backward. For an arc $e=(v,w)$ delete both of its residual copies. In the remaining network write $F_e(i,j)$ for the maximum flow from $i$ to $j$.

\begin{proposition}
The width of arc $e$ is
\begin{align*}
 w_e={}&\min\{u_e-x_e,F_e(w,v)\}\\
       &+\min\{x_e-l_e,F_e(v,w)\}.
\end{align*}
\end{proposition}
\begin{proof}
Increasing $e$ by $a$ units requires a compensating flow of $a$ units from $w$ to $v$ in the remaining residual graph. Indeed the difference of two feasible flows, with that arc removed, provides exactly such a residual flow. Conversely any such compensation plus the increase on $e$ gives a circulation. On each other arc the net of its two residual flows stays in the allowable interval. Integral capacities permit an integral compensation at every integer value up to the maximum, by augmentation or truncation of a path decomposition. The decrease is identical with $v,w$ interchanged. Add the two ranges around $x_e$.
\end{proof}

\section{Cut certificates}
For clarity, the maximum in the preceding proof is over ordinary single-commodity flows. A cut separating the residual source $i$ from its sink $j$ bounds every feasible value by the sum of its outward capacities. Starting at zero, augment along a residual path by its integral bottleneck while any path remains. Each augmentation increases the value by at least one and the capacity out of the source is finite.

At termination let $S$ be the vertices reachable from $i$ by positive residual capacity. Then $j\notin S$. Every forward arc across the cut is saturated and each opposite arc has zero flow, because its reverse would be available. The achieved value equals the cut capacity. This proves the min-cut assertion used by the formula without requiring any assumption of real-to-integral rounding.

Computing both extrema for each labeled arc requires at most $2|E|$ such optimizations once a feasible base flow is known. One can also check feasibility by subtracting lower bounds, connecting a new source to positive supplies and negative supplies to a new sink, and asking for saturation of the added arcs when total supply vanishes. On an infeasible instance there is no sampling law to normalize.

Together the lift, connectivity and the cut formula prove Corollary~\ref{co:flow}.

\section{The slack map for general inequalities}
For $S_h$ in Chapter~\ref{old8} the lift $\iota(x)=(x,h-Cx)$ determines the entire state. For any two points,
\[
 \norm{\iota(x)-\iota(y)}
 =\max\{\norm{x-y},\norm{C(x-y)}\}.
\]
Using the maximum absolute row sum to bound the last term gives the stated width comparison. Projection of a move in the kernel of $[C\ I_p]$ is injective because the slack component must equal $-Cg$ for original component $g$. Rejection agrees exactly on the two spaces.

Consider, for example, the fixed knapsack
\[
 S_H=\{x\in\N^m:\sum_i a_ix_i\le H\}
\]
with positive integer weights. The single-coordinate moves $\pm e_i$ connect every fiber after lifting. To reach zero one simply removes items. The coordinate extrema are zero and $\lfloor H/a_i\rfloor$. Consequently
\[
 D_{\mathrm{original}}=\lfloor H/\min_i a_i\rfloor.
\]
With $m$ and the weights fixed, the uniform item-count walk takes order $H^2$ proposals. Sampling labeled subsets with binary item indicators is a different family when the number of items grows.

\chapter{An interval benchmark}\label{old22}
\section{An exact eigenbasis}
For states $0,\ldots,n$ let $P$ choose a direction of length one, with the half-lazy rejection rule. For $0\le k\le n$ set
\[
 \theta_k=\frac{k\pi}{n+1},\qquad f_k(j)=\cos((j+1/2)\theta_k).
\]
The interior averaging rule gives
\[
 Pf_k(j)=\tfrac12(1+\cos\theta_k)f_k(j).
\]
At the left endpoint use $f_k(-1)=f_k(0)$ in the same recurrence. At the right endpoint use $f_k(n+1)=f_k(n)$, a consequence of $\sin((n+1)\theta_k)=0$. These identities encode the rejected proposals. The eigenvalues decrease strictly with $k$, so the $n+1$ functions form a basis by symmetry.

In particular
\[
 t_{\rm rel}=\frac2{1-\cos(\pi/(n+1))}
 \sim \frac4{\pi^2}n^2.
\]
This is a relaxation constant. Obtaining the mixing constant involves the remaining eigenfunctions as well as the slowest one.

\section{The profile from the exact sum}
Elementary summation of the geometric progression for the double angles shows $\sum_{j=0}^n f_k(j)^2=(n+1)/2$ for $k>0$. Thus the transition density with respect to uniform measure equals
\[
 (n+1)P^l(i,j)=1+2\sum_{k=1}^n
 \cos^{2l}(\theta_k/2) f_k(i) f_k(j).
\]
Fix $t>0$ and put $l=\lfloor n^2t\rfloor$. For fixed $k$ the multiplier tends to $e^{-\pi^2k^2t/4}$. The bound $\cos u\le e^{-u^2/2}$ on $[0,\pi/2]$ follows by integrating $\tan u\ge u$. Hence for $t$ bounded below by a positive number and sufficiently large $n$ the tail is bounded by a summable Gaussian sequence independent of the starting and ending points.

Writing $u_i=(i+1/2)/(n+1)$, we obtain convergence at the grid points, uniform in $i,j$, to
\[
 p_t(u,v)=1+2\sum_{k\ge1}e^{-\pi^2 k^2 t/4}
 \cos(k\pi u)\cos(k\pi v).
\]
Continuity and uniform approximation by finite sums justify passage to the Riemann integrals of absolute differences. The maximum over the dense grids then converges to the maximum over $[0,1]$.

\section{Why the endpoint is worst in the limit}
Put $g_t(v)=p_t(0,v)-1$, extended evenly and with period two. The angle addition identity gives
\[
 p_t(u,v)-1=\tfrac12(g_t(v-u)+g_t(v+u)).
\]
The integral of the absolute value on $[0,1]$ is bounded by the average of the two integrals of $|g_t|$ over the shifted intervals. By evenness the second interval $[u,1+u]$ can be reflected to $[-1-u,-u]$. Together with $[-u,1-u]$ these intervals cover one full period. This proves that $u=0$ attains the maximum.

Consequently the limiting distance is
\[
 d(t)=\int_0^1\left|\sum_{k\ge1}e^{-\pi^2 k^2t/4}
 \cos(k\pi v)\right|\,dv.
\]
For completeness, the period-two density $1+g_t$ is positive. It equals twice the periodization of the real Gaussian density $(\pi t)^{-1/2}e^{-v^2/t}$, as is seen by computing Fourier coefficients. It has a positive minimum at every positive time, so a fixed additional time strictly contracts any positive distance. The density concentrates near zero as $t$ decreases to zero and converges uniformly to one as $t$ grows. Thus $d(t)=1/4$ has a unique solution. Bracketing it by two times proves convergence of the rescaled mixing times.

\section{Finite computations}
The companion program \texttt{check\_small.py} computes the exact first crossing of the threshold without floating-point comparisons. At time $l$, store $a_{ij}=4^l P^l(i,j)$ as an integer. To advance one step, add twice the old entry and its two neighbors, copying an endpoint in place of a missing neighbor. Put $m=n+1$. The threshold test is
\[
 2\max_i\sum_j |ma_{ij}-4^l|\le m4^l.
\]

\tab{\begin{tabular}{rrrr}\toprule
$n$&$\mix(1/4)$&$t_{\rm rel}$&$\mix(1/4)/n^2$\\\midrule
1&1&2.000&1.0000\\
2&3&4.000&0.7500\\
4&9&10.472&0.5625\\
8&31&33.163&0.4844\\
16&110&117.461&0.4297\\
32&413&441.689&0.4033\\
\bottomrule\end{tabular}}{Exact proposal counts and rounded relaxation times. In a balanced two-by-two table $n$ is the common margin, half the total count.}

Even here, replacing the finite time by its leading asymptotic expression at small widths incurs visible error. The uniform theorem estimates the growth rate. It does not claim that substituting a limiting coefficient gives an upper bound for finite samples.

\chapter{Checks on small fibers}\label{old23}
\section{Testing the cell formula}
There are two distinct enumerations in the table check. The first loops over the six entries of a two-by-three table, retaining those with total at most four. It groups the results by ordered margins. The second takes margins from the resulting list and enumerates possible first rows using the column bounds. Once that row is fixed, the second is uniquely determined.

For total $j$, the possible margin pairs number
\[
 (j+1)\binom{j+2}{2}.
\]
All such pairs are feasible by the label construction. At totals zero through four the counts are $1,6,18,40,75$, respectively. The two enumerations agree on the state counts for all 140 pairs. For each pair the maximum of the three first-row widths agrees with the four-term formula of Corollary~\ref{co:two}. It suffices to take the first row since the second entries are the corresponding column sums minus those values.

These checks include zero margins, a single feasible table and heavily forced cells. The proof covers arbitrary sizes. The finite calculation is a check of conventions that often cause disagreements between implementations.

\section{A lattice check for balanced designs}
Use the integer vector $y=2z$ in the Walsh representation. Each coordinate satisfies $|y_i|\le\lambda$ because $S-2a\ge\max_i|z_i|$. The constraints reduce to
\begin{align*}
 y_i&\equiv\lambda \pmod 2,\\
 \lambda+\sum_i y_i&\equiv0\pmod4,\\
 \sum_i|y_i|-2\min_i|y_i|\mathbf1_{\prod_i y_i>0}&\le\lambda.
\end{align*}
Even when the product vanishes, the correction is zero. Starting from any retained vector, search the resulting finite set by adding $\pm2$ in two distinct coordinates. The all-positive cell is $(\lambda+\sum_i y_i)/4$.

\tab{\begin{tabular}{rrrr}\toprule
$\lambda$&runs&states&cell width\\\midrule
1&4&0&undefined\\
2&8&10&1\\
3&12&16&2\\
4&16&51&2\\
5&20&96&3\\
6&24&196&4\\
7&28&336&4\\
8&32&581&5\\
\bottomrule\end{tabular}}{The search visits every retained state at each feasible index. The count is before quotienting by permutations of factors or level reversals.}

\section{What makes a useful check}
The interval computation tests a transition matrix and all its starting points. The table computation tests a projection and the extrema of its image. The design computation tests a congruence class, a boundary inequality and connectivity. Their logical roles differ.

\begin{description}
\item[Time.] A first crossing must be compared with every earlier time or obtained by a monotone search. The program proceeds in increasing order from the identity kernel.
\item[Width.] Maximizing a cell over labeled assignments and taking the number of resulting tables are different operations. Both checks enumerate count vectors exactly once within each fiber.
\item[Connectivity.] Legal changes are tested against the complete set of retained states. The search uses both signs and includes no step of degree six.
\end{description}

The design test evaluates all sixteen signed inequalities directly, independently of the shortcut using the minimum absolute coordinate. A further test forms the binary three-way switches by exchanging coordinates of each unordered observation pair. Both possible choices of the decreasing pair occur, so after identifying opposite signs it divides the resulting multiplicities by two. It checks the action on each pair and triple contrast from Chapter~\ref{threeop}.

Run \texttt{python3 anc/check\_small.py} in the source directory. No external package, seed or network access is required. All equality checks are integral. The trigonometric expression for the relaxation time is evaluated in floating point only for display. The loops over small sizes are intended for reproducibility and are not the algorithms used to prove the asymptotic estimates.

\chapter{Tests of the hypotheses}\label{old24}\label{tests}
\section{Changing the move list with the fiber}
Consider the same path states $0,\ldots,n$ with total $n$ in two variables. If the list includes all multiples $j(1,-1)$ for $1\le j\le n$, every pair of distinct states has transition probability $1/(4n)$. Write $M=n+1$ and $\Pi$ for uniform averaging. Then
\[
 P=(1-M/(4n))I+\frac M{4n}\Pi.
\]
Diagonalization, or direct multiplication, gives
\[
 d_P(t)=(1-1/M)(1-M/(4n))^t.
\]
The time at threshold $1/4$ is bounded independently of $n$. The coordinate width still equals $n$. The newly available long jumps violate the bounded-step assumption behind the coordinate variance lower bound.

Keeping a fixed short list and assigning a move a probability that tends to zero can have the opposite effect. On a product of two intervals, choosing one coordinate with probability $p_n$ slows its projected relaxation by $1/p_n$. A bound uniform over all choices of positive weights is therefore impossible.

\section{Choosing a legal neighbor}
Let $d_x$ be the degree in a connected graph with at least two vertices. A proposal uniform on the feasible neighbors has probabilities $q(x,y)=1/d_x$ on edges. Detailed balance instead holds for the probability proportional to $d_x$, since $d_xq(x,y)=1$ on each oriented edge.

To preserve uniform mass, accept the proposal with probability $\min(1,d_x/d_y)$. With half holding the off-diagonal weights become
\[
 \widehat P(x,y)=\frac1{2\max(d_x,d_y)}.
\]
The graph is unchanged and $1\le d_x\le2s$. These weights lie between $1/(4s)$ and $1/2$. The energy comparison, local variance proof and coordinate upper estimate on the gap carry over. The spectrum remains nonnegative. Consequently the same two-sided time estimate holds for this corrected feasible-neighbor walk with a fixed list.

This conclusion concerns the comparison of two kernels on one fixed family. The number of directions to test and the work needed to compute both degrees can matter substantially in a growing-dimensional implementation.

\section{Changing the target measure}
On the path $0,\ldots,n$ let a target have masses proportional to $2^{-j}$. Use the same lazy unit proposal, accepting decreases and accepting increases with probability $1/2$. From every positive interior point the drift toward zero is $1/8$. At $n$ it is $1/4$.

Run two chains with common increments, decrementing with probability $1/4$, incrementing with probability $1/8$, and otherwise staying put. Clip both results to the interval. The updates preserve order. Once the chain started from $n$ hits zero, all possible initial states have coalesced. If $T$ is that hitting time, summing the drift for the stopped process gives
\[
 0\le \mathbb E X_{t\wedge T}\le n-\tfrac18\mathbb E(t\wedge T).
\]
Thus $\mathbb E T\le8n$ and the coupling bound gives $\mix(1/4)\le32n$. Conversely a start at $n$ stays above $n/2$ for the first $\lfloor n/2\rfloor-1$ steps, while the stationary mass there tends to zero. Hence the order is $n$.

The example has exactly the same graph and width as the uniform interval. The difference occurs because one end carries exponentially little stationary mass. The two separated balls used for the variance lower bound no longer have comparable mass.

\section{A growing binary cube}
Take $q$ independent binary pairs with $x_i+y_i=1$, updated by choosing one pair uniformly and one sign uniformly after the extra hold. The state space is a $q$-dimensional cube in its reduced coordinates. Every original coordinate has width one. Each step flips a particular bit with probability $1/(4q)$.

A sign character of one bit is therefore an eigenfunction with eigenvalue $1-1/(2q)$. The eigenfunction lower bound gives a time at least of order $q$ at fixed precision. Thus even a width of one permits arbitrarily long mixing times when the matrix changes.

\tab{\begin{tabular}{>{\raggedright\arraybackslash}p{.38\linewidth}>{\raggedright\arraybackslash}p{.44\linewidth}}\toprule
Modification&Effect on the argument\\\midrule
All multiples allowed&One move can cross the width.\\
Vanishing move weights&The energy lower bound deteriorates.\\
Feasible neighbors only&Degree bias changes stationarity.\\
Geometric target&An extreme ball loses mass.\\
Growing binary cube&The constants depend on dimension.\\
\bottomrule\end{tabular}}{Each example changes a specific input of the theorem.}

\section{Choosing proposal weights}
Fix one fiber and a collection of move directions. Among probability vectors $p$ on these directions, consider the gap as a function of $p$. For each normalized mean-zero $f$, the Dirichlet form is linear in $p$. Its minimum over such functions is concave. If a symmetry group of the fiber acts transitively on the directions, averaging the weights over the group gives the uniform vector. Concavity and invariance then show that uniform weights maximize the gap.

\chapter{Boxes, simplexes and flow spaces}\label{examples}
\section{Independent coordinate directions}
Encode $0\le j_i\le n_i$ by pairs with sums $n_i$. Use the $d$ coordinate transfers with each sign proposed with probability $1/(4d)$. If $n_i/L\to a_i>0$, the intrinsic body is $\prod_i[0,a_i]$ and the coefficient is $1/(4d)$ in every free coordinate. This follows either by applying Theorem A in the free coordinates or by pulling the gradients back from the paired coordinates. The paired tangent vectors have squared length two, which cancels when evaluating the free coordinate.

On this product the continuum heat kernel factors. Put $t_i=t/(4da_i^2)$ and
\[
 K_u(x,y)=1+2\sum_{l\ge1}e^{-\pi^2l^2u}
                       \cos(\pi lx)\cos(\pi ly).
\]
The density relative to normalized volume in the rescaled unit cube is $\prod_i K_{t_i}(x_i,y_i)$. The Neumann cosine products form an orthogonal basis, which proves the factorization even though the discrete chain attempts only one coordinate per step.

Fold a product of circles of length two coordinatewise about zero. Starting at any point of the torus gives the same distance to uniform before folding. Folding contracts TV. From the origin the density difference has constant sign on each orbit of the coordinate reflections, so there is equality. Consequently all corners attain the maximum, and the time is the unique root in $t$ of
\[
 \tfrac12\int_{[0,1]^d}
 \left|\prod_i K_{t_i}(0,y_i)-1\right|\dd y=\eps .
\]
The first positive eigenvalue is $\pi^2/(4d\max_i a_i^2)$. For a collapsed coordinate with its own independent proposals the corresponding steps become invisible, but their share in $4d$ remains. For instance a rectangle of side lengths $L$ and $\lfloor\sqrt L\rfloor$ has limiting time $8H(\eps)$ in units of $L^2$. A path using its sole direction has time $4H(\eps)$.

\section{Particles transferred on a graph}
For $r$ sites with total $L$, transfer one particle along each oriented edge of a connected simple graph with probability $p=1/(4|E|)$. A particle can be routed along any path from a surplus site to a deficient site, remaining available for the next edge after each step. This proves connectivity without assuming an initially occupied intermediary. The continuous simplex is obtained by rounding each of the first $r-1$ coordinates of an interior point and filling the last. The coefficient on the tangent space is
\[
 p\sum_{\{i,j\}\in E}(e_i-e_j)(e_i-e_j)^\top=p\,\mathcal L_G ,
\]
where $\mathcal L_G$ denotes the combinatorial graph Laplacian. On the complete graph the eigenvalue on the tangent space is $rp=1/(2(r-1))$. For a path graph there are unequal eigenvalues when $r\ge3$. Thus the same simplex can carry a different reflection law. On the face with coordinate $i$ zero the push is proportional to $\mathcal L_G e_i$, with negative components precisely at neighbors of $i$.

The physical clock of a constant-rate zero-range process can be recovered if each oriented edge rings at rate one, including attempted transfers from empty sites. The generator of that continuous chain is $(P-I)/p$. Its time variable corresponding to $m$ discrete proposals is $pm$ in the diffusion limit, as follows from the same scalar semigroup comparison. Multiplying rates by occupancies would change both this computation and the stationary weights.

\section{Network constraints}
For a capacitated network as in Chapter~\ref{old8}, let $x$ denote the edge flows and use the lift $(x,u-x)$. A signed cycle vector $c$ becomes $(c,-c)$. Suppose the scaled real feasible flow body has a point satisfying every capacity strictly, with linear conservation equations converging under scaling. We assume integer balances and capacities with feasible integer fibers. Approximation follows by choosing an integer base flow and rounding the difference from a real flow in the fixed circulation lattice. For varying balances, first add an $o(L)$ real correction to a scaled strict target using a fixed right inverse on the incidence image. The slack absorbs both errors. Convex interpolation with the strict point handles boundary targets.

In the physical edge coordinates the coefficient is $p\sum_c cc^\top$ on the circulation space. This expression follows by applying the linear projection to the covariance of the lift. If the graph has one independent cycle and the feasible parameter interval has limiting length $a$, a single cycle pair gives time $4a^2 H(\eps)$ in units of $L^2$. With two edge-disjoint cycles and no further independent cycle, strict capacity intervals give a box and the preceding product integral applies. A bridge has no component in either cycle and can be removed after its forced flow is determined.

\section{A nonorthogonal chart}
Take a graph with three parallel routes oriented from source to sink. Let their flows be $(x_1,x_2,x_3)$ of fixed total and use the three pairwise transfers. In coordinates $(x_1,x_2)$ the directions are $(1,0),(0,1),(1,-1)$, giving
\[
 T=\tfrac1{12}\begin{pmatrix}2&-1\\-1&2\end{pmatrix}.
\]
The coordinates of the intrinsic simplex have Gram matrix with diagonal two and off-diagonal one. Multiplying $T$ by this Gram matrix gives $I/4$, as required for the complete three-site model. A Euclidean normal reflection in the drawn right triangle would solve a different problem. For example the push at $x_1=0$ changes the second coordinate in ratio $-1/2$ to the first.
\chapter{A five-dimensional design constant}\label{design}
\section{From the lattice to the operator}
Use the notation of Chapter~\ref{old20}. Put $N=4\lambda$, $n=N/8$ and $y=z/n$. The body is
\[
 K_5=\{y:u^\top y\ge-1,\ u\in\{-1,1\}^5,\ \prod_i u_i=1\}.
\]
The origin is strict. To approximate any strict target, round $ny$ to the coset with the required common fractional part, then change one coordinate by one if necessary to obtain the right parity. The total error is bounded and strict slack is of order $n$. The difference between even and odd indices therefore has no effect on the body or the limiting form.

For each unordered pair $i<j$ the sum of the outer products for $e_i+e_j$ and $e_i-e_j$ is $2(e_ie_i^\top+e_je_j^\top)$. Summing gives $8I$. A directed proposal has probability $1/80$, and $N/n=8$. Hence the generator in $y$ on time scale $N^2$ is
\[
 \frac{64}{80}\,8\Delta=\frac{32}{5}\Delta .
\]
The centered normalized count vector is $Uy/16$ and $U^\top U=16I$. Lengths in the table are a quarter of those in these coordinates, giving coefficient $2/5$ in the induced table metric.

\section{Reducing the maximum}
Permutations and even sign changes form a group $G$ of order $5!\cdot16=1920$. They preserve both the body and the form. A fundamental chamber is
\[
 y_1\ge y_2\ge y_3\ge y_4\ge|y_5|,\qquad
 y_1+y_2+y_3+y_4-y_5\le1 .
\]
Indeed order the absolute values and make the first four signs positive. To minimize the signed inner product subject to positive sign product one sacrifices at most the smallest absolute component. The last displayed inequality follows. The ordered cone is generated by the first three initial strings of ones padded with zeros and $(1,1,1,1,\pm1)$. To see this, use differences of successive coordinates for the first three coefficients and $(y_4\pm y_5)/2$ for the last two. Cutting the rays by the last inequality gives a simplex $F$ with the origin and five other vertices.

Let $k_t$ be the normalized kernel on $K_5$ and $\nu_F$ uniform probability on $F$. The leading time at accuracy $1/4$ is the unique solution of
\[
 \max_{a\in F}\frac1{3840}
 \int_F\sum_{g\in G}|k_t(a,gy)-1|\dd\nu_F(y)=\frac14 .
\]
Simultaneous transformation of both arguments preserves the kernel. This allows moving the initial point to $F$. Partitioning the integral into images of $F$ then gives the formula, since overlaps are null. Averaging the kernel inside the absolute value would lose the discrepancy within each orbit.

\section{An explicit lower bound}
Write $S=\sum_i|y_i|$ and $m=\min_i|y_i|$. The feasibility condition is $S-2m\one_{\{\prod y_i>0\}}\le1$. In each orthant of positive product the part beyond $S=1$ is the simplex with vertices $u_i e_i$ for $1\le i\le5$ and $u/3$, where $u$ is the orthant sign. The barycentric weights on the first five vertices are $|y_i|-(S-1)/2$, with remaining weight $3(S-1)/2$. They are nonnegative and sum to one. The central cross-polytope has 32 orthant simplexes. Each added simplex has volume $2/3$ of a central one by comparing heights above the same base. The 16 additions thus occupy one quarter of the body.

For a uniform point of a five-simplex with vertices $v_i$, integrating barycentric monomials gives
\[
 \mathbb E |Y|^2=
 \bigg(\sum_i|v_i|^2+\Big|\sum_i v_i\Big|^2\bigg)/42 .
\]
Indeed the mixed barycentric second moment is $1/(6\cdot7)$ and the diagonal one twice this value, obtained by integrating two coordinates over the unit triangle with weight proportional to $(1-x-y)^3$. On a central simplex the numerator is ten. On an added simplex it is $5+5/9+80/9=130/9$. Thus the mean square is $50/189$. Sign and permutation symmetry give each coordinate mean zero and variance $10/189$. Its Rayleigh quotient bounds the gap by $(32/5)(189/10)=3024/25$. Testing the first eigenfunction at its maximum absolute value proves
\[
 \lim_{N\to\infty}T_N(1/4)/N^2\ge 25\log(2)/3024 .
\]
The argument determines a lower bound without selecting a worst vertex. The axial and diagonal vertices have distinct lengths and symmetry alone cannot compare their distances to equilibrium.

\chapter{Folding the equilateral triangle}\label{fold}
\section{The translation lattice}
For the table of Chapter~\ref{tri}, use the first row divided by $n$. The site model gives coefficient $1/4$ at scale $n^2$ and $9/4$ at scale $N^2$. Place the vertices at $0,a,b$ with $|a|=|b|=\sqrt2$ and $a\cdot b=1$. The two side reflections at zero generate a subgroup of order six preserving the lines in directions $a,b,b-a$. Their product is a rotation by $120^\circ$, and every word reduces to a power of this rotation with at most one final reflection. Their six copies of the triangle form the regular hexagon with vertices $\pm a,\pm b,\pm(b-a)$.

Reflection in the opposite side, composed with reflection in its parallel through zero, translates by $a+b$. Rotating through $120^\circ$ and reversing the resulting translation gives a second translation $2a-b$ (with $b$ counterclockwise from $a$). The lattice generated by these two vectors has fundamental area six times the triangle area. Indeed their coordinate determinant in $(a,b)$ has magnitude three. Their squared lengths are six and their inner product is three. The six shortest nonzero translations are the two generators, their difference and their negatives. The perpendicular bisectors cut out precisely the hexagon just described, so its translates tile the plane modulo edges.

\section{Neumann evolution under the quotient}
Use normalized area on the flat torus of this translation lattice. The six orthogonal maps preserve the lattice and permute the six triangular sectors. Folding to the original triangle pushes probability area to probability area. Pullback is an isometry on $L^2$ onto the invariant functions. It also preserves the normalized gradient energy. For smooth functions on the closed triangle the reflected pieces have equal traces at paired edges. Integration by parts within pieces cancels the boundary contributions in the weak first derivative. Density then gives the assertion for $H^1$. Conversely restriction of an invariant Sobolev function gives the inverse map with the same energy.

The torus semigroup commutes with the group, so its restriction to invariant functions is the Neumann semigroup on the triangle by uniqueness of the form resolvent. Continuity extends the identity to a start on a face or a vertex. Total variation decreases on pushing forward, and the torus distance is independent of the start by translation. Starting at zero, the torus density is invariant under the entire folding group. The set where it exceeds one is therefore itself a pullback up to null sets, proving equality in the TV comparison.

\section{Fourier variables}
The inverse Gram matrix of the two periods has diagonal $2/9$ and off-diagonal $-1/9$. Reversing the second dual index gives squared dual length $2(h^2+hl+l^2)/9$. With coefficient $9/4$ the multiplier at scale $N^2$ becomes
\[
 \exp\{-4\pi^2(9/4)t\,2(h^2+hl+l^2)/9\}
 =e^{-2\pi^2t(h^2+hl+l^2)} .
\]
The continuum threshold thus reduces to the two-dimensional integral in Appendix~\ref{trianglecert}. The two certified signs there and strict decrease prove the bracket in Chapter~\ref{tri}. Since both inequalities for the limiting coefficient are strict, eventual inequalities for the discrete sequence follow. This argument does not provide a finite starting index.
\chapter{Three-way tables and proposal multiplicity}\label{threeop}
\section{The orthogonal decomposition}
Let the three dimensions be $a,b,c\ge2$. Divide by the total $L$ and assume strictly positive limits for every one-way margin on this scale. The product of the three limiting proportion vectors gives a strictly positive solution. The real body is approximated by the integer fibers. Indeed a target multiplied by $L$ can first be corrected by $o(L)$ in the real space to match the actual margins, using a fixed right inverse on the image of the constraint matrix. Subtract any feasible integer state, round this difference in the kernel lattice, and add the state back. The resulting bounded error is absorbed at every strict target. Interpolating toward the product solution then handles the whole boundary.

Write $\R^a=E_a\oplus U_a$ with $E_a$ the constants and $U_a$ the vectors of sum zero. Use analogous notation for the other factors. In the tensor decomposition of arrays, the space of displacements preserving all three one-way margins is the orthogonal sum
\[
 V=V_{ab}\oplus V_{ac}\oplus V_{bc}\oplus V_{abc}.
\]
Here $V_{ab}=U_a\otimes U_b\otimes E_c$ with the other pair spaces defined by permutation, and $V_{abc}=U_a\otimes U_b\otimes U_c$. Indeed summing over two factors kills precisely those simple tensors with a contrast among those factors. The three prescribed margins together determine the constant and each single-factor contrast.

\section{Start with three lists}
View the array as an $a\times(bc)$ rectangle. A rectangle switch in this chart is exactly the exchange of the first label between two distinct observations whose remaining pairs differ. The list includes
$\binom a2\binom{bc}2$ sign pairs. Write $P_a$ for orthogonal projection onto $U_a$ and $P_{bc}$ for projection off the constants on the combined pair space. The identity
\[
 \sum_{i<j}(e_i-e_j)(e_i-e_j)^\top=aP_a
\]
follows by testing its quadratic form. Hence the sum of the move outer products for this list is $abc\,P_a\otimes P_{bc}$. It acts by $abc$ on $V_{ab},V_{ac},V_{abc}$ and by zero on $V_{bc}$.

Add the two lists for the other choices of label. With multiplicities retained the operator before weighting acts by $2abc$ on every pair space and $3abc$ on the triple space. The corresponding number of sign pairs is
\[
 s_+=\binom a2\binom{bc}2+
       \binom b2\binom{ac}2+
       \binom c2\binom{ab}2 .
\]
The walk drawing uniformly from this multiset has the preceding coefficients divided by $4s_+$. The form proof applies to this convention by retaining parallel edges, or by adding the individual weights of identical moves. The constants in the graph estimates depend on a fixed positive minimum weight.

\section{Remove the duplicates}
The support of a move contains two cells of each sign. Picking the two decreasing cells determines which coordinates differ. At least two must differ for the move to be nonzero. If exactly two differ, exchanging either one produces the same unordered pair of new cells. The switch is counted twice. If all three differ, each choice produces a distinct pair, since the partition of the differing coordinates into the exchanged singleton and its complement is determined by the four cells. There are no other coincidences, including after reversal.

For a pair of factors $a,b$ the duplicate list is an ordinary $a\times b$ switch in each fixed slice of the third factor. Its outer-product sum is $ab\,P_a\otimes P_b\otimes I_c$. This contributes $ab$ on $V_{ab}$ and $V_{abc}$ only. Removing one copy for each pair leaves
\[
 s=s_+-c\binom a2\binom b2-b\binom a2\binom c2
                 -a\binom b2\binom c2 .
\]
The coefficient on $V_{ab}$ becomes $ab(2c-1)/(4s)$, with cyclic versions for the other pair spaces. On $V_{abc}$ it is
\[
 \frac{3abc-ab-ac-bc}{4s}.
\]
This proves the coefficients stated in Chapter~\ref{old6}. The resulting heat equation still lives on the full constrained body. Orthogonality of these spaces for the interior operator need not make the reflecting faces into a Cartesian product.

\section{The binary check}
At $a=b=c=2$ each flattened list has six directions and each of the three duplicate families contains two. Thus $s_+=18$ and $s=12$. Removing duplicates gives coefficient $12/48=1/4$ on all four contrast dimensions. Keeping them gives $16/72=2/9$ on the pair directions and $24/72=1/3$ on the triple direction. Both matrices have trace one, as follows also because each move has squared length four and $sp=1/4$. Trace alone would fail to distinguish the two proposals.

If all two-way margins are fixed, only the triple interaction survives in the real kernel. At binary size a primitive generator has entries alternating between $1$ and $-1$ according to parity. The integer fiber is an interval in its coefficient because every entry has nonnegativity as its only inequality. The half-lazy walk using this generator has coefficient $1/4$ in that parameter. It uses a different move from any of the preceding four-cell switches. This distinguishes the two meanings of fixed margins even at the smallest nontrivial size.

\chapter{A corrector at the ends of a strip}\label{strip}
\section{Two length scales}
We prove the quantitative assertion of Chapter~\ref{thin}. Write $h=m+1$, $N=n+1$, $\eta=h/N$ and
\[
 \delta=N^{-1}+\eta^{3/2},\qquad 1\le m\le n^{3/5}.
\]
Here $N$ counts longitudinal positions. The state is $(a,j)$ with $0\le a<h$, $0\le j<N$. The third first-row entry $n+m-a-j$ lies between zero and $2n$ throughout this rectangle. The directions are $(1,0),(0,1),(1,-1)$ and their negatives, with $p=1/12$.

For a unit longitudinal displacement the transverse functional is
\[
 \frac ph\left[h+\sum_{a=0}^{m-1}
      \{(\phi_{a+1}-\phi_a)^2+(\phi_{a+1}-\phi_a-1)^2\}\right].
\]
Each difference is optimally $1/2$. Centering gives $b_a=(a-m/2)/2$ and speed $D=p(1+m/(2h))$. At fixed $m$ this proves the leading coefficient. For $m\to\infty$ with $m=o(n)$ the same minimum tends to $1/8$, and the form proof applies with $w=O(h)$. Extracting bounded or diverging subsequences gives the qualitative assertion for arbitrary $m=o(n)$. We now retain the width dependence through the spectral approximation.

\section{Energy and dual norm}
Use the uniform probability inner product and the positive operator $A=N^2(I-P)$. Define
\[
 \|v\|_+^2=\|v\|_2^2+\frac{pN}{h}
                       \sum_{\{z,w\}}|v_z-v_w|^2,\quad
 \|r\|_-=\sup_{\|v\|_+\le1}|\langle r,v\rangle|.
\]
In an orthonormal eigenbasis of $A$ the squared norms have respective weights $1+\lambda$ and $(1+\lambda)^{-1}$. We use $C_k$ for quantities bounded by a fixed polynomial in $1+k$. Only finitely many products of these bounds will be needed.

Set $f_0=1$, $f_k(x)=\sqrt2\cos(k\pi x)$ for $k>0$ and
\[
 x_{aj}=(j+1/2+b_a)/N,\quad
 u_k(a,j)=f_k(x_{aj}),\quad \nu_k=D\pi^2 k^2 .
\]
The coordinate may pass outside $[0,1]$. The even periodic extension is already built into $f_k$.

\section{Interior residual}
Extend the strip in $j$ temporarily. At a given label the two longitudinal increments in $Nx$ are $1,-1$. For each adjacent label the vertical and diagonal increments give a pair $1/2,-1/2$. Odd Taylor terms cancel and the extended operator applied to $u_k$ equals
\[
 -D_a f_k''(x_{aj})+O(C_k/N^2),\qquad
 D_a=p(1+\deg(a)/4),
\]
where $\deg(a)$ is the degree on the path of labels. The mean of $D_a$ is $D$ and $\sum_a|D_a-D|\le C$ since only the endpoints have a reduced degree.

Put $\bar v_j=h^{-1}\sum_a v_{aj}$ and $w_{aj}=v_{aj}-\bar v_j$. Telescoping vertically gives
\[
 \frac1N\sum_j\max_a |w_{aj}|^2
 \le\frac hN\sum_{a,j}|\Delta_a v_{aj}|^2
 \le C\eta^2\|v\|_+^2.
\]
Here each difference sum is over present edges. Since the squared mean of $\bar v_j$ is at most $\|v\|_2^2$, the root mean square of $\max_a|v_{aj}|$ is at most $C\|v\|_+$.

In pairing $(D_a-D) f_k''(x_{aj})$ with $v$, first replace the argument by $(j+1/2)/N$. This costs at most $C_k\eta\|v\|_+/h$ by the last estimate and $\sum_a|D_a-D|\le C$. The replaced expression pairs only with $w$ because the sum of coefficient differences is zero. Its bound is again $C_k\eta\|v\|_+/h$. Thus the interior dual error is $O(C_k/N)$.

\section{Cancellation at each end}
At the left end the part to subtract from the extended operator is
\[
 r_a=pN^2\{L_1(a)+\one_{\{a<m\}}L_{1/2}(a)\},
\quad
 L_d(a)=f_k(x_{a0})-f_k(x_{a0}-d/N).
\]
For $d=1$, pairing $a$ with $m-a$ interchanges the arguments after a sign change. Indeed $b_{m-a}=-b_a$. For $d=1/2$ pair $a$ with $m-1-a$ on the shorter index set. Then $b_{m-1-a}=-1/2-b_a$. Evenness gives cancellation in both sums, hence $\sum_a r_a=0$. At the other end reflect both axes. The coordinate becomes $1-x$ and the cosine gains only the common sign $(-1)^k$. Cancellation holds separately at that end.

The derivative vanishes at zero, and both arguments at the left end have magnitude at most $Ch/N$. Thus $|r_a|\le C_k h$. To exploit mean zero we need a trace estimate on $w$. Compare $w_{a0}$ to $w_{aj}$ for $0\le j<h$ by telescoping horizontally, square and average over $a,j$. This yields
\[
 \frac1h\sum_a|w_{a0}|^2\le
 \frac2h\sum_{j<h}\max_a|w_{aj}|^2+
 2\sum_{a,i}|\Delta_j w_{ai}|^2
 \le C\eta\|v\|_+^2.
\]
Centering in the label variable is an orthogonal projection and does not increase horizontal difference energy. The same proof works from the right. Pairing with $r$ at one end now costs at most $C_k(h/N)\sqrt\eta\|v\|_+$. Combining all terms proves
\[
 \|(A-\nu_k)u_k\|_-\le C_k\delta .
\]

\chapter{Resolving the slow strip modes}\label{stripmodes}
\section{Point evaluation in the energy norm}
Let $B$ denote $N^2$ times the unweighted Laplacian using only the two axis directions. Then $A\ge pB$ as forms. The products of midpoint cosines, normalized for probability measure, have modulus at most two. By Chapter~\ref{old22} the eigenvalues of $B$ are
\[
 4N^2\{\sin^2(i\pi/(2h))+\sin^2(l\pi/(2N))\}
 \ge 4(i^2/\eta^2+l^2)
\]
for $0\le i<h$, $0\le l<N$. In the expansion of $v$ apply weighted Cauchy--Schwarz at a point with weights $1+p\lambda_B$. The inverse weights for $i=0$ have bounded sum. For each $i>0$, comparison with the integral of $((i/\eta)^2+x^2)^{-1}$ bounds the sum over $l$ by $C\eta/i$. Therefore
\[
 \|v\|_\infty\le C(1+\eta\log h)^{1/2}\|v\|_+\le C'\|v\|_+ .
\]
The last constant is uniform in our width range.

For $k,l<N$, expand the product $f_k f_l$ around the unshifted midpoint. The linear term vanishes after averaging since $\sum b_a=0$. Ordinary midpoint cosine orthogonality then gives
\[
 \langle u_k,u_l\rangle=\one_{\{k=l\}}+O(C_{k+l}\eta^2).
\]

\section{Locating a mode}
Set $K=\lceil\log N\rceil$. For $0\le k\le K$ let $Q_k$ project onto the spectrum in $[\nu_k-1/10,\nu_k+1/10]$. These intervals are disjoint since $D\ge1/12$. Outside each interval
\[
 (1+\lambda)/|\lambda-\nu_k|\le 1+10(1+\nu_k).
\]
Using the two spectral weights from the preceding chapter and the dual residual proves
\[
 \|(I-Q_k)u_k\|_+\le C_k\delta .
\]
In particular every projected vector is nonzero eventually. All estimates are simultaneous up to $K$ since $\eta=O(N^{-2/5})$ and any fixed power of $\log N$ is absorbed by this decay.

\section{Excluding additional directions}
Put $R=pK^2/2$. Suppose a unit vector in the spectral subspace below or at $R$ is orthogonal to all $Q_ku_k$ with $k\le K$. Its energy is at most $R$. The squared sum of its coefficients in the product cosine basis outside $i=0,l\le K$ is at most $R/(4pK^2)=1/8$, because $\eta^{-1}>K$ for large $N$. Inside this list each coefficient is at most $C_l(\eta+\delta)$ in magnitude. Indeed the unshifted cosine differs from $u_l$ by $O(C_l\eta)$ and the projection error was just bounded. The squared sum inside is $o(1)$, contradicting unit norm.

A low eigenvector outside the intervals would satisfy the assumed orthogonality. A cluster lying entirely below $R$ of dimension at least two would contain such a vector as well. For $J=\lfloor K/10\rfloor$ the intervals up to $J$ lie entirely below $R$ eventually because $D\le1/8$. Each thus contains one simple eigenvalue $\lambda_k$. Any other eigenvalue is at least $cJ^2$ by the exclusion outside the intervals and the ordering of their centers.

Normalize $Q_ku_k$ to $\phi_k$. Its original norm is $1+O(C_k\delta)$ by the midpoint calculation. Point evaluation controls the uniform error. Testing the residual against $\phi_k$, whose energy norm is $\sqrt{1+\lambda_k}$, and dividing by $\langle u_k,\phi_k\rangle$ gives
\[
 \|\phi_k-u_k\|_\infty+|\lambda_k-\nu_k|\le C_k\delta
 \qquad(0\le k\le J).
\]

\section{Recovering the discrete kernel}
Let $t=s/N^2$ for an integer $s$ with $t$ in a fixed compact subinterval of $(0,\infty)$. At any state the squared sum of all normalized eigenfunctions is $hN$. Since the step eigenvalues are nonnegative, the remaining kernel after modes $0,\ldots,J$ is bounded by $hN e^{-ctJ^2}=o(N^{-2})$ by Cauchy--Schwarz.

For the retained modes the logarithm of the discrete multiplier differs from $-t\lambda_k$ by $O(t\lambda_k^2/N^2)$. The replacement of eigenvalues and eigenfunctions thus costs at most $C_k e^{-c'k^2}(\delta+N^{-2})$ per term, with $c'>0$ depending on the time interval. These bounds are summable. Adding the continuum tail gives uniformly
\begin{align*}
 hNP^s(z,w)-1&=F_t(x_z,x_w)+O(\delta),\\
 F_t(x,y)&=2\sum_{k\ge1}e^{-\nu_k t}\cos(k\pi x)\cos(k\pi y).
\end{align*}

\chapter{A quantitative threshold on the strip}\label{stripend}
\section{Integrating a shifted grid}
The function $g(y)=|F_t(x,y)|$ is uniformly bounded and Lipschitz because the differentiated Fourier series is absolutely summable on the chosen time interval. Within label $a$ the midpoint grid covers $[d,1+d]$ with $d=b_a/N$. Its average differs from the integral there by $O(N^{-1})$. For either sign of $d$,
\[
 \int_d^{1+d}g-\int_0^1g
 =d(g(1)-g(0))+O(d^2).
\]
This follows by integrating the two endpoint differences and using Lipschitz continuity. The linear term cancels on averaging over $a$. The remainder is $O(\eta^2)$, smaller than the required error. Differentiability of the absolute value at its zeros is unnecessary.

Even periodicity folds any shifted starting coordinate into $[0,1]$. The circle argument of Chapter~\ref{old22} bounds the resulting distance above by the endpoint distance. Conversely, choose $j=0$ and a label nearest $m/2$ to obtain $|x_z|\le1/N$. Lipschitz continuity in the first argument gives a matching lower bound. The worst distance is consequently $d_*(Dt)+O(\delta)$, where
\[
 d_*(u)=\int_0^1|G(q,y)|\dd y,\qquad
 G(q,y)=\sum_{k\ge1}q^{k^2}\cos(k\pi y),\quad q=e^{-\pi^2u}.
\]

\section{A transverse crossing at one quarter}
Strict monotonicity gives inverse continuity. To preserve an error of order $\delta$ we need a positive lower bound on the absolute derivative near the crossing. Put $S(q)=\sum_{k\ge2}q^{k^2}$. For $0<q\le0.45$ the ratio of successive terms from the third term onward, even after differentiation, is bounded by $(4/3)^2(0.45)^7<0.01$. Hence
\[
 S\le q^4+q^9/0.99,\qquad S'\le4q^3+9q^8/0.99 .
\]
At $q=0.35$ the upper bound $2q/\pi+S$ is below $0.239$. At $q=0.45$ a direct subtraction of $S$ would be inconclusive. Test against $\operatorname{sgn}(\cos\pi y)$ instead. Reflection about $1/2$ cancels all even modes, yielding
\[
 \int_0^1|G|\dd y\ge 2q/\pi-q^9/0.99>0.285 .
\]

For each $q$ in this interval the zero set of $G$ is null by analyticity and its nonzero first coefficient. Differentiation under the integral is justified by a summable majorant. Write $I(q)=\int|G|$. Since
\[
 q\int\operatorname{sgn}(G)\cos(\pi y)\dd y\ge I(q)-S(q),
\]
the bound $I(q)\ge 2q/\pi-S(q)$ gives
\[
 I'(q)\ge2/\pi-2S(q)/q-S'(q)>2/\pi-0.192-0.39>0 .
\]
The change to time multiplies the magnitude of this derivative by $\pi^2 D q$, bounded below uniformly. The inverse is thus uniformly Lipschitz near the target.

\section{Rounding the time}
The unit-speed interval crosses at $H$. Choose the compact time interval used above large enough to contain a common neighborhood of $H/D$ for all allowed $D$. For a sufficiently large constant $C$ the distance is above the threshold at $H/D-C\delta$ and below at $H/D+C\delta$, rounding outward to steps of size $N^{-2}$. Monotonicity gives
\[
 T/N^2=H/D+O(\delta+N^{-2}).
\]
Now $N^2/n^2=1+O(n^{-1})$ and $1/D=8(1+1/(3m+2))$. This proves the uniform remainder in Chapter~\ref{thin}. For $m=o(n^{3/5})$ the product $m\delta$ tends to zero since it is bounded by a constant times $m/n+m^{5/2}/n^{3/2}$. When $m\to\infty$ this yields the stated second term. At $m=\lfloor\sqrt n\rfloor$ the scaled error is $O(n^{-3/4})$ and integer rounding of the width affects the time by $O(n)$. At order $n^{3/5}$ the bound still holds but need no longer separate the correction.

\chapter{Thin rows and columns}\label{transport}
\section{The limiting face}
Use $r,s$ for the numbers of rows and columns of order $L$. The other margins are $o(L)$, either fixed or tending to infinity. Let $M,N$ count all diverging rows and columns, respectively. Thus $M\ge r$ and $N\ge s$. Let $R,S$ count all rows and columns, and write $p=1/[R(R-1)S(S-1)]$. The symbol $N$ in this chapter counts columns only.

The total mass outside the $r\times s$ block is $o(L)$, so all limits lie in the transportation polytope of the limiting margins on this block. For the converse fix any feasible completion outside the block from a table of the given size. Subtract the entries there from the prescribed margins. The remaining margins have the same scaled limits. Given a strictly positive target, round the first $(r-1)(s-1)$ entries of its multiple by $L$, then fill the last row and column by subtraction. Each entry differs from the scaled target by $o(L)$ and is eventually nonnegative. A strictly positive target exists by multiplying row and column margins and dividing by the total. Interpolation supplies all boundary points. A finite net yields Hausdorff convergence.

The tangent space $V$ consists of matrices supported in that block with zero row and column sums. Each cell maximum is the smaller of its two margins by Chapter~\ref{old19}. Thus $H$ consists of cells touching at least one bounded margin. Its joint projection $Y$ is eventually all configurations on $H$ obeying the bounded margins. Indeed each removes at most a fixed amount from any diverging margin. The residual margins are nonnegative for large $L$ with equal totals. The label matching construction fills the free block. This proves both inclusion and attainment without treating the separate cells as independent.

\section{Why unequal margins still give a scalar}
For $A\in V$ apply Theorem A in the Frobenius inner product, with optimization variables $(\lambda,f)$. The quadratic minimum is invariant under permutations of the $r$ surviving rows and $s$ surviving columns separately. In fact the edge test only refers to $Y$, and the permutations preserve that set and the proposal list up to orientation. They need not preserve the limiting margins themselves.

Choose the minimizer linearly in $A$ by solving the least squares problem on the orthogonal complement of its nullspace. More explicitly write $\lambda=A+v$ with $v\in V^\perp$, and take the minimum-norm preimage of the projected negative data under the fixed linear map in $(v,f)$. For a permutation $g$ replace this solution map $S$ by $g^{-1}S(gA)$ and average over $g$. Convexity and invariance give an equivariant linear minimizer.

Average over the surviving row permutations. The average of the input is zero by the column sums of $A$. The average of the matrix output is therefore zero as well. Outside these rows the output is unchanged by the averaging, hence zero. The sum on the surviving rows vanishes in each column. The column argument similarly gives support on the block and zero row sums. Thus $\lambda\in V$ and the constraint forces $\lambda=A$. The argument averages maps acting on transformed inputs, which is essential when $A$ itself has no symmetry.

To see scalarity, extend the quadratic form to all block matrices by orthogonal projection onto $V$. Its bilinear coefficients depend only on equality of the two row indices and equality of the two column indices. For $A\in V$ the sums of ordered products over the four classes, beginning with identical cells, are
\[
 \|A\|_F^2,\quad -\|A\|_F^2,\quad -\|A\|_F^2,\quad \|A\|_F^2.
\]
The zero sums give the middle two identities, and the total is zero. The form thus equals $D\|A\|_F^2$ for one scalar $D$. In upper-left coordinates the matrix is
\[
 D(I_{r-1}-\one\one^\top/r)\otimes
   (I_{s-1}-\one\one^\top/s),
\]
since projection of a zero-extended test removes row and column means. For $r=s=2$ the single cell coefficient is $D/4$.

\section{Free rectangles}
Extend a unit test $A$ by zero to the free block. A vector $v$ of length $l$ satisfies
\[
 \sum_{i<j}(v_i-v_j)^2=l\sum_i v_i^2-(\sum_i v_i)^2 .
\]
Apply this once to row differences and once to columns. The sum of squared pairings with all free rectangle representatives is $MN$. These types are loops at every label. When all margins diverge we have $D=pMN$. This includes a collection of widths that diverge arbitrarily slowly. With no extra rows or columns the expression becomes $1/((r-1)(s-1))$.

\chapter{A unit margin on each side}\label{unit}
\section{The uncorrected sum}
Add one bounded row and one bounded column, each of sum one. Write $K=MN$ in this calculation and $Z=K+1$. The central label $*$ has a unit in the intersection. Each remaining label $(i,j)$ has the bounded column's unit in free row $i$ and the bounded row's unit in free column $j$.

For each directed move $m$ possible at a label put $d_m=\langle A,m\rangle$. We count one orientation per edge, dividing the sum of squared pairings by $Z$. The free contributions give $K$. A rectangle using only the bounded row changes its unit from one free column to another. For a fixed free row the pairing is the difference of the corresponding entries of $A$. For each unordered column pair there are $M$ choices for the location of the bounded column's unit. Summing the squared differences gives $MN/Z$. Transposition gives $MN/Z$ for rectangles using only the bounded column. Finally each rectangle involving both bounded indices links $*$ to $(i,j)$ with squared pairing $A_{ij}^2$. Together these give $1/Z$. Before minimization the coefficient divided by $p$ is therefore
\[
 K+(2K+1)/Z .
\]

\section{The graph equation}
Let $Gf(y)=\sum_m(f(y)-f(y+m_H))$ over all allowed oriented moves. Let $q(y)=\sum_m d_m$ over the same moves. Free pairs cancel and rectangles using just one bounded margin sum to zero by the row and column conditions on $A$. A move from $(i,j)$ to $*$ increases the free cell $(i,j)$. Thus $q(i,j)=A_{ij}$ and $q(*)=0$. Its squared norm for counting measure is one.

Changing the free row index to a specified different index is possible in $N$ ways, and changing the column index in $M$ ways. There is one link to $*$. Since the sums along each index of $q$ vanish,
\[
 (Gq)(i,j)=NMq(i,j)+MNq(i,j)+q(i,j).
\]
At the center the same eigenvalue equation holds since the sum of all entries is zero. Expanding the squares over one orientation per edge gives correction
\[
 Z^{-1}\{f^\top Gf-2q^\top f\}.
\]
The normal equation is $Gf=q$, solved by $f=q/(2K+1)$. The minimized speed becomes
\[
 D=p\left(K+\frac{2K+1}{K+1}
           -\frac1{(K+1)(2K+1)}\right)
   =p\frac{K(2K+5)}{2K+1}.
\]
The subtraction is strictly positive. Treating the labels as independently resampled at each step would miss this correction.

\section{Ratios on a common body}
For the equal-margin square put $M=N=k$. Then $p=1/(k^2(k+1)^2)$ and the preceding expression is $D_1$ of Chapter~\ref{birkapp}. Before augmentation $D_0=1/(k-1)^2$. Since multiplying a generator by a scalar divides all its threshold times by that scalar, the ratio is $D_0/D_1$. At $k=3$ this gives $4\cdot19/23=76/23$.

For the triangular first row the unaugmented block has $D_0=1/2$ in the full table metric. Adding the two unit margins gives $K=6$, $p=1/72$ and $D=17/156$. The ratio is $78/17$. Add in addition one row and column of sum $\lfloor\sqrt L\rfloor$. The free dimensions become $3,4$ with $p=1/240$, so $K=12$ and $D=29/500$. This gives $250/29$. The common body need not be identified with a unit-side triangle for these ratios. The factors apply at every fixed accuracy and also to the relaxation times.

\section{Comparing the two orders of limits}
In the example with $k$ extra margins of size $\lfloor\sqrt L\rfloor$ on each side, all margins diverge when $k$ is fixed. The coefficient is $1/(2k-1)^2$. Thus the limit of $T/(kL^2)$ at fixed $k$ equals $(2k-1)^2\tau_k^*(\eps)/k$. The square heat estimate proved below gives the subsequent limit two. The final chapter of Part II proves the finite-size obstruction on the diagonal $L=k$. Both arguments retain the full proposal denominator.

\chapter{The square case and its clocks}
To prove the growing-dimension comparisons of Chapter~\ref{diag}, we now isolate the square heat-flow estimate from \cite{birk}. We give its supporting results in the notation of that paper. All limits in the continuous estimates below concern $k\to\infty$. In the lattice comparison we first hold $k$ fixed. The direct weak-equation proof checks the factor $(k-1)^2$ in the square specialization of Theorem B.

The object in these chapters is the Birkhoff polytope
\[
 \B=\{x\in\R^{k\times k}:x\one=x^\top\one=\one,\ x\ge0\},
 \qquad k\ge2.
\]
The measure $\mu$ is relative volume divided by total relative volume. We write $I$ for the identity matrix, $\J$ for the matrix of ones and $U=\J/k$ for the barycenter.

\section{The scale of the answer}

Let $X$ have generator $\Delta$ in the affine hull, with normal reflection. A free coordinate in an orthonormal frame has variance $2t$ at time $t$. The space of admissible increments has dimension
\[
 d=(k-1)^2.
\]

\section{Distance to equilibrium}

Let $P_t$ be the transition semigroup of $X$. For probability measures $\nu,\gamma$ we use
\[
 \|\nu-\gamma\|_{\tv}=\sup_A|\nu(A)-\gamma(A)|.
\]
For densities with respect to the same measure this equals half the integral of the absolute difference. Define
\[
 F_k(x,t)=\|P_t(x,\cdot)-\mu\|_{\tv},\qquad
 D_k(t)=\sup_{x\in\B} F_k(x,t).
\]
At time zero both distances equal one. The mixing times are
\begin{align*}
 \tau_k(x,\alpha)&=\inf\{t:F_k(x,t)\le\alpha\},\\
 \tau_k^*(\alpha)&=\inf\{t:D_k(t)\le\alpha\}.
\end{align*}
The notation $\tau_k^I$ refers to $x=I$. Symmetry gives this same mixing time at any permutation matrix. All these quantities concern a specified initial point or a supremum over points. There is no averaging over the starting table.

\section{The affine hull}

The Frobenius inner product is
\[
 \langle x,y\rangle=\sum_{i,j}x_{ij}y_{ij}.
\]
We use $|x|$ for its norm. The tangent space is
\[
 V=\{v:v\one=v^\top\one=0\}.
\]
The upper left $(k-1)\times(k-1)$ block is a complete set of linear coordinates on $V$. The remaining row and column are determined by the equations. These coordinates are convenient for counting integral points. The Euclidean metric on that block alone would give a different diffusion.

With $P=I-\J/k$, the orthogonal projection onto $V$ is $\Pi v=PvP$. Its entrywise action is
\[
 (\Pi v)_{ij}=v_{ij}-v_{i\cdot}-v_{\cdot j}+v_{\cdot\cdot},
\]
where dots denote averages. The correction to one entry depends on noise in every cell. The same projection will appear in the boundary force.

\section{Three clocks}

We also use the dilated table
\[
 Y(v)=kX(v/k^2).
\]
Its margins are $k$, its typical equilibrium entry has size one, and its generator is again $\Delta$. Write $\widehat\mu$ for its invariant law and $\widehat P_v$ for its semigroup. A dimensionless time $s$ is defined by $v=ks$.

\section{The square heat estimate}

\begin{theorem}[Location of mixing]\label{th:square}
For each fixed $0<\alpha<1$,
\[
 \lim_{k\to\infty} k\tau_k^I(\alpha)
 =\lim_{k\to\infty} k\tau_k^*(\alpha)=\frac12 .
\]
More precisely, for fixed $c>0$ with $c\ne1/2$,
\[
 \lim_{k\to\infty} F_k(I,c/k)
 =\lim_{k\to\infty} D_k(c/k)
 =\begin{cases}1&c<1/2,\\0&c>1/2.\end{cases}
\]
\end{theorem}
\citeproof{ch:finish}

\begin{corollary}\label{co:ratio}
For $0<a<b<1$ the ratio of the times to reach $a$ and $b$ tends to one, both from $I$ and in the worst case. At any fixed level the ratio of the worst time to the time from $I$ also tends to one.
\end{corollary}
\citeproof{ch:finish}

For $0<a<1/2$ define
\[
 w_k^*(a)=\tau_k^*(a)-\tau_k^*(1-a).
\]
Use the same convention for $w_k^I(a)$. A general window inequality due to Salez \cite{salez} yields the following estimate.

\begin{corollary}\label{co:window}
For every fixed $0<a<1/2$,
\[
 \max\{w_k^*(a),w_k^I(a)\}
 =O_a\left(\frac{\sqrt{\log k}}{k^{3/2}}\right).
\]
\end{corollary}
\citeproof{ch:finish}

\begin{proposition}\label{prop:vanish}
For each $\eta>0$,
\[
 \sup_{x\in\B}\PP_x\left\{
 \max_{ij}X_{ij}(1/(2k))>\eta\right\}\longrightarrow0.
\]
\end{proposition}
\citeproof{ch:compare}

\chapter{How the largest entries disappear}\label{squareest}
\section{Forces at a face}

This chapter describes the estimates responsible for the location of mixing. They are stated for the process $Y$ with margins $k$. Let $A$ have independent Brownian entries of variance rate two, and let $B=\Pi A$. The equations of reflection have the form
\begin{align*}
 Y_{ij}(v)={}&Y_{ij}(0)+B_{ij}(v)+L_{ij}(v)\\
 &-R_i(v)-C_j(v)+G(v).
\end{align*}
Here $L_{ij}$ is nondecreasing and increases only at zeros of $Y_{ij}$. The last three terms use the row, column and overall averages of $L$. The normalization of the local pushes is specified in Chapter~\ref{ch:brown}.

Suppose a cell stays large during a time interval. Its own cumulative push has zero increment. Pushes in its row and column pull it down. The overall average offsets part of that pull. A bound on the latter term by itself would say little about the two negative terms.

\section{Two reflection estimates}

For a function of the microscopic time $v$, let $\Delta_I$ denote its increment between $ku$ and $kt$ when $I=[u,t]$. The following propositions hold with probability tending to one uniformly over the initial table. In each statement the minimum interval length $\lambda>0$ and the tolerance $\eta>0$ are fixed. All indicated intervals lie in $[0,3]$.

\begin{proposition}[Reflection in one row and column]\label{prop:A}
Fix $0\le x<1$. Simultaneously for all cells and all intervals of length at least $\lambda$, if
\[
 Y_{ij}(ks)\ge kx\qquad(s\in I),
\]
then
\[
 \frac{\min(\Delta_I R_i,\Delta_I C_j)}{k|I|}
 \ge \frac1{1-x}-\eta .
\]
\end{proposition}
\citeproof{ch:row}

For example, an entry occupying half its row throughout the interval forces the mean push in that row to grow at rate at least $2-\eta$. The singularity as $x$ approaches one expresses the shortage of space available to the other entries. The assertion uses fixed $x$.

For the second estimate define
\[
 M(s)=\max_{ij}Y_{ij}(ks)/k,\qquad
 Q(s)=k^{-3}\sum_{ij}Y_{ij}(ks)^2 .
\]
The quantity $Q$ is the average of the normalized cell size seen by a unit of mass sampled from the table. Thus $0\le Q\le M\le1$.

\begin{proposition}[Reflection averaged over the table]\label{prop:B}
Fix $0\le b<m$. Simultaneously for all intervals of length at least $\lambda$, if $Q\ge b$ and $M\le m$ throughout $I$, then
\[
 \frac{\Delta_I G}{k|I|}\ge \frac1{1-b/m}-\eta .
\]
\end{proposition}
\citeproof{ch:global}

\section{The comparison curves}

An entry can become the largest entry at a random time. The argument uses an estimate holding on all intervals simultaneously so it can follow the entry selected at the end of an interval. The natural quantity to follow is
\[
 H=M+Q/2.
\]
An energy identity removes the common reflection term from the increments of a positive cell plus $Q/2$. This suggests comparing $H$ and $Q$ together.

\begin{proposition}[Simultaneous comparison]\label{prop:curve}
For fixed $\delta>0$ put $z(s)=1+\delta-\sqrt{2s}$. With probability tending to one, uniformly in the initial point,
\[
 H(s)< z(s)+z(s)^2/2,\qquad Q(s)< z(s)^2
\]
for every $0\le s\le1/2$.
\end{proposition}
\citeproof{ch:compare}

\section{From cell sizes to total variation}

The disappearance of entries of order $k$ in $Y$ leaves open a wide range of possible cell sizes. For example, a row spread equally over $\sqrt k$ cells would still have entries of order $\sqrt k$. At equilibrium the largest entry in the entire table is at most of logarithmic order with high probability.

The next proposition bridges this gap. For a family of random variables indexed by the starting table, $Z_k=\Op(a_k)$ means that for each $\eta>0$ a constant $C$ can be chosen so that
\[
 \limsup_{k\to\infty}\sup_x\PP_x\{|Z_k|>Ca_k\}<\eta .
\]
The corresponding $\op$ notation denotes uniform convergence in probability after division by $a_k$.

\begin{proposition}\label{prop:small}
For each fixed $0<\epsilon<1$ there exists $C_\epsilon<\infty$ such that, with $Y(0)=kx$,
\[
 \sup_{x\in\B}\PP_{kx}\left\{
 \sup_{(1/2+\epsilon)k\le v\le 2k}
 \max_{ij}Y_{ij}(v)> C_\epsilon\log k
 \right\}\longrightarrow0 .
\]
\end{proposition}
\citeproof{ch:small}

An interval estimate which allows a small multiple of the total push as an error will be useful here. It permits short intervals with an exceptionally large amount of reflection. The total push is then absorbed into a multiple of the energy.

Once the maximum is small, the proof compares a smoothed law to equilibrium. Write $D(\nu\Vert\gamma)$ for relative entropy, with value $+\infty$ when absolute continuity fails. Let $W_2$ denote the quadratic Wasserstein distance computed with the Frobenius metric. The following comparison does not involve time.

\begin{proposition}\label{prop:transport}
Put $L=(\log k)^2$. Let $\nu_1,\nu_2$ be supported on the part of $k\B$ where each entry is at most $L$. If both satisfy
\[
 D(\nu_i\Vert\widehat\mu)\le Ck\log k,
\]
then
\[
 W_2^2(\nu_1,\nu_2)=O_C(k^{3/2}\log^{9/2} k).
\]
\end{proposition}
\citeproof{ch:transport}

The ambient matrix has $k^2$ coordinates, and the right hand side is $o(k^2)$. This improvement over a cost of order $k^2$ is what permits mixing in an arbitrarily small fixed fraction of the time scale $k$.

\chapter{Integer contingency tables}
\section{The unit rectangle walk}

Let $\XX_{k,n}=n\B\cap\Z^{k\times k}$ and $\pi_{k,n}$ be uniform on this finite set. Independently at each step, hold with probability $1/2$. Otherwise choose an unordered pair of rows and an unordered pair of columns uniformly and choose a sign with equal probabilities. Add the resulting signed rectangle
\[
 (e_i-e_j)(e_l-e_m)^\top,\quad i<j,\quad l<m.
\]
A proposal producing a negative entry is rejected and counts as a step. In this chapter $e_i$ denotes a coordinate vector. The transition matrix is denoted by $K_n$, suppressing $k$.

\section{Earlier work on tables}

The fixed-size table problem is classical. Diaconis and Sturmfels \cite[Section 2.3, pp.~373--374]{ds} report a result of Diaconis and Saloff-Coste for a rectangle walk on the scale of the squared graph diameter. For the complete equal-margin tables here this diameter is between $n\sqrt{2k}/2$ and $kn$, as shown in Chapter~\ref{ch:paths}. In the equal-margin setting the total count $N=kn$ and the margin $n$ differ by a fixed factor when $k$ is fixed. An order estimate in $N$ with constants depending on the shape does not determine their dependence on $k$.

The distribution on tables matters as well. Conditioning independent Poisson counts on margins can give weights proportional to $\prod_{ij}(x_{ij}!)^{-1}$. Our measure counts each table once. The issue already arises at $k=n=2$, where the three possible tables have equal mass here and relative factorial weights $1:4:1$.

A rectangle heat bath redraws the chosen subtable from the entire feasible segment. Its jump can be comparable to $n$. The present walk performs a unit change even when the available segment is long. The limiting differential operator below records this choice.

OpenAI \cite[Theorem 1.1]{openai} gives an exact uniform sampler for arbitrary prescribed margins. Its expected bit complexity is polynomial in both dimensions and the binary length of the margins. For $\XX_{k,n}$ this gives a polynomial in $k$ and $\log(n+1)$. Here the transition rule is fixed in advance. We count the attempted unit moves needed to reach a given total variation threshold and determine the leading constant in the iterated limit.

\section{A uniform profile limit}

For $a\in\XX_{k,n}$ set
\[
 D_n(a,m)=\|K_n^m(a,\cdot)-\pi_{k,n}\|_{\tv}.
\]
The continuous and discrete stationary measures are mutually singular. The two quantities in the next comparison are real-valued distance profiles, each computed with its own stationary measure.

\begin{theorem}\label{th:profile}
For each fixed $k\ge2$,
\[
 \lim_{n\to\infty}\sup_{\substack{a\in\XX_{k,n}\\t\ge0}}
 \left|D_n(a,\lfloor n^2t\rfloor)-F_k(a/n,t/d)\right|=0 .
\]
Let $T_n(a,\alpha)$ be the first step with distance at most $\alpha$. For each fixed $0<\alpha<1$,
\[
 \max_a\left|T_n(a,\alpha)/n^2-d\tau_k(a/n,\alpha)\right|
 \longrightarrow0.
\]
\end{theorem}
\citeproof{ch:profile}

In particular, the same clock applies at $nI$ and at an interior point. At the vertex only a small fraction of proposals are legal. An argument based solely on the interior covariance would leave the behavior at these initial points undetermined.

\section{The iterated limit}

Write $T_{k,n}^*(\alpha)=\max_a T_n(a,\alpha)$ and $T_{k,n}^I(\alpha)=T_n(nI,\alpha)$.

\begin{theorem}\label{th:discrete}
For $\sigma\in\{I,*\}$ and every fixed $0<\alpha<1$,
\[
 \lim_{k\to\infty}\lim_{n\to\infty}
 \frac{T_{k,n}^{\sigma}(\alpha)}{kn^2}=\frac12 .
\]
For fixed $c>0$ the corresponding TV distances at $\lfloor ckn^2\rfloor$ steps have iterated limit one if $c<1/2$ and zero if $c>1/2$.
\end{theorem}
\citeproof{ch:profile}

In terms of the total count $N=kn$, the natural denominator is $N^2/k$. The result gives a leading constant for this normalization. Even a relative error uniform over all $k$ sufficiently large would require information on how large $n$ must be as a function of $k$.

\section{When both parameters grow}

An initially concentrated table loses diagonal mass only through legal proposals. In low density this restriction is severe. A first-moment calculation suffices to separate the two limits.

\begin{proposition}\label{prop:obstruction}
Let $n=k$ and start at $kI$. For $0<\delta<1$, at
\[
 m=\lfloor(1-\delta)k^3\log k\rfloor
\]
the distance to $\pi_{k,k}$ tends to one. In particular, the ratio in Theorem~\ref{th:discrete} diverges along this diagonal for both choices of $\sigma$.
\end{proposition}
\citeproof{ch:profile}

The obstruction persists even if attention is restricted to the single statistic $\tr X$. It concerns the number of attempted steps. A clock that counts only changes of state would require a separate analysis.

\section{A one-dimensional check}

At $k=2$ a point of $\B$ has the form
\[
 x(u)=\begin{pmatrix}u&1-u\\1-u&u\end{pmatrix},
 \qquad 0\le u\le1.
\]
The induced segment has length two. In parameter $u$ the generator is $\frac14\partial_u^2$ with reflecting endpoints. The corresponding integer chain has $n+1$ points and moves one step each way with probability $1/4$ when both neighbors are present.

\begin{proposition}\label{prop:segment}
The continuous density relative to uniform measure on the parameter interval is
\[
 1+2\sum_{j\ge1} e^{-j^2\pi^2t/4}
 \cos(j\pi u)\cos(j\pi w).
\]
For this continuous kernel each endpoint maximizes TV at every positive time. The eigenvalues of the finite chain are
\[
 \cos^2\!\left(\frac{j\pi}{2(n+1)}\right),
 \qquad j=0,\ldots,n.
\]
\end{proposition}
\citeproof{ch:profile}
\chapter{Reflected motion in matrix coordinates}\label{ch:brown}
\section{Construction and the boundary}

All Euclidean operations on an affine subspace below use its induced metric. We translate the affine hull to $V$ when applying results on Euclidean domains. We first give the common construction on $K=a\B$ with $a>0$. Write $\pi$ for normalized volume on $K$ in this chapter.

The closed symmetric form is
\[
 \E(f,g)=\int_K\langle\nabla f,\nabla g\rangle\dd\pi,
 \qquad f,g\in H^1(K).
\]
Sobolev spaces are taken on the relative interior. The form includes constants, and the semigroup is conservative. Its generator is the weak Neumann Laplacian. The use of $H^1$ allows tests with arbitrary boundary trace. This convention will also identify the limiting form of the rectangle walk.

\begin{lemma}\label{lem:reflection}
For each starting point of $K$ the Neumann process has a continuous version driven by a matrix $A$ of independent Brownian motions of variance rate two. With $B=\Pi A$ it has the representation
\[
 Z(v)=Z(0)+B(v)+\Pi L(v).
\]
Each component of $L$ is continuous, nondecreasing, initially zero, and its Stieltjes measure is supported on the zero set of the corresponding component of $Z$. The path $Z$ can be chosen as a nonanticipating function of the initial point and driving noise.
\end{lemma}

\begin{proof}
We describe a measurable construction of the convex Skorokhod map used in \cite{tanaka}. This will allow us to restart the process at random positions using new driving increments in Chapter~\ref{ch:copy}. Work on a fixed finite time interval. Let $w$ be a continuous input in the affine hull with $w(0)\in K$, including the initial position. We seek $Z=w+D$, with $D(0)=0$ of bounded variation and its variation directed inward.

On a uniform partition set $Z_0=w(0)$ and project $Z_{j-1}+\Delta w_j$ onto $K$ by nearest-point projection to obtain $Z_j$. Write $D_j=Z_j-w_j$. The correction $\Delta D_j$ satisfies
\[
 \langle y-Z_j,\Delta D_j\rangle\ge0\qquad(y\in K).
\]
If $o$ is the center of a relative ball of radius $r>0$ in $K$, choosing its point opposite to $\Delta D_j$ gives
\[
 r|\Delta D_j|\le\langle o-Z_j,\Delta D_j\rangle.
\]
On a grid interval $[s,t]$ let $\omega$ be the oscillation of $w$ and $V_{s,t}$ the sum of the lengths of its projection corrections. Substitute $Z_j=Z_s+(w_j-w_s)+(D_j-D_s)$ and sum. Telescoping the squares of $D_j-D_s$ gives
\[
 (r-\omega)V_{s,t}
 \le \operatorname{diam}(K)|D_t-D_s|-\tfrac12|D_t-D_s|^2
 \le \tfrac12\operatorname{diam}(K)^2 .
\]
A bounded number of grid intervals with $\omega\le r/2$ covers the time horizon for every sufficiently fine partition by uniform continuity. Hence the total variation is uniformly bounded. Repeating the calculation with test point $Z_s$ gives
\[
 |D_t-D_s|^2\le 2\omega V_{s,t}.
\]
Thus the linear interpolations are relatively compact in the uniform topology as the mesh tends to zero. Each limit stays in $K$ after addition of the input and the limiting correction has bounded variation.

For any $y\in K$ the discrete projection inequalities pass to
$\int_s^t\langle y-Z,\dd D\rangle\ge0$ on every interval by uniform convergence and the variation bound. A countable dense family of test points suffices to identify the inward normal direction almost everywhere for the variation measure. In particular the correction is constant in the interior. For two solutions with the same input, the difference is of bounded variation and the normal inequalities make its squared norm nonincreasing. This proves uniqueness and hence convergence of the whole sequence.

The approximations stopped at the preceding grid point have the same limit, since the maximal single-step change tends to zero. At each time they are Borel functions of the initial point and the input up to that time. The limiting continuous path is therefore jointly measurable and nonanticipating. Uniqueness makes these constructions consistent on successive time intervals. Take $w=Z(0)+\Pi A$, whose noise has covariance rate twice the identity on $V$.

For clarity, a normal at $z$ is taken inward when its scalar product with $w-z$ is nonnegative for all $w\in K$. At a boundary point the cone is generated by $\Pi e_{ij}$ for the active inequalities $z_{ij}=0$. This is the polar description of the intersection of the corresponding tangent half-spaces. There is a nonnegative representation on a linearly independent subfamily. Indeed, a linear dependence permits decreasing one coefficient to zero while retaining nonnegativity of all coefficients.

For the direction of $\dd D$ relative to its variation, take the almost everywhere limit of left increments of $D$ divided by the corresponding variation increments, by one-sided differentiation of measures. Use zero when the denominator vanishes or a direction is undefined. Order the finitely many independent subfamilies and use the first feasible representation. For fixed dimension the resulting coefficients are measurable and bounded for a unit normal, by taking the largest inverse norm among the finitely many linear systems. Integrating them against the variation gives $L$. The variation is atomless since the reflected path and the driving path are continuous. The construction requires no uniqueness for the individual coefficients.

To identify the law with the Neumann process, use the semimartingale representation of Bass and Hsu \cite[Theorem 1]{bass} on a bounded Lipschitz domain and change time by a factor of two. One can first start with normalized volume. The edge intersections of facets have surface measure zero, so in stationarity the boundary local time charges none of them, by its surface Revuz measure. On each open facet the normal in that representation is the normal of the convex set. Pathwise uniqueness identifies the two laws for almost every starting point by disintegration.

For two starting points driven by the same noise, the squared distance receives only finite-variation terms. Each is nonpositive by the inward normal inequality with the other path as test point. Thus
\[
 |Z^x(v)-Z^y(v)|\le |x-y|,\qquad v\ge0.
\]
The reflected semigroup carries continuous functions to continuous functions. It therefore gives the continuous version of the Neumann semigroup, unique by full support. The heat kernel discussed below agrees with this version. In particular a vertex is a legitimate initial condition.
\end{proof}

\section{The projected pushes}

Hereafter $a=k$ unless specified. In components we write
\begin{align*}
 R_i(v)&=k^{-1}\sum_j L_{ij}(v),&
 C_j(v)&=k^{-1}\sum_i L_{ij}(v),\\
 G(v)&=k^{-2}\sum_{ij}L_{ij}(v).
\end{align*}
Then $G$ is the mean of either family $R_i,C_j$. The formula for $\Pi$ gives
\begin{equation}\label{eq:sk}
 Y_{ij}=Y_{ij}(0)+B_{ij}+L_{ij}-R_i-C_j+G .
\end{equation}
The components of the noise have covariance
\[
 \EE B_{ij}(v)B_{rl}(v)
 =2v(\delta_{ir}-1/k)(\delta_{jl}-1/k).
\]
In particular the difference $A_{ij}-B_{ij}$ has variance rate at most $4/k$. For a fixed finite time window it is uniformly small in every entry with high probability. The same conclusion on an interval of length proportional to $k$ would not follow from this calculation.

\section{The energy identity}

Let $P(v)=\max_{ij}Y_{ij}(v)$, where $P$ with a scalar argument in this part denotes a maximum rather than a semigroup. Put
\[
 q(v)=|Y(v)|^2/k^2,\qquad \gamma=d/k^2.
\]
The deterministic inequalities
\[
 1\le q(v)\le P(v)\le k
\]
follow from the total mass and the row bounds. It is useful that $q$ is bounded by the maximum with coefficient one.

\begin{lemma}\label{lem:ito}
There is a continuous martingale $N$ such that
\[
 q(v)-q(u)=2\gamma(v-u)-2(G(v)-G(u))+N(v)-N(u)
\]
for every $0\le u\le v$. On $[0,3k]$,
\[
 \sup|N|=\Op(1),\qquad
 \PP\{G(3k)>5k\}=o(1)
\]
uniformly over the starting point.
\end{lemma}

\begin{proof}
The trace of the quadratic variation of the Brownian part per unit time is $2d$. Since $\Pi Y=Y-\J$ and a local push occurs at a zero,
\[
 \langle Y,\Pi\dd L\rangle
 =\langle Y-\J,\dd L\rangle=-k^2\dd G.
\]
It\^o's formula now gives the identity, with
\[
 N(v)=2k^{-2}\int_0^v\langle Y,\dd B\rangle .
\]
Its variation satisfies
\[
 \frac{\dd[N]_v}{\dd v}
 =8k^{-4}|\Pi Y(v)|^2\le 8/k.
\]
Doob's second moment inequality gives the first probability bound. The identity with $u=0$, $q(0)\le k$ and $q(3k)\ge0$ gives the other.
\end{proof}

For later use, for any fixed $b>0$ one can choose a fixed $C_b$ such that, with probability tending to one,
\begin{equation}\label{eq:draw}
 B_{ij}(v)-B_{ij}(u)\le b(v-u)+C_b\log k
\end{equation}
simultaneously for all cells and $0\le u\le v\le3k$. To see this, start at each integer time up to $3k$, and bound the supremum of the future increment less $b$ times its duration. The exponential martingale gives an upper tail at most $e^{-bz}$ at height $z$, since the variance rate is at most two. The oscillations in the unit intervals have Gaussian tails by the reflection principle. Rounding $u$ down to an integer and adding both bounds proves \eqref{eq:draw} by a union bound. We also have
\[
 \max_{ij}\sup_{v\le3k}|B_{ij}(v)|
 =\Op(\sqrt{k\log k}).
\]

\chapter{Equilibrium and early separation}\label{ch:lower}
\section{A radial estimate}

In this section we work on $\B$ itself. Let $\sigma$ be a starting point and let $Z_t=|X(t)-\sigma|^2$. For each inward push at a point $x$, the scalar product of that push with $x-\sigma$ is nonpositive. Consequently
\[
 Z_t\le 2dt+M_t,\qquad
 M_t=2\int_0^t\langle X(r)-\sigma,\dd B(r)\rangle .
\]
The diameter bound $|x-y|^2\le2k$ follows from nonnegativity and $|x|^2,|y|^2\le k$. It gives $\EE M_t^2\le16kt$. No stationarity assumption on the starting point is involved.

\begin{lemma}\label{lem:early}
For $0<c<1/2$, $F_k(I,c/k)\to1$. Moreover, at each fixed level $0<\alpha<1$,
\[
 \tau_k^I(\alpha)\ge\frac1{2k}-O_\alpha(k^{-2}).
\]
\end{lemma}

\begin{proof}
Let $A>0$ and $t=(1/2-A/k)/k\ge0$. Since $d\le k^2$, the mean term $2dt$ is at most $k-2A$. The probability that $Z_t>k-A$ is at most $8/A^2$ by the martingale bound.

At equilibrium, write $W$ for the random table. We have
\[
 |W-I|^2=k+|W|^2-2\tr W,\qquad
 \EE\tr W=1 .
\]
The equilibrium probability of the ball $Z\le k-A$ is thus at most $2/A$. The difference of the two ball probabilities is at least $1-8/A^2-2/A$. A sufficiently large fixed $A$ gives the threshold bound. Taking $A=(1/2-c)k$ gives convergence to one.
\end{proof}

\fig{\begin{tikzpicture}[xscale=1.15,yscale=.9]
\draw[navy,thick] (0,0)--(3.8,1.55)--(7,0)--(3.8,-1.55)--cycle;
\begin{scope}\clip (0,0)--(3.8,1.55)--(7,0)--(3.8,-1.55)--cycle;
\fill[sea!14](0,0) circle (2.8);
\draw[sea,thick](0,0) circle (2.8);\end{scope}
\fill[rust] (0,0) circle (.06) node[left]{$I$};
\fill[navy](3.8,0) circle (.06) node[right]{$U$};
\draw[->,rust,thick] (0,0)--(2.8,0);
\node[above] at (1.8,0){\small $\sqrt{k-A}$};
\end{tikzpicture}}{Schematic section through the starting vertex. The same ball tests concentration of the moving law and small mass under the uniform law.}

\section{A stationary cell}

We return to the dilation $k\B$. Let $W$ have law $\widehat\mu$ and write $Z=W_{11}$. Its mean is one by column symmetry. We record two consequences of convexity.

\begin{lemma}\label{lem:tail}
The survival function $S(t)=\PP(Z\ge t)$ satisfies
\[
 S(t+u)\le S(t)S(u)\quad(t,u\ge0).
\]
Consequently $\EE Z^2\le2$ and $S(2j)\le2^{-j}$ for integers $j\ge0$.
\end{lemma}
\begin{proof}
The convex combination of two upper sections at levels $t,u$ belongs to the upper section at the interpolated level. Brunn--Minkowski and the arithmetic-geometric mean inequality imply log concavity of their volumes. The function $\log S$ has nonincreasing increments where finite and $\log S(0)=0$, proving the assertion including vanishing tails by monotonicity.

Integrate the inequality in both arguments over the positive quadrant. The left side integrates to $\int_0^\infty tS(t)\dd t=\EE Z^2/2$. The right side gives $(\EE Z)^2$. Markov's inequality gives $S(2)\le1/2$, and iteration proves the last assertion.
\end{proof}

In particular $\widehat\mu(\max W_{ij}>\log^2 k)\to0$. The following covariance bound uses the full permutation symmetry of equilibrium, independently of the starting point of the process.

\section{The spectral scale}

\begin{lemma}\label{lem:gap}
The Poincar\'e constant on $k\B$ is $O(\log k)$ and on $\B$ it is $O(\log k/k^2)$.
\end{lemma}
\begin{proof}
Let $v=\V Z\le1$. The covariance between distinct cells sharing a row is $-v/(k-1)$ by the fixed row sum. The column case agrees. For different rows and columns the same sum constraint gives $v/(k-1)^2$.

For $w\in V$, the sum of the other entries of its row is $-w_{ij}$, as is the corresponding column sum. The sum over entries in neither the row nor column is $w_{ij}$. Applying the covariance matrix to $w$ therefore gives
\[
 v\left(1+\frac{2}{k-1}+\frac1{(k-1)^2}\right)w
 =\frac{k^2v}{d}\,w .
\]
This scalar is positive since the polytope has relative interior, and at most four.

Translate to the center and rescale to isotropic position in $V$. The uniform law is log concave. Klartag \cite[Theorem 1.2]{klartag} bounds the inverse Cheeger constant by $O(\sqrt{\log d})$ in dimension $d\ge2$. The Cheeger inequality and rescaling give the first bound. The one-dimensional case can be absorbed in the constant. The second bound is obtained by dividing lengths by $k$.
\end{proof}

Thus the gap times either mixing time grows at least as fast as $k/\log k$ up to a constant.

\chapter{A finite set of past times}\label{ch:grid}
\section{The one-dimensional optimization}

We develop the two interval estimates from Chapter~\ref{squareest}. Their shared input is a finite collection of Brownian increments, each ending at the same observation time. The length of an increment will be chosen separately for each entry.

Let $Z$ be a scalar Brownian motion of variance rate two. Given $c>0$, let $F$ be a finite subset of the nonnegative rationals containing zero and at least one positive time. Put
\begin{align*}
 h&=\max F,&
 f&=\EE\max_{a\in F}(Z(a)-ca),\\
 p_a&=\PP\{a\text{ maximizes }Z(b)-cb,\ b\in F\},&
 \ell&=\sum_{a\in F}a p_a.
\end{align*}
The maximizing index is unique almost surely. All probabilities $p_a$ are positive since the joint Gaussian density at the distinct positive times is strictly positive. In particular $\ell>0$.

\begin{lemma}\label{lem:grid}
For every $r<1/c$ we can choose $F$ with $f>r$. For this choice, if $a_*$ is the maximizing index, then
\[
 \EE Z(a_*)=f+c\ell .
\]
\end{lemma}
\begin{proof}
The process $\exp(cZ(t)-c^2t)$ is a martingale. Stop when $Z(t)-ct$ reaches $y>0$ or $-b<0$. The stopped process is bounded and the stopping time is finite almost surely. The probability of hitting the upper level first is
\[
 \frac{1-e^{-cb}}{e^{cy}-e^{-cb}}.
\]
Sending $b$ to infinity gives the tail $e^{-cy}$ of the supremum. Its expectation is $1/c$. Increase finite sets to a countable dense set in $[0,\infty)$ containing zero. Continuity and monotone convergence give the first assertion. The second follows by adding the penalty back at the selected index.
\end{proof}

\fig{\begin{tikzpicture}[xscale=1.35,yscale=1.15]
\draw[->](-.1,0)--(6.5,0)node[right]{$a$};
\draw[->](0,-.9)--(0,2.95);
\draw[navy!60] plot coordinates{(0,0)(.4,-.3)(.8,.7)(1,.35)(1.4,.45)(2,1.8)(2.6,1.4)(3,2.35)(3.3,1.8)(4,2)(4.5,1.4)(5,2.6)(5.5,2)(6,1.5)};
\draw[rust,dashed](0,0)--(6,2.4);
\foreach \a/\b in {0/0,1/.35,2/1.8,3/2.35,4/2,5/2.6,6/1.5}{\fill[navy] (\a,\b) circle (1.5pt);}
\draw[sea,very thick,<->](3,1.2)--(3,2.35);
\node[sea,above] at (3,2.35){$a_*$};\node[rust] at (5.85,2.7){$ca$};
\end{tikzpicture}}{Illustrative increments on a finite grid. The selected index maximizes height above the penalty line. Only the values at the marked times enter the optimization.}

\section{Backward increments}

Fix a grid spacing $\rho>0$ for which $1$ and all elements of $F$ are integer multiples of $\rho$. The endpoints $v$ will lie on this grid in $[h+1,3k]$. For any process $U$ we abbreviate
\[
 U_a=U(v)-U(v-a).
\]
For each fixed $v$ the vector $(A_{ij,a})_{a\in F}$ has the distribution of $(Z(a))_{a\in F}$. This follows from the independent increments of Brownian motion on disjoint subintervals, read in reverse order. The observation time must be deterministic for this assertion.

We will establish estimates at all grid points before selecting an interval. There are only $O_F(k)$ grid points, where the spacing has been fixed along with $F$. Dependence between successive windows is harmless in union bounds.

Nonnegativity and \eqref{eq:sk} give, for every cell and length,
\begin{equation}\label{eq:basic}
 Y_{ij}(v)\ge B_{ij,a}-R_{i,a}-C_{j,a}+G_a .
\end{equation}
Indeed the omitted terms are the earlier entry and the increment of its own push. This is a pathwise inequality. The length on its right can depend on the realization of the entire process.

\section{Summation on an interval}

For a microscopic interval $J=[u,t]\subset[0,3k]$ write $L=t-u$ and $\Delta_J U=U(t)-U(u)$ in this and the next four chapters. The grid points used on $J$ are
\[
 \mathcal V_J=\rho\Z\cap[u+h+1,t].
\]
Their number $N_J$ satisfies $L-h-1-\rho\le\rho N_J\le L+\rho$. In particular, the loss at the ends is bounded independently of $k$.

\begin{lemma}\label{lem:overlap}
If $U$ is continuous and nondecreasing, then for any subset $\mathcal W$ of $\mathcal V_J$ and $a\in F\cup\{h+1\}$,
\[
 \rho\sum_{v\in\mathcal W} U_a\le a\Delta_J U .
\]
For $T>0$ the grid points with $G_{h+1}>T$ have total weight at most $(h+1)\Delta_J G/T$, each point receiving weight $\rho$.
\end{lemma}
\begin{proof}
Write every increment as the integral of the indicator of $(v-a,v]$ against the Stieltjes measure of $U$. Each point belongs to at most $a/\rho$ such intervals. The second assertion follows by applying the first to $G$.
\end{proof}

\fig{\begin{tikzpicture}[scale=.95]
\draw[->] (0,0)--(10,0);
\foreach \i in {0,...,9}{\draw (\i,.08)--(\i,-.08);}
\foreach \i in {0,...,5}{\draw[thick,sea] (\i+.01,.4+.32*\i)--(\i+3,.4+.32*\i);
\draw[sea,fill=white] (\i,.4+.32*\i)circle(.06);
\fill[sea] (\i+3,.4+.32*\i)circle(.06);}
\draw[rust,dashed](4.5,0)--(4.5,2.3);
\node[above] at (4.5,2.3){\small multiplicity 3};
\end{tikzpicture}}{A window of length $3\rho$ counts each increment at most three times. The inequality is unchanged if a random subset of windows is discarded.}

The local version involving $\Delta_J G$ will be important after the comparison time. Bounding this increment by $G(3k)$ is adequate for intervals of order $k$, but would give an error too large on shorter intervals.

\chapter{Reflection averaged over the table}\label{ch:global}
\section{Uniformity in the corrections}

Fix $b,m$ as in Proposition~\ref{prop:B}. Choose $0<c<(1-b/m)^{-1}$ and $F$ with $f>1-b/m$. At a grid point put
\[
 D_{ij}=\max_{a\in F}\{B_{ij,a}-R_{i,a}-C_{j,a}+G_a\}.
\]
These numbers lie in $[0,Y_{ij}(v)]$. Let a bar denote the average over all $k^2$ cells.

\begin{lemma}\label{lem:global}
With an error tending to zero in probability, uniformly in the grid point and starting state,
\[
 \overline D\ge f+c\ell-\sum_{a\in F}p_a G_a-\op(1).
\]
\end{lemma}

\begin{proof}
We give a concentration argument that keeps the corrections free until the end. Replace the increments $R_{i,a},C_{j,a},G_a$ by arbitrary deterministic arrays $r_{ia},c_{ja},g_a$ in $[0,5k^2]$. Denote by $D^0$ the corresponding maximum using the raw Brownian matrix $A$ in place of $B$.

At a fixed grid point the cells of $D^0$ are independent. As a function of the independent standard normal increments used to construct the path of one cell on $F$, its maximum is $\sqrt{2h}$-Lipschitz. Indeed the linear functional at length $a$ has norm $\sqrt{2a}$, and the maximum preserves the common Lipschitz bound. The average has Lipschitz constant $\sqrt{2h}/k$ by Cauchy--Schwarz. The Gaussian concentration inequality therefore gives
\[
 \PP\{|\overline {D^0}-\EE\overline {D^0}|>k^{-1/4}\}
 \le 2\exp(-k^{3/2}/(4h)).
\]
There are $(2k+1)|F|$ parameters. A mesh of size $1/k$ in their box has logarithmic cardinality $O_F(k\log k)$. The union bound still tends to zero after inclusion of all grid points. The maximum changes by at most $3/k$ under rounding of the parameters, as does its expectation.

For the projected path, the maximum over cells, grid points and lengths of $|A_{ij,a}-B_{ij,a}|$ tends to zero in probability by the variance estimate in Chapter~\ref{ch:brown}. On $G(3k)\le5k$ each row and column increment is at most $5k^2$. We may therefore substitute the actual random corrections into the uniform deterministic estimate. There is no conditioning on the event bounding $G$.

For a deterministic vector $w=(w_a)$ define
\[
 \Phi(w)=\EE_Z\max_{a\in F}(Z(a)-w_a).
\]
The expectation here always uses a fresh scalar Brownian motion. The function is convex. The average of the correction vectors $R_{i,a}+C_{j,a}-G_a$ is $G_a$. Jensen's inequality gives
\[
 \overline D\ge\Phi((G_a)_a)-\op(1).
\]
Evaluating the maximum at the index selected by $Z(a)-ca$ gives the asserted lower bound by Lemma~\ref{lem:grid}.
\end{proof}

\section{How much of a table can fit in the increments?}

On an interval where $M\le m$, every cell is at most $km$. Since $Y-D$ is nonnegative entrywise,
\[
 Y_{ij}^2\le km(Y_{ij}-D_{ij})+Y_{ij}D_{ij}.
\]
Averaging and using $\overline Y=1$ yields
\[
 \overline D\le 1-Q(v/k)/m+
 \frac{\max_{ij}D_{ij}}{km}.
\]
The term involving $Q$ is essential. Discarding it gives a lower bound on global reflection which is independent of any concentration of mass.

Write $U_k=\max_{ij,v,a}|B_{ij,a}|$ over the finite grids. Then $U_k=\Op(\sqrt{\log k})$ and
\[
 \max_{ij}D_{ij}\le U_k+G_h.
\]
A large $G_h$ is allowed. Only its average over the observation points is needed.

\section{Proof of Proposition~\ref{prop:B}}

Take $J=kI$ with $L=k|I|\ge k\lambda$. Lemma~\ref{lem:overlap} gives
\[
 \rho\sum_{\mathcal V_J} G_h\le h\Delta_J G\le5hk
\]
on an event of probability tending to one. Hence the last term in the upper bound on $\overline D$ has average $\op(1)$, uniformly over the specified intervals. On an interval satisfying the conditions of the proposition, combine the two estimates to obtain
\[
 \ell\,\Delta_J G
 \ge \rho N_J\{f+c\ell-(1-b/m)-\op(1)\}.
\]
Here the left side bounds the sum of the weighted increments by Lemma~\ref{lem:overlap}. Divide by $L\ell$ and use $\rho N_J/L\to1$. The bound is strictly larger than $c$ with high probability. Choosing $c$ within the prescribed tolerance of the desired rate finishes the proof. \hfill$\square$

\flathead{Why the argument is global.}
A uniform mesh with $O(k)$ parameters costs $\exp(O(k\log k))$. Averaging $k^2$ independent cells pays for this cost. For a single row the same mesh would allow one free correction for each of its $k$ observations. The next chapters replace that use of concentration.

\chapter{Replacing the noise of one row}\label{ch:copy}
\section{The dependence to be removed}

Fix the target row $i$ and an endpoint $v$. Write $u=v-h$. For column $j$ select
\[
 a_j=\arg\max_{a\in F}\{A_{ij,a}-ca\}.
\]
Use a fixed rule for ties. Across the columns the $a_j$ are independent with common probabilities $p_a$. But the column force $C_{j,a}$ depends on the entire path, including the noise of the selected cell. A replacement of the indicator $\one_{\{a_j=a\}}$ by $p_a$ inside a sum weighted by $C_{j,a}$ needs justification.

We construct a proxy for every difference $C_{j,a}-C_{l,a}$. The proxy is independent of the noise used to choose the lengths. Its accuracy will be certified on most pairs after the concentration estimate is available.

\section{The coupled paths}

Replace the increments of row $i$ of $A$ on $[u,v]$ by an independent Brownian row of the same variance rate. Project the modified noise and solve the reflected equation starting at $Y(u)$. Write $Y'$ for the new path in this window.

For a fixed start let $\mathcal H_{iv}$ be the completed sigma-field generated by the original driving path through $u$, the raw increments of rows other than $i$ on $[u,v]$, and the independent replacement increments on that interval. This is distinct from the increasing filtration used in the martingale estimate below. The solution $Y'$ is measurable with respect to this information, whereas the original increments in row $i$ on the window are independent of it. We use a separate copy for each pair $(i,v)$. We never condition on the collection of all copies.

\fig{\begin{tikzpicture}[xscale=.93,yscale=.64]
\fill[navy!9](0,0)rectangle(4,4);
\fill[sea!12](4,0)rectangle(10,4);
\fill[rust!24](4,1)rectangle(10,2);
\draw[navy](0,0)rectangle(10,4);
\draw[navy,dashed](4,-.25)--(4,4.4);
\node at (2,2.5){\small history};
\node at (7,3){\small unchanged rows};
\node at (7,1.5){\small original row $i$};
\node[below] at (4,0){$u$};\node[below] at (10,0){$v$};
\draw[sea,->,thick](7,-1.5)--(7,.95);
\node[below] at (7,-1.5){\small independent row};
\end{tikzpicture}}{The only original increments left unrevealed in $\mathcal H_{iv}$ are in the shaded row of the current window. The preceding unit interval is part of the history.}

\begin{lemma}\label{lem:copy}
With probability tending to one, for all copies simultaneously,
\[
 \sup_{u\le w\le v}|Y'(w)-Y(w)|^2\le k^{3/2}.
\]
\end{lemma}
\begin{proof}
For this estimate reveal both driving noises progressively. Let $E_i$ be the orthogonal projection onto the entries of row $i$. The difference of the projected noises has covariance rate $S=4\Pi E_i\Pi$, whence $\tr S\le4k$ and $\|S\|_{\rm op}\le4$.

Set $U=Y'-Y$. The contribution of reflection to the differential of the squared distance is nonpositive. In the cell representation the relevant inner product is
\[
 \langle U,\Pi(\dd L'-\dd L)\rangle
 =-\sum_{r,j}(Y_{rj}\dd L'_{rj}+Y'_{rj}\dd L_{rj}).
\]
Thus for a continuous martingale $M$ starting at zero at $u$,
\[
 |U(w)|^2\le 4k(w-u)+M(w),\qquad
 \dd[M]_w\le16|U(w)|^2\dd w .
\]
Stop when $|U|^2$ first reaches $b=k^{3/2}$ or the window ends. The stopped quadratic variation is at most $16hb$. For $b>4kh$ the exponential martingale inequality bounds the probability of reaching $b$ by
\[
 \exp\!\left(-\frac{(b-4kh)^2}{32hb}\right).
\]
There are $O_F(k^2)$ copies. A union bound proves the lemma.
\end{proof}

\section{Entrywise consequences}

Put $\xi=k^{-1/10}$. On the event of Lemma~\ref{lem:copy}, in any one copy, the number of cells where the difference exceeds $\xi$ at any of the finitely many observation times $v-a$ is at most
\[
 |F|k^{3/2}\xi^{-2}=|F|k^{17/10}.
\]
We can therefore afford to use only a small fixed fraction of the entries to estimate column differences. The estimate does not locate the cells with large error. A counting argument is required before averaging over the selected rows.

There is a second uniform approximation. With high probability the oscillation of each component of $B-A$ on each of the enlarged windows $[u-1,v]$ is at most $\xi$. By the Brownian maximum inequality, the failure probability is at most
\[
 C_F k^3\exp(-c_F k^{4/5}).
\]
It suffices to bound deviations from the left endpoint by $\xi/2$. Control between observation points is needed to establish absence of reflection on a full interval.

\chapter{Recovering column differences}\label{ch:median}
\section{Selecting rows using only raw increments}

Fix $T>0$ and $K>10T$. The letter $K$ in this chapter is a scalar threshold. We will require accuracy only when $G_{h+1}\le T$. In this case call a column good if $C_{j,h+1}\le K$. Let $S$ be the set of good columns. The fraction outside $S$ is at most $T/K$. At most $Tk/K$ rows have $R_{r,h+1}>K$.

For each pair of different columns $j,l$ select rows $r\ne i$ for which both $q=j,l$ satisfy
\begin{align}
 A_{rq}(u)-A_{rq}(u-1)&>10K,\label{eq:rise}\\
 \sup_{u\le w\le v}|A_{rq}(w)-A_{rq}(u)|&\le K.\label{eq:hold}
\end{align}
Write $S_{jl}$ for these rows. The selection does not use the good column test. It is measurable with respect to $\mathcal H_{iv}$.

The one-row probability $p$ of this event is a strictly positive constant depending on $K,h$. Positivity follows from the Gaussian tail, the Brownian small-ball probability, independence across columns and independence of the two time intervals. The constant can be very small. We fix it before passing to large $k$.

\begin{lemma}\label{lem:matching}
With high probability, simultaneously for all $i,v$ and column pairs, $|S_{jl}|\ge pk/2$. Furthermore for every set $E$ of at most $k/10$ rows, all but $O(k^{3/2})$ unordered pairs satisfy
\[
 |S_{jl}\cap E|<|S_{jl}|/3 .
\]
The exceptional pairs may depend on $E,i,v$.
\end{lemma}
\begin{proof}
For a fixed pair the count is binomial with parameters $k-1,p$. Exponential concentration and a union bound over polynomially many choices give the first assertion.

For fixed $E$, the mean number selected from $E$ is at most $pk/10$. A pair fails the second assertion only if the total count is below $pk/2$ or the count from $E$ is at least $pk/6$. The probability is at most $\exp(-c_p k)$ for all sufficiently large $k$.

Events for disjoint pairs are independent since the tests use raw Brownian coordinates in disjoint columns. For $m=\lceil\sqrt k\rceil$, the probability of any choice of $i,v,E$ and a matching of $m$ failing pairs is bounded by
\[
 C_F k^2\,2^k k^{2m}\exp(-c_p km)=o(1).
\]
If no such matching exists, the endpoints of a maximal matching of failing pairs cover all the failing edges. Fewer than $2m$ vertices cover at most $2mk$ edges. This proves the assertion for all $E$ at once.
\end{proof}

\fig{\begin{tikzpicture}[scale=.93]
\foreach \j in {1,...,8}{\node[circle,draw=navy,inner sep=2pt](n\j) at (1.28*\j,0){\small \j};}
\foreach \i/\j in {1/2,2/4,2/5,3/6,6/7,6/8}{
\draw[navy!50] (n\i) to[bend left=37] (n\j);}
\draw[rust,very thick](n2) to[bend left=37](n4);
\draw[rust,very thick](n6) to[bend left=37](n8);
\end{tikzpicture}}{A graph of failing pairs. Disjoint edges have independent selection tests for a fixed excluded set. Endpoints of a maximal matching meet every edge.}

\section{The median estimator}

For each $a\in F$ and $r\in S_{jl}$ form
\[
 Z_{r,jl,a}=(A_{rj,a}-Y'_{rj,a})-(A_{rl,a}-Y'_{rl,a}).
\]
Here $Y'_{rj,a}$ denotes an increment. Take the median over $r$ and clip it to $[-K,K]$. Call the result $P_{jl,a}$, using zero for an empty set or a diagonal pair and the mean of the two central values for even sample size. Every $P_{jl,a}$ is $\mathcal H_{iv}$-measurable.

Why take a median across rows? The same column difference is visible in every row where both cells remain positive and the copy is accurate. A row where one cell touches zero can contribute an unknown push of its own. We cannot screen for such rows using the original path without consulting the noise we set aside. A strict majority of accurate readings suffices, even if all the other errors point in the same direction.

\begin{lemma}\label{lem:med}
Uniformly over $i,v$ satisfying $G_{h+1}\le T$, with probability tending to one,
\[
 k^{-2}\sum_{j,l\in S}
 |P_{jl,a}-(C_{j,a}-C_{l,a})|=o(1)
 \qquad(a\in F).
\]
The error can be bounded by $6\xi+O_{F,K}(k^{-3/10})$.
\end{lemma}

\begin{proof}
Take $E$ to consist of the rows whose push over the enlarged window exceeds $K$. The uniformity of Lemma~\ref{lem:matching} permits this choice. Fix a good pair for which fewer than a third of the selected rows belong to $E$.

For a selected row outside $E$, \eqref{eq:rise} and the projection error give
\[
 Y_{rq}(u)\ge10K-\xi-2K,\qquad q=j,l.
\]
The entry was nonnegative at $u-1$ and both its own push and the overall correction have a favorable sign. Throughout $[u,v]$, \eqref{eq:hold} and the same bounds allow a further loss of at most $3K+\xi$. Both entries stay positive. Their own pushes vanish on this window in the sense of having zero increment.

In the original path, the difference of the two quantities $A_{rq,a}-Y_{rq,a}$ is therefore $C_{j,a}-C_{l,a}$ up to $2\xi$. The common terms $R_{r,a}$ and $G_a$ cancel. Replacing the path by the copy costs at most $4\xi$ whenever both cells pass the entrywise test of Chapter~\ref{ch:copy} at all endpoints.

Each failed cell test can affect at most $2k$ ordered column pairs in its row. Summing over failed cells gives $O_F(k^{27/10})$ row-pair incidences. For at most $O_{F,p}(k^{17/10})$ ordered pairs can these failures account for at least a sixth of the selected rows, since $|S_{jl}|\ge pk/2$. Add the exceptions of Lemma~\ref{lem:matching}.

On all remaining good pairs a strict majority of the sample is within $6\xi$ of the true difference. This difference lies in $[-K,K]$ by monotonicity. Clipping cannot increase the error. On the exceptional good pairs the error is at most $2K$. Averaging proves the estimate.
\end{proof}

The proof deliberately uses two distinct operations. The statistic is constructed for every pair without looking at the original row noise in the window. Its error is certified for a random set of pairs. The certification event need not be independent of that noise.

\chapter{The estimate for a single row}\label{ch:row}
\section{Centering the selected lengths}

Continue with the notation of the previous chapters. For fixed $a$ let
\[
 w_{ja}=\one_{\{a_j=a\}}-p_a .
\]
Conditional on $\mathcal H_{iv}$, these are independent and centered as $j$ varies. The statistic involving all column pairs satisfies
\[
 \PP\left\{\left|k^{-2}\sum_{jl}w_{ja}P_{jl,a}\right|>z
 \ \middle|\ \mathcal H_{iv}\right\}
 \le 2e^{-2kz^2/K^2}.
\]
In particular, the $k^2$ terms here give only $k$ independent choices. Given $\mathcal H_{iv}$ the sum is
\[
 \sum_j w_{ja} b_j,\qquad b_j=k^{-2}\sum_l P_{jl,a}.
\]
Restricting the inner sum to $l\in S$ at this stage could make $b_j$ depend on the very row that determines $w_{ja}$. This explains the order of concentration and removal of columns.

Indeed for each $j$ the coefficient of $w_{ja}$ has absolute value at most $K/k$. The conditional version of Hoeffding's inequality applies. Taking $z=k^{-1/4}$ gives a simultaneous $\op(1)$ bound after a union bound over the cells under consideration, the grid points, and any fixed finite list of thresholds.

The same uniformity holds for the following three estimates:
\begin{align}
 \hat p_a:=k^{-1}\sum_j\one_{\{a_j=a\}}&=p_a+\op(1),\label{eq:freq}\\
 k^{-1}\sum_j B_{ij,a_j}&=f+c\ell+\op(1),\label{eq:gain}\\
 k^{-1}\sum_j\max_{a\in F}|B_{ij,a}|^2&=\Op(1).\label{eq:second}
\end{align}
For the raw noise the summands in each row are independent with exponential moments near zero, since $F$ is finite. Chernoff bounds at each fixed tolerance suffice. The uniform projection estimate transfers the last two statements to $B$. The bound in \eqref{eq:second} holds with a fixed constant outside events of probability tending to zero.

\section{Removing the large columns}

Now restrict to grid points with $G_{h+1}\le T$. Put $e=1-|S|/k$. Dropping all pairs with at least one bad column from the centered sum costs at most $2Ke$. Lemma~\ref{lem:med} and $|w_{ja}|\le1$ then imply
\begin{align*}
 \bigg| (1-e)k^{-1}\sum_{j\in S}w_{ja} C_{j,a}
 &-\left(k^{-1}\sum_{j\in S}w_{ja}\right)
 \left(k^{-1}\sum_{l\in S} C_{l,a}\right)\bigg|\\
 &\le 2Ke+\op(1).
\end{align*}
The second product has absolute value at most $(e+\op(1))T$ by \eqref{eq:freq}. As $e\le T/K<1/10$, we obtain
\begin{equation}\label{eq:weighted}
 \left|k^{-1}\sum_{j\in S}w_{ja} C_{j,a}\right|
 \le 4Ke+\op(1).
\end{equation}
The use of all pairs before restriction avoids conditioning on the random set $S$.

\begin{lemma}[A choice of threshold]\label{lem:dyad}
Let $K_j=2^j K_0$ for $0\le j<J_0$, with $K_0>10T$. For each grid point under consideration one can choose a threshold from this list with $Ke\le2T/J_0$.
\end{lemma}
\begin{proof}
For each column with increment $z=C_{l,h+1}$, the sum of the thresholds strictly below $z$ is at most $2z$. Hence
\[
 \sum_{j<J_0}K_j e(K_j)
 =k^{-1}\sum_l\sum_{j:K_j<C_{l,h+1}} K_j
 \le 2G_{h+1}\le2T .
\]
Take a term no larger than the average.
\end{proof}

The number of thresholds is fixed before taking $k$ to infinity. Their maximum may be large, so the positive selection probability in Chapter~\ref{ch:median} can be extremely small. No lower bound on it uniform in the list length is used.

\section{One observation time}

\begin{lemma}\label{lem:one}
Fix $F,c,T$ and $\eta>0$. With probability tending to one, at every observation point with $G_{h+1}\le T$, for every row $i$ and every column $l$,
\[
 1-\frac{Y_{il}(v)}k
 \ge f+c\ell-\sum_a\hat p_a R_{i,a}-\eta .
\]
The same assertion holds with rows and columns exchanged.
\end{lemma}

\begin{proof}
Choose the finite list in Lemma~\ref{lem:dyad}. We can impose \eqref{eq:weighted} and all preceding estimates simultaneously before selecting a threshold. Use $S'=S\setminus\{l\}$ and $q_0=e+1/k$. Apply \eqref{eq:basic} with the selected length $a_j$ for every $j\in S'$, sum and divide by $k$. The left side is bounded above by $1-Y_{il}(v)/k$. We account separately for the four terms on the right.

\flathead{Noise.}
The loss from discarded columns is at most a fixed constant times $\sqrt{q_0}$ by \eqref{eq:second}. Thus \eqref{eq:gain} gives a lower bound $f+c\ell-O_F(\sqrt{q_0})-\op(1)$.

\flathead{Row.}
The penalty from $R_i$ is at most $\sum_a\hat p_a R_{i,a}$ by nonnegativity. No bound on the size of this particular row push is needed.

\flathead{Column.}
We may enlarge $S'$ to $S$ for an upper bound on the penalty. At each length split the selecting indicator into $p_a+w_{ja}$. The constant part contributes at most $p_aG_a$. The remaining sum is controlled by \eqref{eq:weighted}, with total cost $O_F(Ke)+\op(1)$.

\flathead{Overall average.}
By the frequency estimate the full sum divided by $k$ is $\sum_a p_a G_a+\op(1)$ since $G_a\le T$. Discarding columns costs at most $Tq_0$. This cancels the principal part of the column penalty.

The total error can be made smaller than $\eta$ with probability tending to one by first taking $J_0$ sufficiently large for these fixed parameters, then increasing $k$. Transposing the construction yields the column version on an event of the same probability.
\end{proof}

\section{An interval inequality with an explicit loss}

The following form retains the cost of discarding times with a large total push. It also treats intervals whose microscopic length is bounded.

\begin{lemma}\label{lem:cost}
Fix $0\le x<1$, $0<c<(1-x)^{-1}$ and $\theta>0$. There is a finite constant $C=C(x,c,\theta)$ such that with probability tending to one the following holds on every microscopic interval $J=[u,t]\subset[0,3k]$. If $Y_{il}\ge kx$ throughout $J$, then
\[
 \min(\Delta_J R_i,\Delta_J C_l)
 \ge c(t-u)-C-\theta\Delta_J G .
\]
The event works for every choice of $i,l$.
\end{lemma}

\begin{proof}
We fix the grid first, then the tolerances, then the cutoff $T$ on the total push and finally the finite list of column thresholds. All are fixed before $k$ tends to infinity.

Choose $F$ with $f>1-x$. Choose a small $\eta>0$ and then $\zeta>0$ so that
\[
 f+c\ell-\eta-(1-x)>(1+\zeta)c\ell.
\]
On the event in \eqref{eq:freq} we may assume $\hat p_a\le(1+\zeta)p_a$ at every grid point, since all $p_a$ are fixed positive numbers. This relative bound avoids multiplying an additive error by a possibly large row increment. Lemma~\ref{lem:one} consequently gives
\[
 \sum_a p_a R_{i,a}\ge c\ell
\]
at each retained point of $\mathcal V_J$. The threshold $T$ used for retention is chosen so large that $c(h+1)/T\le\theta$ and is kept fixed in that lemma.

Multiply by $\rho$ and sum over retained points. The sum is at most $\ell\Delta_J R_i$ by the overlap bound. Their total weight is at least
\[
 t-u-h-1-\rho-(h+1)\Delta_J G/T.
\]
The same calculation applies to $C_l$. Dividing by $\ell$ gives the claim with $C=c(h+1+\rho)$ even when the displayed lower bound is negative.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:A}]
Take $c$ below the desired rate by less than half the prescribed tolerance. For $J=kI$, divide Lemma~\ref{lem:cost} by $k|I|$. On $G(3k)\le5k$ the two error terms are bounded by
\[
 C/(k\lambda)+5\theta/\lambda.
\]
First choose $\theta$ small, then take $k$ large. This order permits $C$ to depend on $\theta$.
\end{proof}

\chapter{Two moving barriers}\label{ch:compare}
\section{One-sided increments}

We work with the time $s=v/k$ until the end of this chapter. Define
\[
 y_{ij}(s)=Y_{ij}(ks)/k,\quad
 r_i(s)=R_i(ks)/k,\quad c_j(s)=C_j(ks)/k
\]
and $g(s)=G(ks)/k$. Recall that $M=\max y_{ij}$, $Q=q(ks)/k$ and $H=M+Q/2$. We use $\Delta$ for an increment over a common interval of $s$ whenever the endpoints are clear.

By Lemma~\ref{lem:ito},
\begin{equation}\label{eq:Q}
 \Delta Q/2=\gamma\Delta s-\Delta g+
 \frac{N(ks_2)-N(ks_1)}{2k}.
\end{equation}
In particular $\Delta Q\le2\Delta s+\op(1)$ on all subintervals of $[0,1/2]$ at once. On a subinterval where a fixed cell is positive in the open interval, there is no increment of its own push, even if it vanishes at an endpoint. Adding the energy identity to its equation gives
\begin{equation}\label{eq:cell}
 \Delta(y_{ij}+Q/2)=\Delta s-\Delta r_i-\Delta c_j+\op(1).
\end{equation}
The error is bounded by a common random quantity tending to zero in probability by Chapter~\ref{ch:brown} and $\gamma\to1$.

\begin{lemma}
Simultaneously on all subintervals of $[0,1/2]$,
\[
 \Delta H\le\Delta s+\op(1).
\]
\end{lemma}
\begin{proof}
Take an entry attaining the maximum at the terminal time. If it has no zero, \eqref{eq:cell} and its initial upper bound by $M$ suffice. Otherwise apply \eqref{eq:cell} from its last zero. At that zero its value plus $Q/2$ is at most the initial $Q/2$ plus the elapsed time and the error from \eqref{eq:Q}. Only two error bounds have been used even if the identity of the largest entry changes many times.
\end{proof}

\section{Choosing the comparison}

At the putative point of contact with a smooth envelope, suppose $M$ is close to $a$ and $Q$ is close to $a^2$, with $0<a<1$. The row and column estimates suggest that the rate of change of $H$ cannot exceed $1-2/(1-a)$. The global estimate suggests that the corresponding upper rate for $Q$ is $2-2/(1-a)$.

Both expressions agree with the derivatives of $z+z^2/2$ and $z^2$ when $z=a$ and $z'=-1/(1-z)$. The solution decreasing from one is $1-\sqrt{2s}$. We need a strict inequality for a first-contact argument. For $0<\delta<1$ introduce
\[
 z=1+\delta-\sqrt{2s},\quad
 U=z+z^2/2,\qquad W=z^2.
\]
The shift changes the derivative at a prescribed height and leaves positive slack at time zero.

\tab{\begin{tabular}{lll}
\toprule
Quantity&Rate forced at contact&Barrier derivative\\\midrule
$H$&$-(1+a)/(1-a)$&$-(1+a)/(1+\delta-a)$\\
$Q$&$-2a/(1-a)$&$-2a/(1+\delta-a)$\\\bottomrule
\end{tabular}}{The rate forced by reflection is strictly smaller in each row for $0<a<1$. The proof uses interval averages because the reflection measures need not have densities in time.}

\section{Fixing successful paths}

\begin{proof}[Proof of Proposition~\ref{prop:curve}]
It suffices to prove the result for $0<\delta<1$ because the proposed bounds increase with $\delta$. Suppose the probability of contact stays bounded below along a sequence of starting points and dimensions. Enumerate all uses of Propositions~\ref{prop:A} and \ref{prop:B} with rational thresholds, positive rational minimum lengths and positive rational tolerances. Choose a subsequence so that the first $j$ requirements and the one-sided and identity errors bounded by $1/j$ hold with failure probability smaller than half the assumed contact probability at stage $j$.

Choose one path at each stage satisfying these requirements and exhibiting contact. We now have a deterministic sequence of continuous functions on which every fixed rational requirement eventually holds. In particular the estimates hold on intervals selected from the path, provided their lengths have a fixed positive lower bound. No interchange of a limit over shrinking windows with the dimension limit is used.

Let $t_k$ denote the first time either $H=U$ or $Q=W$. Initially both inequalities are strict. The deterministic bounds $H\le3/2$ and $Q\le1$ imply $t_k\ge\delta^2/2$. Pass to a subsequence on which the contact type is fixed and
\[
 t_k\to t\in[\delta^2/2,1/2],\qquad
 a=z(t)\in[\delta,1].
\]
If both touch we may use either type. For a fixed length $0<l<t/2$ take $I_k=[t_k-l,t_k]$ for sufficiently large $k$. The increment of the touching quantity over $I_k$ is at least the increment of its barrier. For either touching quantity $Z$ and its barrier $B_0$ this gives
\[
 \liminf_{l\downarrow0}\liminf_{k\to\infty}
 \frac{Z(t_k)-Z(t_k-l)}{l}\ge B_0'(t).
\]
Only the barrier needs a left derivative. The inner limit inferior is taken at fixed positive $l$.

\flathead{Contact of $H$.}
Fix a terminal maximizing cell $(i,j)$, which may depend on $k$. At the terminal time $y_{ij}\ge z(t_k)$. Read \eqref{eq:cell} backwards from $t_k$ to the last zero in $I_k$ or to the left endpoint if no zero occurs. At every time $w$ on this part of the interval,
\begin{align*}
 y_{ij}(w)&\ge U(t_k)-l-Q(w)/2-o(1)\\
 &\ge U(t_k)-l-W(w)/2-o(1)\\
 &\ge a-O_\delta(l)-o(1).
\end{align*}
The last estimate uses bounded derivatives away from zero. If there were a last zero, this lower bound there would be positive for sufficiently small fixed $l$ and large $k$. Thus the inequality is valid throughout $I_k$.

For each rational $0<x<a$, we may take $l$ so small that Proposition~\ref{prop:A} applies to this cell on the entire interval. At the initial time of $I_k$, $H$ dominates the selected cell plus $Q/2$. Therefore
\[
 \limsup_{k\to\infty}\frac{\Delta H}{l}
 \le 1-\frac2{1-x}.
\]
Here and below arbitrarily small rational tolerances have been used. Send $l$ to zero and then $x$ up to $a$. When $a<1$ the upper bound becomes
\[
 -\frac{1+a}{1-a}<-\frac{1+a}{1+\delta-a}=U'(t).
\]
For $a=1$ the upper bound tends to minus infinity. Both cases contradict contact.

\flathead{Contact of $Q$.}
For every $w\in I_k$ the one-sided increment bound and the constraint on $H$ give
\begin{align*}
 Q(w)&\ge W(t_k)-2l-o(1),\\
 M(w)&\le U(w)-W(t_k)/2+l+o(1)\\
 &\le a+O_\delta(l)+o(1).
\end{align*}
Choose rational $0<b<a^2$ and $m>a$. For $l$ sufficiently small and fixed, Proposition~\ref{prop:B} and \eqref{eq:Q} imply
\[
 \limsup_{k\to\infty}\frac{\Delta Q}{l}
 \le 2-\frac2{1-b/m}=-\frac{2b}{m-b}.
\]
Let $l$ decrease to zero and then $b\uparrow a^2$, $m\downarrow a$. For $a<1$ the result is $-2a/(1-a)$, strictly below $W'(t)$. For $a=1$ it is unbounded below. This eliminates the remaining possibility of contact.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:vanish}]
At $s=1/2$ we have $z=\delta$. The two barriers give $M\le H<\delta+\delta^2/2$ with probability tending to one. Choose $\delta$ small enough for the given tolerance. The scaling identity $Y(k/2)/k=X(1/(2k))$ gives the assertion.
\end{proof}

\chapter{Reducing the maximum to logarithmic size}\label{ch:small}
\section{Using the cost of discarded times}

The interval estimate of Proposition~\ref{prop:A} has a minimum length. The stronger form in Lemma~\ref{lem:cost} is useful after the maximum is $o(k)$ in probability. We return to microscopic time $v$.

The first contact in Chapter~\ref{ch:compare} was a hypothetical violation of a barrier. The restart here is at the deterministic time $v_0=k/2$. At that time we know $P(v_0)/k$ tends to zero in probability, with no rate. For example, a height $\sqrt{k}$ would be consistent with this information. An excursion of duration $\sqrt{k}$ occupies only $1/\sqrt{k}$ units of $s$, below any fixed minimum length. We therefore need a bound whose error remains explicit on short excursions.

Take $x=0$, $c=3/4$ and $\theta=1/16$. Since the process is always nonnegative, on an event of probability tending to one, for all rows and columns and all intervals $J\subset[0,3k]$,
\[
 \Delta_J R_i+\Delta_J C_j
 \ge 2c|J|-2C-2\theta\Delta_J G.
\]
The purpose of retaining the last term is to eliminate it using the exact energy identity. Put
\[
 a=(1+2\theta)/2=9/16,\qquad
 W(v)=P(v)+a q(v).
\]
The letter $W$ now denotes a statistic of the reflected table.

\begin{lemma}\label{lem:slide}
There are constants $\kappa>0$ and $C_1<\infty$ such that with probability tending to one the following holds simultaneously for all $0\le u\le v\le3k$ and all cells positive on $(u,v)$:
\begin{align*}
 Y_{ij}(v)+a q(v)
 &\le Y_{ij}(u)+a q(u)\\
 &\quad-\kappa(v-u)+C_1\log k .
\end{align*}
\end{lemma}
\begin{proof}
The increment of the cell is at most
\[
 \Delta_J B_{ij}-2c|J|+2C+(1+2\theta)\Delta_J G
\]
by \eqref{eq:sk}. Adding $a\Delta_J q$ cancels the entire last term. The coefficient of $|J|$ becomes at most $-2c+1+2\theta=-3/8$. Use \eqref{eq:draw} with $b=1/8$ and $\sup |N|\le\log k$, the latter with probability tending to one. Absorb constant terms into $C_1\log k$ and take $\kappa=1/4$.
\end{proof}

The extra weight on $q$ is small but useful. It absorbs the time spent on windows discarded in the proof of the one-row estimate. This avoids any assumption of a deterministic upper bound on the total reflection in every short interval.

\section{Excursions beginning at zero}

The previous inequality only controls a positive excursion. A different cell may take over after hitting zero. At such a zero the energy term is a strict fraction of $W$, which permits a uniform estimate on the subsequent maximum.

\begin{lemma}\label{lem:restart}
On the event of Lemma~\ref{lem:slide}, for any $v_0\le v\le3k$,
\[
 W(v)\le
 \max\left\{W(v_0)-\kappa(v-v_0)+E,\,
 \frac{E}{1-\beta}\right\},
\]
where $E=C_1\log k$ and $\beta=a/(1+a)$.
\end{lemma}
\begin{proof}
Since $q\le P$, $a q\le\beta W$. Follow a maximizing cell at time $w$ backwards to its last zero since $v_0$, or to $v_0$ if it had no zero. The estimate gives
\begin{align*}
 W(w)\le E+\max\big\{&W(v_0)-\kappa(w-v_0),\\
 &\sup_{v_0\le u\le w}\{\beta W(u)-\kappa(w-u)\}\big\}.
\end{align*}
Fix the desired terminal time $v$ and put
\[
 L=\sup_{v_0\le w\le v}\{W(w)-\kappa(v-w)\}.
\]
Subtract $\kappa(v-w)$ before taking the supremum in the preceding inequality. Since
\[
 \beta W(u)-\kappa(v-u)\le\beta L,
\]
we find $L\le E+\max\{W(v_0)-\kappa(v-v_0),\beta L\}$. Solving this scalar inequality proves the claim because $W(v)\le L$.
\end{proof}

\fig{\begin{tikzpicture}[xscale=1.33,yscale=.76]
\draw[->](0,0)--(7,0) node[right]{$v-v_0$};
\draw[->](0,0)--(0,5.5);
\draw[sea,very thick](0,5)--(4,1)--(6.6,1);
\draw[rust,dashed](0,1)--(4,1);
\node[anchor=west] at (3.5,4.3){\small slope $-\kappa$};
\draw[->](3.5,4.1)--(2,3.05);
\node[above] at (5.2,1){\small $E/(1-\beta)$};
\end{tikzpicture}}{The bound in Lemma~\ref{lem:restart}. The return to zero of an individual coordinate costs at most a fraction $\beta$ of the current bound, plus the error.}

\section{Choice of the restart time}

\begin{proof}[Proof of Proposition~\ref{prop:small}]
Take $v_0=k/2$. By Proposition~\ref{prop:vanish} and $q\le P$,
\[
 W(v_0)\le (1+a)P(v_0)=\op(k).
\]
For fixed $\epsilon>0$, with probability tending to one this is at most $\kappa\epsilon k/2$. The decreasing term in Lemma~\ref{lem:restart} is then negative for all $v\ge v_0+\epsilon k$ for sufficiently large $k$. The second term bounds $P(v)$ by a fixed multiple of $\log k$ throughout the required interval.
\end{proof}

In particular the same maximum bound holds at the beginning and end of any subsequent smoothing interval contained in $[(1/2+\epsilon)k,2k]$. These are deterministic observation times. We do not condition the process on future success of an excursion estimate when applying its Markov property.

\chapter{Transportation through exponential variables}\label{ch:transport}
\section{Relative entropy off the affine hull}

We prove Proposition~\ref{prop:transport} in the ambient space $\R^{k\times k}$. The auxiliary product distribution need not satisfy the margin equations. The measures at the two ends of the comparison do satisfy them.

Write $m=k^2$, $r=m-d=2k-1$, and let $V_k$ be the $d$-dimensional volume of $k\B$. The affine hull is $\J+V$. Use orthonormal frames in $V$ and $V^\perp$ so that product volume in these coordinates is ambient volume. Let $\mathsf Q$ be the law of $m$ independent mean-one exponentials arranged in a square.

For Borel probabilities define
\[
 D(\nu\Vert\gamma)=\int f\log f\dd\gamma,\qquad
 f=\frac{\dd\nu}{\dd\gamma},
\]
when this derivative exists, with $0\log0=0$. A direct comparison to $\mathsf Q$ gives infinite relative entropy for a law on the polytope. The following volume estimate quantifies the cost of giving the law a small thickness in the $r$ missing directions.

\begin{lemma}\label{lem:vol}
The relative volume satisfies
\[
 \log V_k\ge m-\frac r2\log(2\pi e).
\]
\end{lemma}
\begin{proof}
Project a sample from $\mathsf Q$ orthogonally onto $V^\perp$. Its density $g$ with respect to relative Lebesgue measure there is the integral of the product density on the corresponding translate of $V$. The projected law has mean $\J$ and identity covariance on this subspace.

The density is log concave by marginalization. In this particular case one can see the assertion directly. On each slice the sum of all entries is fixed, so the exponential factor is constant. The volumes of the sections of the positive orthant are log concave on their support by inclusion of Minkowski combinations and Brunn--Minkowski. Multiplication by the exponential of a linear functional preserves this property.

The mean lies in the interior of the support because the original mean matrix has positive entries. The slice there has density factor $e^{-m}$ and volume $V_k$. Thus
\[
 \log V_k-m=\log g(\J)\ge\int g\log g
 \ge-\frac r2\log(2\pi e).
\]
The first inequality is Jensen's. The second is nonnegativity of entropy relative to the Gaussian with the same mean and covariance. The integrals are finite, for example by the exponential tail and the polynomial volume bound obtained from the total mass on a section.
\end{proof}

\section{Adding the missing directions}

Take a random table $Y$ with law $\nu$ as in Proposition~\ref{prop:transport}. Let $U_0$ be independent of $Y$ and uniform in the radius $1/k$ ball in $V^\perp$. Set
\[
 Z=Y+\J/k+U_0,\qquad \nu'=\cL(Z).
\]
The deterministic translation provides enough space for the ball even if a coordinate of $Y$ vanishes. Every entry of $Z$ belongs to $[0,L+2/k]$.

\fig{\begin{tikzpicture}[xscale=1,yscale=.93,>=stealth]
\draw[navy,->](0,0)--(8,0)node[right]{$V$};
\draw[navy,->](0,0)--(0,4)node[above]{$V^\perp$};
\draw[sea,very thick](1,.9)--(7,.9);
\fill[sea!12](1,2.1)rectangle(7,3.1);
\draw[sea,thick](1,2.1)rectangle(7,3.1);
\draw[navy,dashed](1,2.6)--(7,2.6);
\draw[rust,->,thick](2,.9)--(2,2.6);
\node[below] at (4,.9){\small original slice};
\node[above] at (4,3.1){\small translated slice with noise};
\draw[<->](7.35,2.1)--(7.35,3.1);
\node[right] at (7.35,2.6){$2/k$};
\end{tikzpicture}}{Orthogonal coordinates used for the entropy calculation. The vertical direction represents all $2k-1$ constraints. Thickness is exaggerated.}

Write $b_r$ for the volume of the radius $1/k$ ball in $\R^r$. The projection of $Z$ onto $V$ determines $Y$ by adding $\J$. The orthogonal component determines $U_0$. If $f$ is the density of $\nu$ relative to $\widehat\mu$, the ambient density of $Z$ on its support is $f(Y)/(V_k b_r)$. The expected sum of its coordinates is $m+k$. The product exponential density thus gives the exact identity
\[
 D(\nu'\Vert\mathsf Q)=D(\nu\Vert\widehat\mu)
 +m+k-\log V_k-\log b_r.
\]
The ball contains a cube of side $2/(k\sqrt r)$. Lemma~\ref{lem:vol} and $r=2k-1$ give
\begin{equation}\label{eq:thick}
 D(\nu'\Vert\mathsf Q)=O_C(k\log k).
\end{equation}
The estimate has the scale of the number of constraints times a logarithm, even though the probability density now lives in $k^2$ dimensions.

\section{A coordinate coupling}

\begin{lemma}
Let $\lambda$ be a probability law on the positive orthant in $\R^m$, absolutely continuous relative to a product probability $Q=\bigotimes_{i=1}^m Q_i$ with finite relative entropy. There is a coupling $(Z,W)$ of $\lambda,Q$ satisfying
\[
 \EE\#\{i:Z_i\ne W_i\}\le
 \sqrt{mD(\lambda\Vert Q)/2}.
\]
\end{lemma}

\begin{proof}
Reveal the coordinates in a fixed order. Given both histories up to step $i-1$, take a maximal coupling of the law of $Z_i$ conditional on its own history and the fixed law $Q_i$. One may sample their common part using the smaller density with respect to $Q_i$ and then, on the complementary event, sample the two disjoint residual laws. This prescription is measurable in the conditional densities. History values on null sets may be assigned the product transition.

At each step the second marginal is $Q_i$ independently of both histories. The first marginal has its prescribed conditional law. Hence this procedure gives the desired joint distribution. The mismatch probability at a step is the conditional total variation distance. By Pinsker's inequality it is at most the square root of half the conditional relative entropy. Taking expectations, summing and applying Cauchy--Schwarz gives the result by the chain rule for relative entropy.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:transport}]
Couple $\nu'$ to $\mathsf Q$ by the lemma, and denote the exponential sample by $W$. By \eqref{eq:thick} the expected number of mismatches is $O_C(k^{3/2}\sqrt{\log k})$. Clip $W$ at level $2L$ coordinatewise to obtain $W^b$. For large $k$, $Z$ is already below this level. Consequently
\begin{align*}
 \EE|Z-W^b|^2&\le4L^2\EE\#\{i:Z_i\ne W_i\},\\
 \EE|W^b-W|^2&=2m e^{-2L}.
\end{align*}
The last identity follows by integrating the exponential tail. Also $|Z-Y|\le1+1/k$. The triangle inequality in $L^2$ gives
\[
 W_2^2(\nu,\mathsf Q)=O_C(k^{3/2}\log^{9/2}k).
\]
A mismatch count alone cannot control a single exponential outlier. Clipping bounds the cost per mismatch and leaves a tail cost depending only on the exponential marginal.

Apply this argument separately to each measure in the proposition, then use the triangle inequality for the transportation distance. Both endpoints lie on the same convex polytope, so the final distance uses its intrinsic Euclidean metric.
\end{proof}

\chapter{Smoothing and the mixing threshold}\label{ch:finish}
\section{Heat flow from a singular law}

We spell out the analytic input with its normalization. On a closed bounded convex polytope with normalized relative volume $\pi$, write $S_t$ for the semigroup of the Neumann Laplacian. For $p>1$ and bounded nonnegative $f$ we use
\begin{equation}\label{eq:har}
 |S_tf(x)|^p\le S_t(f^p)(y)
 \exp\!\left(\frac{p|x-y|^2}{4(p-1)t}\right).
\end{equation}
This is the zero-curvature instance of Li's inequality \cite[Theorem 3.1]{li}. We give the details of the geometric hypotheses to cover corners as initial points.

The intrinsic metric is Euclidean since the body is convex. Relative volume has displacement-convex entropy by Euclidean displacement convexity: the straight-line transport interpolation of two laws supported on the body remains in the body. The constant normalization of volume adds a constant to the entropy. The Cheeger energy is half the usual integral of squared weak gradient. For the lower inequality restrict Lipschitz approximations to the interior and use weak lower semicontinuity. For the upper inequality approximate Sobolev functions by smooth restrictions, using extension from the Lipschitz domain and convolution. The boundary has zero relative volume. The energy is quadratic, giving the $\mathrm{RCD}(0,\infty)$ condition. The semigroup in \eqref{eq:har} is thus the weak Neumann heat flow already constructed. For continuous test functions the two continuous representatives agree everywhere by full support. At each fixed starting point and positive time these functions determine the transition law on the compact body. Thus the pointwise inequality also applies to bounded Borel functions of the reflected process, including starts at corners.

\begin{lemma}\label{lem:costent}
For any two initial laws on the polytope,
\[
 D(\nu S_t\Vert\gamma S_t)\le W_2^2(\nu,\gamma)/(4t).
\]
\end{lemma}
\begin{proof}
Apply \eqref{eq:har} to $f=e^{g/p}$ with bounded $g$. Taking logarithms and letting $p$ tend to infinity gives
\[
 S_tg(x)\le\log S_t e^g(y)+|x-y|^2/(4t).
\]
Integrate against any coupling of $\nu,\gamma$, use concavity of the logarithm, and minimize over the coupling. The supremum over $g$ in the variational formula for relative entropy gives the assertion.
\end{proof}

For comparison, the case $p=2$ of \eqref{eq:har}, integrated over $y$, bounds the $L^2(\pi)$ norm of the density from $x$ by $\exp(\mathrm{diam}(K)^2/(4t))$. Another time $u$ multiplies the centered norm by at most $\exp(-u/C_P)$. Choosing $t$ of order $\mathrm{diam}(K)\sqrt{C_P}$ and $u$ of the same order plus $O(C_P)$ gives a TV upper bound at time $O(\mathrm{diam}(K)\sqrt{C_P}+C_P)$.

\section{Three further time intervals}

We now work on $k\B$. Fix $0<\epsilon<1/8$, put
\[
 t_0=(1/2+\epsilon)k,\qquad u=\epsilon k.
\]
Our goal is uniform convergence of the distance to zero at $t_0+3u$. The precise number of intervals only affects the choice of $\epsilon$.

It helps to read the estimates backwards. To use the spectral gap for time $u$, we will truncate a density at $e^h$ with $h\ll u/C_P$. To lose little mass we also need the entropy to be $o(h)$. The first entropy bound of order $k\log k$ cannot guarantee both requirements. Transport followed by a second application of heat flow leaves room for $h=k^{3/4}$.

\flathead{First interval.}
By Proposition~\ref{prop:small}, for a fixed $C$ sufficiently large, the event $P(t_0)\le C\log k$ has probability $1-o(1)$. Condition the law at $t_0$ on that event and call the resulting law $\sigma$. The operation changes the law in TV by $o(1)$ uniformly in the initial table. Use the independent coupling with $\widehat\mu$. Since $q\le P$ and $\EE_{\widehat\mu}q\le2$,
\[
 W_2^2(\sigma,\widehat\mu)
 \le 2k^2(C\log k+2).
\]
Set $\nu=\sigma\widehat P_u$. By Lemma~\ref{lem:costent} and stationarity,
\[
 D(\nu\Vert\widehat\mu)=O_\epsilon(k\log k).
\]

\flathead{Restriction after evolution.}
Let $E=\{y:\max y_{ij}\le\log^2 k\}$. Its probabilities under $\nu$ and $\widehat\mu$ both tend to one. For the former use Proposition~\ref{prop:small} at $t_0+u$ and the fact that the first conditioning discarded $o(1)$ mass. For the latter use Lemma~\ref{lem:tail}. Denote conditional laws by subscripts. The chain rule gives
\[
 \nu(E)D(\nu_E\Vert\widehat\mu_E)
 \le D(\nu\Vert\widehat\mu).
\]
Changing the reference back to $\widehat\mu$ adds $-\log\widehat\mu(E)$. The two laws $\nu_E,\widehat\mu_E$ thus meet the hypotheses of Proposition~\ref{prop:transport}.

\flathead{Second interval.}
Write $\lambda=\nu_E\widehat P_u$, $\gamma=\widehat\mu_E\widehat P_u$. By positivity and invariance, $\gamma\le\widehat\mu/\widehat\mu(E)$. Consequently
\begin{align*}
 D(\lambda\Vert\widehat\mu)
 &\le D(\lambda\Vert\gamma)-\log\widehat\mu(E)\\
 &\le W_2^2(\nu_E,\widehat\mu_E)/(4u)-\log\widehat\mu(E)\\
 &=O_\epsilon(k^{1/2}\log^{9/2} k).
\end{align*}
The metric comparison concerns two laws on the polytope. The auxiliary exponential product law has disappeared before application of the heat inequality.

\flathead{Third interval.}
Let $f$ be the density of $\lambda$ relative to $\widehat\mu$ and put $h=k^{3/4}$, $b=f\one_{\{f\le e^h\}}$. Since $z\log z\ge-1/e$, the removed mass satisfies
\[
 a=\int(f-b)\dd\widehat\mu
 \le \frac{D(\lambda\Vert\widehat\mu)+1/e}{h}=o(1).
\]
The removed portion and a stationary portion of the same mass differ by at most $a$ in TV after any further evolution. For the rest, $\int b^2\dd\widehat\mu\le e^h$. Centering the density, using reversibility and applying Lemma~\ref{lem:gap} gives
\[
 \|\lambda\widehat P_u-\widehat\mu\|_{\tv}
 \le a+\tfrac12\exp(h/2-u/C_P)=o(1).
\]
Indeed $C_P=O(\log k)$ in this dilation, so $u/C_P$ dominates $h$. The two restrictions each cost $o(1)$ in TV and these errors can only decrease under subsequent transitions. This proves the claimed uniform bound for the original process.

\section{The continuous main theorem}

\begin{proof}[Proof of Theorem~\ref{th:square} and Corollary~\ref{co:ratio}]
For any $c>1/2$ choose $\epsilon$ small enough that $1/2+4\epsilon<c$. The time just treated in the $Y$ clock corresponds to $(1/2+4\epsilon)/k$ for $X$. Contraction in TV gives the upper half of the theorem. Lemma~\ref{lem:early} gives the lower half for $I$, hence also for the worst case.

For a fixed threshold $\alpha$, the two distances at $(1/2-\delta)/k$ and $(1/2+\delta)/k$ are eventually strictly on opposite sides of $\alpha$ for every fixed $0<\delta<1/2$. This sandwiches both mixing times. Taking ratios of the resulting positive asymptotic equivalents gives the corollary.
\end{proof}

\section{A bound on the window}

We verify the regularity requirements for Salez's estimate \cite[Theorem 1]{salez}. This step is independent of the proof of the location. In this section the body is $\B$.

For each fixed $k$ and $t>0$, \eqref{eq:har} gives a bounded map $P_t:L^2(\mu)\to L^\infty(\mu)$, with point evaluations defined everywhere. Let $h_t(x,\cdot)$ be the density representing evaluation at $x$. For two starting points the same inequality gives
\[
 \int\left(\frac{\dd P_t(x,\cdot)}{\dd P_t(y,\cdot)}-1\right)^2
 \dd P_t(y,\cdot)\le e^{|x-y|^2/(2t)}-1
\]
by duality. Hence $P_t$ sends bounded functions to Lipschitz functions. By splitting time and using symmetry, the kernel
\[
 h_t(x,y)=\langle h_{t/2}(x,\cdot),h_{t/2}(y,\cdot)\rangle_\mu
\]
is bounded and Lipschitz in both variables. For instance, a split into quarters first gives uniformly bounded densities at time $t/2$ by Cauchy--Schwarz. Transition laws at any positive time are mutually equivalent by \eqref{eq:har} and equivalent to $\mu$ by invariance. The inner product is strictly positive. Compactness gives a positive lower bound.

For fixed $x$, $f=h_t(x,\cdot)$ belongs to the generator domain by the spectral theorem applied after a half step in time. If $\Phi$ is smooth near the range of $f$, testing the weak equation against $\Phi'(f)$ times a test function gives
\[
 \Delta\Phi(f)=\Phi'(f)\Delta f+\Phi''(f)|\nabla f|^2.
\]
The right side belongs to $L^2$ by the Lipschitz bound. This verifies the chain rule and domain conditions also for $\log f$, squares and products of the required functions. For $g=\log f$ and $s>0$, $P_sg$ is Lipschitz by synchronous contraction and belongs to the generator domain by spectral calculus. The same weak chain rule puts $(P_sg)^2$ in that domain. At $s=0$ the preceding argument applies directly. Thus the generator definition of the squared gradient is valid on both sides of the curvature inequality.

The gradient bound
\[
 |\nabla P_tg|^2\le P_t|\nabla g|^2
\]
holds for Lipschitz $g$ by synchronous reflection. Indeed the endpoint difference is bounded by the initial displacement, and the terminal point has a density, so that $g$ is differentiable there almost surely. Apply the upper differential bound along any sequence of displacements, use the Lipschitz constant for domination, and apply Jensen. This gives the curvature inequality required for the logarithm of the density.

\begin{proof}[Proof of Corollary~\ref{co:window}]
Salez's bound for a fixed start with mixing time $\tau$ is
\[
 \tau(a)-\tau(1-a)\le
 \frac{3C_P}{a^3}+3\sqrt{C_P\tau(1-a)/a^3}.
\]
The right side increases with $\tau(1-a)$, so the same estimate applies to the worst times by taking the supremum after moving $\tau(1-a)$ to the right. Insert $C_P=O(\log k/k^2)$ and Theorem~\ref{th:square}.
\end{proof}

In particular, the existence of a transition in a vanishing relative time interval also follows from the general criterion and the early lower bound alone. Determining the leading constant in the location required the upper comparison.

\flathead{A sharper window with a stronger spectral input.}
If one uses the dimension-free isotropic Poincar\'e bound of Bizeul, Klartag and Lehec \cite[Theorem 1.1 and (3)]{bkl}, the covariance calculation of Lemma~\ref{lem:gap} gives $C_P=O(k^{-2})$ on $\B$. The same window inequality then gives $O_a(k^{-3/2})$. The proof of the mixing location above uses only the logarithmic bound.

\chapter{Paths on the lattice of tables}\label{ch:paths}
\section{Fixing the dimension}

From now on $k$ is fixed and $n$ tends to infinity unless a second limit is specified. Constants in this and the next three chapters may depend on $k$. We identify a lattice point $z$ with the scaled integer matrix $a/n$ and write
\[
 S_n=\{a/n:a\in\XX_{k,n}\},\quad
 M_n=|S_n|,\quad
 \mu_n=M_n^{-1}\sum_{z\in S_n}\delta_z.
\]
We use $K_n$ both for the original kernel and for its transport by scaling. Graph distances $\rho_n$ always count unit moves, even on $S_n$.

\begin{lemma}\label{lem:lattice}
The point sets $S_n$ have covering radius $O(1/n)$ in $\B$. We have $M_n\asymp n^d$ and $\mu_n\Rightarrow\mu$.
\end{lemma}
\begin{proof}
For $i,j<k$ put $b_{ij}=(e_i-e_k)(e_j-e_k)^\top$. Their upper left blocks are the coordinate vectors, and the row and column conditions determine the rest. They are a basis of $V\cap\Z^{k\times k}$ over the integers. If $\Lambda$ denotes this lattice, then
\[
 S_n=(I+n^{-1}\Lambda)\cap\B.
\]
Use a half-open fundamental parallelepiped about each lattice point. Its scaled diameter is bounded by $C/n$, and its relative volume is $v_\Lambda/n^d$ for a constant $v_\Lambda>0$. The union of the cells centered at $S_n$ differs from the polytope only within $C/n$ of its boundary. The volume of this layer is $O(1/n)$ since there are finitely many facets and the body is bounded.

Thus $M_nv_\Lambda/n^d$ tends to $\vol(\B)>0$. Integrating a continuous function by the same cells and using uniform continuity proves weak convergence. One can first extend the function by nearest-point projection onto the convex body.

For the covering assertion move a given $x\in\B$ to $(1-\eta)x+\eta U$ with $\eta=2Ck/n$ for all sufficiently large $n$. Every entry is at least $2C/n$. Rounding to the center of a lattice cell changes each entry by at most $C/n$, giving a feasible table. The entire displacement is $O(1/n)$.
\end{proof}

\section{Circulations and legal moves}

For the following construction use unscaled integer matrices $a,b$. Direct one unit of flow from a row to a column for each unit of $a_{ij}-b_{ij}>0$ and in the reverse direction for each unit of deficit. All vertex imbalances vanish. Following directed edges until a vertex repeats yields a directed simple cycle. Removing one unit along it preserves balance. Iteration decomposes the difference into cycles with no cancellation.

Index one such cycle so that its decrements are $(i_j,l_j)$ and its increments are $(i_j,l_{j+1})$, indices read modulo $r$. Every required decrement is present when the cycle is executed. A cycle with $r$ rows can be implemented in $r-1$ rectangle steps. Swap columns $l_1,l_2$ in rows $i_1,i_2$, moving the first unit to $(i_1,l_2)$ and leaving a unit at $(i_2,l_1)$. Swap this latter unit with $(i_3,l_3)$ and continue. The last unit arrives at $(i_r,l_1)$.

\fig{\begin{tikzpicture}[scale=.88]
\foreach \x/\p/\q/\r in {0/0/1/2,4.4/1/0/2,8.8/1/2/0}{
\begin{scope}[xshift=\x cm]
\draw[navy!40,step=.85] (0,0)grid(2.55,2.55);
\foreach \i/\j in {2/\p,1/\q,0/\r}{\fill[sea] (.425+.85*\j,.425+.85*\i) circle(.18);}
\end{scope}}
\draw[->,rust,thick] (2.8,1.25)--(4.1,1.25);
\draw[->,rust,thick] (7.2,1.25)--(8.5,1.25);
\end{tikzpicture}}{Implementing a three-row cycle by two rectangles. Only the units involved in the cycle are shown. The unit in the first column is passed along successive rows.}

The endpoint after each completed cycle lies coordinatewise between $a$ and $b$. In particular we have proved connectivity. The length of the resulting path is at most $\|a-b\|_1/2$, where $\|\cdot\|_1$ is the sum of absolute entries. A single step has Frobenius length two. Consequently
\begin{equation}\label{eq:metric}
 \tfrac12|a-b|\le \rho_n(a,b)\le\tfrac k2|a-b|.
\end{equation}
For two permutation matrices with disjoint supports, their multiples by $n$ are separated by Frobenius distance $n\sqrt{2k}$. Conversely every pair of tables has entrywise $\ell^1$ distance at most $2kn$. The preceding path bound therefore gives
\[
 n\sqrt{2k}/2\le \operatorname{diam}(\XX_{k,n},\rho_n)\le kn.
\]

\section{Approximation of segments}

Group the signed cycle matrices occurring in the decomposition by type $g$, and write $b-a=\sum_g m_g g$. The number of possible types depends only on $k$. For $0\le\theta\le1$ set
\[
 z_\theta(a,b)=a+\sum_g\lfloor\theta m_g\rfloor g .
\]
No coordinate changes sign relative to the desired displacement. The rounded point is an integer table and
\[
 |z_\theta(a,b)-(1-\theta)a-\theta b|\le C_k .
\]
Here $C_k$ may be taken as the sum of the lengths of the possible cycle matrices. Choose a decomposition once for each ordered pair so the rounding rule is fixed.

The point of grouping the cycles is that the rounding error is governed by the number of types. If each unit of a long cycle decomposition were rounded separately the accumulated error could grow with the margins. We will use this single bound both for counting points near a corner and for controlling the number of paths that pass through a given edge.

\chapter{Volume and local energy}
\section{Cardinalities of balls}

Write $B(x,r)$ for a closed graph ball measured in unscaled units. In this chapter the center is an integer table. Put $V(x,r)=|B(x,r)|$.

\begin{lemma}\label{lem:balls}
Uniformly over $n,x$ and $r\ge1$,
\[
 V(x,r)\asymp \min(r,n)^d.
\]
In particular $V(x,2r)\le C V(x,r)$ for all positive radii.
\end{lemma}
\begin{proof}
The upper bound follows from \eqref{eq:metric} and lattice counting, together with $M_n=O(n^d)$. For the lower bound choose $\theta=\min(1,cr/n)$ with $c$ small and positive. For any table $y$,
\[
 |z_\theta(x,y)-x|\le C_k+\theta n\sqrt{2k}.
\]
Use \eqref{eq:metric} and choose $c$ so the second term contributes at most $r/2$ to the graph distance. For $r$ above a constant the entire image lies in the ball. If two points have the same image, their distance in the ambient metric is at most $2C_k/\theta$. Each image therefore has at most $C'\theta^{-d}$ preimages by lattice counting. The conclusion follows from Lemma~\ref{lem:lattice}. For bounded $r$ the center alone suffices. Balls of radius below one are singletons, so the doubling statement extends to all radii.
\end{proof}

\section{A path count with a common subdivision}

For a set of vertices $Q$ put $f_Q=|Q|^{-1}\sum_Q f$. Let
\[
 \E_Q(f)=\sum_{\{a,b\}\subset Q:\ a\sim b}(f(a)-f(b))^2
\]
count each nonloop edge once. We first allow a large fixed dilation of the ball in the energy.

\begin{lemma}\label{lem:largepi}
There is a fixed $A\ge2$ such that for $Q=B(x,r)$ and $r\ge1$,
\[
 \sum_{a\in Q}|f(a)-f_Q|^2
 \le Cr^2\E_{B(x,Ar)}(f).
\]
\end{lemma}
\begin{proof}
For every ordered pair $a,b\in Q$ take the same number $m=\lceil r\rceil$ of subdivisions. Join the points $z_{j/m}(a,b)$ successively by shortest paths. Consecutive points differ by at most $2C_k+4r/m$ in Frobenius norm. Equation \eqref{eq:metric} gives a constant bound on the length of each piece. Each point of piece $j$ is within a constant $W$ of
\[
 (1-j/m)a+(j/m)b,\qquad 0\le j<m .
\]
The full path has length $O(r)$ and lies within $B(x,Ar)$ for a fixed $A$.

Fix an edge and an index $j$. If $j/m\le1/2$, fix $b$ and vary $a$. Any two possible $a$ for which the piece uses the edge are within $4W$ of one another, because their coefficients are at least $1/2$. Hence there are at most a constant number of choices. If $j/m>1/2$, fix $a$ instead. Counting multiplicity within each bounded piece, the number of uses is at most $C|Q|$ at each index, or $Cr|Q|$ in all.

Now use the identity
\[
 \sum_Q|f-f_Q|^2=
 \frac1{2|Q|}\sum_{a,b\in Q}(f(a)-f(b))^2 .
\]
Cauchy--Schwarz along a path costs a factor of at most $Cr$. Interchanging the sums and applying the edge count gives the result.
\end{proof}

\fig{\begin{tikzpicture}[scale=.95]
\draw[sea!20,line width=22pt,line cap=round](.6,.5)--(9,2.8);
\draw[navy,dashed](.6,.5)--(9,2.8);
\draw[sea,very thick](.6,.5)--(2,.5)--(2,1.1)--(3.4,1.1)--(3.4,1.6)--(5,1.6)--(5,2.05)--(6.5,2.05)--(6.5,2.5)--(8,2.5)--(8,2.8)--(9,2.8);
\fill[rust](.6,.5)circle(.08)node[left]{$a$};
\fill[rust](9,2.8)circle(.08)node[right]{$b$};
\draw[<->,rust] (4.5,1.25)--(4.5,1.95);
\node[below] at (4.5,1.18){\small bounded error};
\end{tikzpicture}}{Schematic view of the rounded path. Fixing the subdivision index fixes the coefficient of each endpoint, even when the individual pieces have different lengths.}

\section{Reducing the dilation to two}

The preceding argument constructs paths near Euclidean segments. The factor $A$ records the cost of realizing those paths in graph distance. To localize the estimate we use small overlapping balls whose dilations stay in the desired region. The two tasks are to control fluctuation inside each ball and to compare the averages of neighboring balls. The latter comparison uses only paths in the graph of centers, whose size is bounded independently of the margin.

\begin{proposition}\label{prop:graphpi}
For all $Q=B(x,r)$,
\[
 \sum_Q|f-f_Q|^2\le Cr^2\E_{B(x,2r)}(f).
\]
\end{proposition}
\begin{proof}
Let $s=r/(4A)$. Suppose first $s\ge2$. Choose a maximal set of centers in $Q$ with mutual distances greater than $s$, including $x$. The radius $s$ balls cover $Q$ and the radius $s/2$ balls about the centers are disjoint. By Lemma~\ref{lem:balls} the number of centers is bounded and every covering ball has size comparable to $|Q|$.

Connect centers at distance at most $3s$. The resulting graph is connected. Indeed, follow a shortest path from a center to $x$ within $Q$ and replace each point by a covering center, keeping the endpoints. Consecutive centers are at distance at most $2s+1$. Between any two centers a simple path in the center graph has bounded length.

Two adjacent covering balls are contained in the radius $4s$ ball about one center. Its dilation by $A$ is contained in $B(x,2r)$. By Jensen's inequality relative to the average over the $4s$ ball and Lemma~\ref{lem:largepi}, the squared difference of the two covering averages is at most
\[
 Cr^2\,\E_{B(x,2r)}(f)/|Q|.
\]
Summing along the bounded paths gives the same comparison with the covering average at $x$. Use the latter as a common constant, sum the individual within-ball estimates, and use that $f_Q$ minimizes the squared error on $Q$.

If $1\le r<8A$ there are boundedly many vertices in $Q$, and paths through its center give the bound directly. If $r<1$ the variance vanishes.
\end{proof}

\chapter{Compactness of the lattice heat kernels}
\section{Applying graph regularity}

The directed transition probability on any present nonloop edge is
\[
 p=\frac1{4\binom{k}{2}^2}=\frac1{k^2(k-1)^2}.
\]
The vertex measure for the symmetric weights $K_n$ is counting measure, since the row sums are one. Every vertex has a loop of weight at least $1/2$. Thus the weighted and unweighted edge energies are comparable with constants depending on $k$. Lemma~\ref{lem:balls} and Proposition~\ref{prop:graphpi} verify volume doubling and the ball Poincar\'e inequality at all radii. They continue to hold when the radius exceeds the diameter.

Delmotte's graph in \cite[Section 1.1]{del} has infinitely many vertices. To obtain constants uniform over our finite graphs we first introduce an independent walk on the integers. The extra coordinate will disappear from both estimates below.

\begin{lemma}[Transfer from an infinite product]\label{lem:transfer}
For $m\ge1$ and $r=\rho_n(z,w)\le m$ there are positive constants independent of $n$ such that
\[
 \frac{c e^{-C r^2/m}}{V(z,\sqrt m)}
 \le K_n^m(z,w)\le
 \frac{C e^{-c r^2/m}}{V(z,\sqrt m)} .
\]
For $r>m$ the transition probability is zero. The discrete parabolic Harnack inequality of \cite[Section 1.3]{del} also holds on these finite graphs with constants uniform in $n$ for fixed cylinder proportions.
\end{lemma}

\begin{proof}
On $\Z$ let $L$ have steps $-1,0,1$ with probabilities $1/4,1/2,1/4$. Use the simultaneous transition kernel
\[
 \widetilde K((x,i),(y,j))=K_n(x,y)L(i,j)
\]
on $S_n\times\Z$. It has symmetric weights, vertex measure one, uniformly bounded degree and positive weights at least $p/4$, including loops. Every path projects to paths in the two factors. Conversely, pad the shorter of two shortest paths with holding steps and run both together. The product distance is therefore
\[
 \widetilde\rho((x,i),(y,j))=\max\{\rho_n(x,y),|i-j|\}.
\]
This gives a connected infinite graph. Every ball is a product $B\times J$ of balls of the same radius $R$, so doubling follows from doubling in the two factors.

For a function $f$ on the product let $b_j$ be its mean over $B$ at height $j$, and $\bar b$ the mean of these numbers over $J$. The variance decomposition is
\begin{align*}
 \sum_{B\times J}|f-\bar b|^2
 &=\sum_{j\in J}\sum_{x\in B}|f(x,j)-b_j|^2\\
 &\quad+|B|\sum_{j\in J}|b_j-\bar b|^2 .
\end{align*}
Apply Proposition~\ref{prop:graphpi} to the first term at each height. For $R\ge1$ the interval variance in the second term is bounded by
\[
 C R^2\sum_{j,j+1\in J}|b_{j+1}-b_j|^2 .
\]
Indeed, average the squared differences over all pairs, telescope along the interval and use Cauchy--Schwarz with path length at most $2R$. Each edge occurs for at most $|J|^2$ ordered pairs and $|J|\le 3R$. Jensen's inequality bounds each squared mean difference by the mean of the squared vertical differences. All horizontal and vertical edges used here are present in the doubled product ball. Their weights are bounded below by $p/4$. For $R<1$ the variance vanishes. This verifies the weighted Poincar\'e inequality with constants independent of $n$.

Apply \cite[Theorems 1.7, 3.8 and 3.10]{del} to this infinite graph. The Gaussian bounds from $(z,0)$ to $(w,j)$ in $m$ steps have denominator
\[
 V(z,\sqrt m)(2\lfloor\sqrt m\rfloor+1)
\]
and exponential factor $\exp(-c\max\{r,|j|\}^2/m)$ with constants appropriate to each bound. Summing the product probabilities over $j$ gives exactly $K_n^m(z,w)$. For the upper bound use $\max\{r,|j|\}^2\ge(r^2+j^2)/2$ and sum the Gaussian in $j$, at cost $O(\sqrt m)$. For the lower bound keep only $|j|\le\lfloor\sqrt m\rfloor$. These endpoints are reachable since $r\le m$. The squared distance is at most $r^2+m$ and the number of retained terms cancels the interval factor in the denominator.

Finally, extend any local nonnegative solution of the discrete heat equation constantly in height, including the extra spatial layer needed for one step. Because $L$ has row sums one, this is a solution for $\widetilde K$. Apply the product Harnack inequality and compare points of height zero. The distances and the time separation condition at these points are exactly those in the finite graph.
\end{proof}

\section{Bounds at positive scaled times}

Define the density relative to $\mu_n$ by
\[
 H_m(z,w)=M_n K_n^m(z,w).
\]
For fixed $0<a<b$, when $an^2\le m\le bn^2$, the graph diameter is eventually smaller than $m$ and the balls at scale $\sqrt m$ contain a positive fraction of the vertices. Hence
\begin{equation}\label{eq:twoside}
 0<c_{a,b}\le H_m(z,w)\le C_{a,b}
\end{equation}
for all states and sufficiently large $n$.

\section{A bound at small times}

The upper estimate also yields a tail bound independent of the starting point. Partition the state space into shells of thickness $\sqrt m$ around $z$. On shell $j$ the exponential is at most $e^{-c j^2}$ and the volume ratio is bounded by $C(j+2)^d$. Consequently
\begin{equation}\label{eq:tailwalk}
 K_n^m(z,\{\rho_n(z,\cdot)>R\sqrt m\})
 \le C\sum_{j\ge\lfloor R\rfloor}(j+2)^d e^{-cj^2}.
\end{equation}
This works for $m=1$ as well as for $m$ of diffusive order. For small $m$ some shells beyond the maximal reachable distance are empty.

\section{Time regularity}

Since $K_n$ is half-lazy and symmetric, its spectrum lies in $[0,1]$. For $l=\lfloor m/3\rfloor$, write the one-step difference as the kernel of
\[
 K_n^l\, K_n^{m-2l}(K_n-I)\, K_n^l .
\]
In $L^2(\mu_n)$ the evaluation vector after $l$ steps has squared norm $H_{2l}(z,z)$. Cauchy--Schwarz and the spectral theorem give
\begin{align*}
 |H_{m+1}(z,w)-H_m(z,w)|
 &\le\sqrt{H_{2l}(z,z)H_{2l}(w,w)}\\
 &\quad{}\times\max_{0\le q\le1}q^{m-2l}(1-q).
\end{align*}
The scalar maximum is at most $1/(m-2l+1)$. On each compact interval of positive scaled times, \eqref{eq:twoside} yields $O_{a,b}(n^{-2})$ for this difference. Summing controls increments of the time argument with at most one additional step from the floor function.

\section{Spatial regularity}

Fix the other kernel variable $w$. Write $u(j,z)=H_j(z,w)$, a discrete heat solution. Consider a cylinder with terminal time $m$, spatial radius $R$ and time depth $R^2$. Work first with large integer $R$ and an initial cylinder whose times lie in a compact positive scaled interval.

Write $q=\lfloor R/2\rfloor$. Apply Lemma~\ref{lem:transfer} to the two differences between $u$ and its extrema on the large cylinder, taking both differences nonnegative. A positive constant may first be added and then sent to zero. The smaller cylinder starts at $m-q^2$ and has radius $q$. Since $q+1\le R$, the extra spatial layer lies inside the large cylinder.

Use the proportions $(1/2,1/4,1/2,3/4,1)$ in the discrete convention of \cite[pp.~188--189]{del}. The spatial comparison ball has radius $q/2$. The early and late bands consist of integer times in the closed intervals
\[
 [m-3q^2/4,m-q^2/2],\qquad [m-q^2/4,m].
\]
For $q\ge4$ the time separation is at least $q^2/4\ge q$, sufficient for any two comparison points. At a point of the early band one of the two differences is at least half the large oscillation. Harnack bounds that difference below throughout the late band by the large oscillation divided by $2C_H$. This band includes the full terminal cylinder of radius $\lfloor R/8\rfloor$. Its oscillation thus contracts by a factor at most $1-1/(2C_H)$.

\fig{\begin{tikzpicture}[xscale=.95,yscale=.8]
\draw[navy](0,0)rectangle(9,4);
\draw[navy,dashed](6,1)rectangle(9,3);
\fill[sea!22](6.75,1.5)rectangle(7.5,2.5);
\fill[rust!20](8.25,1.5)rectangle(9,2.5);
\draw[navy,->](0,-.35)--(9.5,-.35)node[right]{$j$};
\node[below] at (8.9,-.35){$m$};
\node[sea] at (6.9,3.48){\small early};
\node[rust] at (8.6,3.48){\small late};
\end{tikzpicture}}{Nested cylinders for oscillation decay, drawn schematically. The vertical coordinate represents distance from a fixed spatial center.}

Iterate from radius comparable to $n$, small enough that the initial time is still at least $an^2/2$, down to a radius comparable to $1+\rho_n(z,z')$. For distances already larger than the initial radius use the uniform bound. This gives some $\beta>0$ with
\[
 |H_m(z,w)-H_m(z',w)|
 \le C_{a,b}\left(\frac{1+\rho_n(z,z')}{n}\right)^\beta .
\]
Reversibility gives the same estimate in the other variable.

\section{Passage to a continuous kernel}

By \eqref{eq:metric}, the spatial modulus just proved tends to zero when the distance between scaled points tends to zero and $n$ grows. Choose approximating lattice points for a countable dense subset of $\B$ and first extract limits at those points and rational times. The time and space bounds extend the limit to a continuous function and give uniform convergence on lattice points in each compact interval of positive times by a finite net.

Thus from any sequence one can extract a subsequence and a kernel $h(t,z,w)$ satisfying
\[
 \sup_{\substack{a\le t\le b\\z,w\in S_n}}
 |H_{\lfloor n^2t\rfloor}(z,w)-h(t,z,w)|\to0 .
\]
The same subsequence works on all such intervals by diagonalization. Symmetry, total mass and the semigroup law pass to the limit by weak convergence of $\mu_n$ and the one-step bound. Identification of this kernel requires a boundary argument.

\chapter{Identifying the boundary condition}
\section{The discrete energy}

Let $\mathcal R$ consist of the $\binom{k}{2}^2$ rectangles
\[
 g=(e_i-e_j)(e_l-e_m)^\top,\qquad i<j,\quad l<m .
\]
There is one orientation per rectangle. For a function on $S_n$ define
\[
 D_g^n f(z)=
 \begin{cases}
 n(f(z+g/n)-f(z))&z+g/n\in S_n,\\
 0&\text{otherwise}.
 \end{cases}
\]
Only in this discrete difference do we set the derivative to zero on a missing edge. The limiting test functions will be unrestricted on the boundary.

\begin{lemma}\label{lem:energy}
For functions $f,h$ on $S_n$,
\[
 n^2\langle f,(I-K_n)h\rangle_{\mu_n}
 =p\sum_{g\in\mathcal R}\langle D_g^n f,D_g^n h\rangle_{\mu_n}.
\]
In the tangent space,
\[
 p\sum_{g\in\mathcal R}g\otimes g=d^{-1}I_V .
\]
\end{lemma}
\begin{proof}
Symmetry writes the left side as half the sum over directed edges of the products of increments times the scaled conductance. The two orientations give identical contributions, leaving the factor $p$. The matrix of the quadratic form $\sum_{i<j}(w_i-w_j)^2$ is $kI-\J$. Its tensor product with itself is $k^2\Pi$ in matrix coordinates. Multiplication by $p=1/(k^2(k-1)^2)$ proves the second identity.
\end{proof}

For smooth $f$ restricted to the grid, the energy is bounded by a constant depending on $k$ and the gradient bound. A separate consistency check in the relative interior gives
\[
 n^2(K_n-I)f\longrightarrow d^{-1}\Delta f.
\]
At a face a first-order term can remain because of rejected steps. We identify the operator at the boundary through the symmetric form.

\section{Weak derivatives of evolving data}

Choose $f$ smooth on a neighborhood in the affine hull and set
\[
 u_n(t,z)=K_n^{\lfloor n^2t\rfloor}f(z).
\]
On a kernel subsequence as in the preceding compactness argument the limit at positive times is
\[
 u(t,z)=\int_{\B} h(t,z,w)f(w)\dd\mu(w).
\]
Convergence is uniform over $S_n$ on compact positive time intervals. This follows from uniform kernel convergence and weak convergence of the measures, using a finite net of the continuous functions of $w$ parametrized by $t,z$.

The discrete energies of $u_n(t)$ are bounded uniformly in $n,t$ by the initial energies, by the spectral theorem. Fix $T>0$. For each $g$ the measures
\[
 D_g^n u_n(t,z)\dd\mu_n(z)\dd t
\]
have bounded total variation on $[0,T]\times\B$. After further extraction they converge weakly to signed measures. Against a continuous function $\psi$ the absolute value of each limit functional is bounded by
\[
 C\left(\int_0^T\int_{\B} |\psi|^2\dd\mu\dd t\right)^{1/2}.
\]
This follows from Cauchy--Schwarz and weak convergence of the product measures. The limit is therefore represented by an $L^2$ density.

For a smooth test compactly supported in the relative interior and away from the time endpoints, shifting by $g/n$ in the lattice sum gives
\[
 \int D_g^nu_n\,\psi\dd\mu_n
 =-\int u_n\, n(\psi(z)-\psi(z-g/n))\dd\mu_n
\]
for large $n$. There is no boundary term on this support. The right side, integrated in time, identifies the limit density as $\partial_g u$. Relative boundary has zero volume, and $\mathcal R$ spans $V$, so $u\in L^2([0,T],H^1(\B))$.

\section{Testing up to the faces}

Take a smooth time-dependent test function $\phi$ on the closed body with $\phi(T)=0$. In the energy pairing one may replace $D_g^n\phi$ by $\partial_g\phi$ with error tending to zero. On a valid edge the difference is $O(1/n)$, uniformly. On an invalid edge $D_g^nu_n$ is zero. This argument uses only bounded energy and never assumes that the energy of $u_n$ in a thin layer is negligible.

The two uses of test functions have different purposes. Interior tests identify the density of the limiting differences. The $L^2$ bound rules out a separate part of that limit supported on a face. We can therefore pair the differences with a smooth gradient all the way to the boundary. If we also required the heat equation tests to vanish there, we would lose the information that determines the flux.

To make the time scaling explicit put $\delta=n^{-2}$, $u_j=K_n^j f$, $\phi_j=\phi(j\delta,\cdot)$. The exact one-step relation is
\[
 \langle u_{j+1}-u_j,\phi_j\rangle_{\mu_n}
 =-\delta p\sum_g\langle D_g^n u_j,D_g^n\phi_j\rangle_{\mu_n}.
\]
Summing for $j=0,\ldots,m-1$ gives on the left
\begin{align*}
 \langle u_m,\phi_{m-1}\rangle_{\mu_n}
 &-\langle f,\phi_0\rangle_{\mu_n}\\
 &-\sum_{j=1}^{m-1}\langle u_j,\phi_j-\phi_{j-1}\rangle_{\mu_n}.
\end{align*}
Choose $m=\lfloor T/\delta\rfloor$. The terminal term tends to zero. Uniform boundedness of $u_n$ controls the time integral near zero, and the energy bound controls the gradient pairing on the same interval. Smoothness of $\phi$ permits shifting its time argument by one mesh step. Passing to the limit using Lemma~\ref{lem:energy} gives
\begin{equation}\label{eq:weak}
 \begin{split}
 -\int_0^T\langle u,\partial_t\phi\rangle_\mu\dd t
 &+\frac1d\int_0^T\langle\nabla u,\nabla\phi\rangle_\mu\dd t\\
 &=\langle f,\phi(0)\rangle_\mu .
 \end{split}
\end{equation}
This is the weak Neumann equation. In particular there is no extra surface measure carrying a holding time in the limit.

\section{Uniqueness of the kernel}

For the difference $w$ of two solutions of \eqref{eq:weak}, use the test $\phi(t)=\int_t^T w(s)\dd s$. To justify it, approximate $w$ in $L^2([0,T],H^1)$ by smooth functions, then take their integrals from $t$ to $T$. Smooth spatial approximation holds by extension and convolution, or by contraction towards the barycenter before convolution. Both the test gradients and the time derivatives converge in the needed spaces. The result is
\[
 \int_0^T\|w(t)\|_2^2\dd t+
 \frac1{2d}\left\|\int_0^T\nabla w(t)\dd t\right\|_2^2=0 .
\]
The semigroup $P_{t/d}$ of Chapter~\ref{ch:brown} solves the equation. Thus $u(t,z)=P_{t/d}f(z)$ almost everywhere and then everywhere at positive times by continuity and full support. Smooth functions are uniformly dense in continuous functions on $\B$, so the kernel is uniquely determined. Every extracted subsequence has this same limit. In terms of the continuous density $h_s(z,w)$ of Chapter~\ref{ch:finish}, we have proved
\[
 \sup_{a\le t\le b,\ z,w\in S_n}
 |H_{\lfloor n^2t\rfloor}(z,w)-h_{t/d}(z,w)|\to0
\]
for all $0<a<b<\infty$. This holds for rows starting on any face, including a prescribed permutation vertex.

\chapter{Profiles, thresholds and examples}\label{ch:profile}
\section{All starting points and all times}

At a lattice point $z$ the stationary distance is
\[
 D_n(nz,m)=\frac12\int_{S_n}|H_m(z,w)-1|\dd\mu_n(w).
\]
For $m=\lfloor n^2t\rfloor$, the result of the preceding chapter shows convergence to $F_k(z,t/d)$ uniformly on compact positive time intervals. To replace the lattice integral by a volume integral, take a finite uniform net in the compact family
\[
 \{w\mapsto |h_{t/d}(z,w)-1|:z\in\B,\ a\le t\le b\}.
\]
On each member of the finite net weak convergence suffices.

\flathead{Small times.}
Let $\eta>0$. A Frobenius ball of radius $\eta$ in scaled coordinates has $\mu_n$-mass at most $C(\eta+1/n)^d$ by lattice counting. Its complement has graph distance greater than $n\eta/2$ from the center since the original step length is two. For $1\le m\le n^2t$ the upper bound in \eqref{eq:tailwalk} applies with $R=\eta/(2\sqrt t)$. For $m=0$ the probability outside the ball is zero.

Choose $\eta$ small and then $t$ small. Testing the ball shows that all the discrete distances on this initial time interval are arbitrarily close to one for large $n$. The continuous distances obey the same conclusion by convergence at each fixed positive time, the density of lattice points and continuity in the starting point. At time zero the discrete distance is $1-1/M_n$.

\flathead{Large times.}
Fix $s>0$. The positive minimum of $h_s$ on the compact product provides $0<c_s<1$ such that $P_s(z,\cdot)\ge c_s\mu$ for every $z$. Subtract this common mass and normalize to obtain
\[
 F_k(z,t+s)\le(1-c_s) F_k(z,t).
\]
Iteration gives uniform convergence to zero. Choose a fixed large time at which the limiting distances are small and apply the compact-interval result there. Monotonicity bounds all later discrete distances. The first assertion of Theorem~\ref{th:profile} follows.

\section{Crossing a fixed threshold}

Strict decrease for a specified start requires ruling out exact stationarity at a finite time. If $F_k(z,t)=0$ at positive time, continuity in $w$ gives $h_t(z,w)=1$ everywhere. In particular
\[
 0=h_t(z,z)-1=\int_{\B} (h_{t/2}(z,w)-1)^2\dd\mu(w).
\]
Thus the same row is stationary at half the time. Iteration contradicts the estimate near zero. The contraction just proved now implies strict decrease, for every row and for the supremum. This also explains why an average over starting states would be inadequate for the vertex conclusion.

\begin{proof}[Completion of Theorem~\ref{th:profile}]
For fixed $\alpha$ the equation $F_k(z,s)=\alpha$ has exactly one solution $\tau_k(z,\alpha)$. These solutions lie in a common compact subinterval of $(0,\infty)$ and are continuous in $z$, by subsequence compactness and uniqueness.

Set $b(z)=d\tau_k(z,\alpha)$. For $0<\eta<\min b$ the functions $F_k(z,(b(z)-\eta)/d)-\alpha$ and $\alpha-F_k(z,(b(z)+\eta)/d)$ have positive minima. The uniform convergence of profiles brackets every discrete crossing between the two corresponding rounded times, up to one step. Letting $\eta$ go to zero proves the second assertion.
\end{proof}

\section{Order of limits}

\begin{proof}[Proof of Theorem~\ref{th:discrete}]
Taking the maximum on the dense grids and evaluating at the particular grid point $I$ gives
\[
 \lim_{n\to\infty}T_{k,n}^\sigma(\alpha)/n^2
 =d\tau_k^\sigma(\alpha),\qquad \sigma\in\{I,*\}.
\]
The passage to a maximum uses continuity of the threshold function. Dividing by $k$ gives $(d/k^2)k\tau_k^\sigma(\alpha)$ on the right. Since $d/k^2\to1$, Theorem~\ref{th:square} applies.

At $\lfloor ckn^2\rfloor$ steps the corresponding heat time is $ck/d$. Multiplying by $k$ gives $ck^2/d\to c$. For $c\ne1/2$ we can bracket this last number between two fixed points on the same side of $1/2$. The profile conclusion follows by monotonicity.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:obstruction}]
Use $n=k$. For an unscaled table $a$ put $W=k^2-\tr a$ and let $S$ be the number of positive cells. Every positive off-diagonal entry contributes at least one to $W$, so $S\le k+W$.

A signed rectangle is specified by the unordered pair of cells to be decreased, in distinct rows and columns. For a legal proposal these cells are positive. The sum over legal proposals of the number of decremented diagonal entries is at most $kS$ by counting the chosen diagonal cell first. Write $D=k^2(k-1)^2$. Each proposal has probability $1/D$, and increases to the trace only help the upper bound. Hence
\[
 \EE[W_{j+1}-W_j\mid a_j]\le k(k+W_j)/D .
\]
Since $W_0=0$, iteration gives $\EE(k+W_j)\le k e^{kj/D}$. At the time in the proposition this is $k^{2-\delta+o(1)}=o(k^2)$. With probability tending to one, the trace exceeds $k^2/2$. At stationarity its expectation is $k$, so the probability of the same event is at most $2/k$. This proves the asserted separation and divergence.
\end{proof}

\section{The segment revisited}

\begin{proof}[Proof of Proposition~\ref{prop:segment}]
The derivative of $x(u)$ has length two. In arclength the Neumann eigenfunctions are the constant and the functions $\sqrt2\cos(j\pi u)$ for $j\ge1$ with respect to normalized volume. The eigenvalues of the negative generator are $j^2\pi^2/4$. The expansion gives the stated density.

To see endpoint maximality, let $g_t$ be the heat kernel from zero on the circle of circumference two for generator $\partial_u^2/4$, relative to uniform probability. Its Fourier expansion has constant term one and cosine coefficients $2e^{-j^2\pi^2t/4}$. The interval kernel from $u$, as a function of $w$, is
\[
 \tfrac12\{g_t(w-u)+g_t(w+u)\}.
\]
This is even and periodic, so its TV distance to the constant density can be computed on the full circle. Convexity and translation invariance bound it by the distance of $g_t$ from one. At $u=0$ the two terms coincide and equality holds. Symmetry gives the other endpoint.

For the finite path, use the vectors
\[
 f_j(l)=\cos\big(j\pi(l+1/2)/(n+1)\big),
 \quad 0\le l\le n .
\]
At an interior site the averaging weights $1/4,1/2,1/4$ yield the multiplier $(1+\cos(j\pi/(n+1)))/2$. The same calculation holds at either endpoint by extending the vector to the adjacent ghost site with the endpoint value. The multipliers are distinct for $j=0,\ldots,n$ and give the full spectrum.
\end{proof}

For instance the inverse gap at $k=2$ is $\csc^2(\pi/(2(n+1)))$. Its ratio to $n^2$ tends to $4/\pi^2$, the reciprocal of the first nonzero Neumann eigenvalue on the induced segment. This check uses the exact holding weights at both endpoints.

\chapter{The diagonal statistic}
Write $F$ for the sum of the distinguished $k$ diagonal cells and $W=k^2-F$. At the chosen initial state $W_0=0$. The total mass outside those diagonal cells is $B+W$, so at most $k+B+W$ entries are positive.

A proposal can decrease $F$ only if one of its two decreasing entries is a distinguished diagonal cell. Choose that cell in at most $k$ ways and the other decreasing entry among the positive cells. Two decreasing cells in distinct rows and columns determine one signed rectangle. If both are distinguished diagonal cells, the count includes both orders and thus pays for a possible loss of two. Discarding all increases of $F$ gives
\[
 \mathbb E[W_{j+1}-W_j\mid X_j]\le pk(k+B+W_j).
\]
Iteration yields $\mathbb E W_j\le(k+B)((1+pk)^j-1)$. At stationarity the distinguished columns are exchangeable. Each distinguished row has total $k$, so its expected diagonal entry is at most one. Hence $\mathbb E_\pi F\le k$. Apply Markov's inequality to $W_j$ and to the stationary $F$ to obtain
\[
 \mathbb P(F_j> k^2/2)-\pi(F>k^2/2)
 \ge 1-2\mathbb E W_j/k^2-2/k .
\]
This proves the distance bound. Solving it at $j=T(\eps)$ gives the finite-time inequality. The numerator is at least $\eta\log k-O(1)$ and the denominator is asymptotic to $1/(r^2s^2k^3)$ under the stated growth assumptions.

\appendix
\phantomsection\addcontentsline{toc}{part}{Appendices}
\chapter{Coordinates, clocks and normalizations}\label{clocks}
\section{Notation used in the limit argument}
The geometric estimates concern a single finite graph. The diffusion argument concerns an entire family. To avoid confusing the move list with a lattice basis, use the following correspondences when passing between them.

\tab{\begin{tabular}{@{}p{.23\linewidth}p{.67\linewidth}@{}}
\toprule
Symbol&Meaning in the limit argument\\\midrule
$F_L,M,\mu_L$&Fiber, number of states and uniform probability.\\
$\cB,s,p$&One move per sign pair, list length and probability of one signed proposal.\\
$L,V,K$&Spatial denominator, limiting span and translated body.\\
$B,U$&Longitudinal lattice basis and its complement in the integer kernel.\\
$j,a$&Longitudinal position and transverse label, before rescaling.\\
$D,\nu_D$&Intrinsic body and normalized Lebesgue measure in the $j/L$ chart.\\
$S,h,w$&Label set, its cardinality and one plus its maximum radius.\\
$I,H$&Indices identically tight after scaling and indices of bounded unscaled maxima.\\
$Y$&Joint set of values on $H$.\\
$q_e,T_L^{\rm cell}$&Corrected increment and intrinsic matrix at finite width.\\
$C$&Ambient effective matrix on $V$.\\
\bottomrule\end{tabular}}{The set $H$ can be strictly smaller than $I$. A coordinate of maximum $\lfloor\sqrt L\rfloor$ belongs to $I$ and lies outside $H$.}

\section{Counting directed proposals}
Let $p_g$ be the probability of a fixed sign of $g$, equal for the two signs. For counting probability the identity is
\begin{align*}
 \langle f,(I-P)f\rangle_\mu
 &=\frac1{2M}\sum_{x,y}P(x,y)(f(y)-f(x))^2\\
 &=\frac1M\sum_{g\in\cB}p_g
      \sum_{x:\,x,x+g\in F}(f(x+g)-f(x))^2 .
\end{align*}
In the first line $P(x,x)$ contains both forced holding and rejected proposals. Neither contributes a squared difference. In the second line there is a single representative of each undirected edge. With $p_g=1/(4s)$ the total signed attempt probability is $1/2$. If the same proposal is listed more than once, combine its weights before using a simple graph.

A move with $g_H=0$ may contribute at every label. Its gradient term in the label coordinate vanishes but the term $\lambda^\top g$ remains. Deleting all loops of the label graph can therefore destroy the entire macroscopic form. In the full-dimensional case the graph has just one vertex and every surviving edge is such a loop.

\section{What changes under a chart}
Write a linear chart as $x=Bz$ and put $G=B^\top B$. A scalar function with intrinsic gradient $\xi$ has tangent gradient $BG^{-1}\xi$, since this is the unique vector in the span pairing with $Bv$ as $\xi^\top v$. If the intrinsic energy matrix is $T$, the ambient matrix $BTB^\top$ satisfies
\[
 (BG^{-1}\xi)^\top BTB^\top(BG^{-1}\xi)=\xi^\top T\xi .
\]
In particular an ambient scalar $D_0 I_V$ corresponds to intrinsic matrix $D_0G^{-1}$. A change of lattice basis to $BR$ replaces $T$ by $R^{-1}TR^{-\top}$. It leaves $C$ invariant. The volume Jacobian is constant, so no extra determinant multiplies the probability energy.

For a $2\times2$ table with fixed margins the free-cell direction has four entries of magnitude one. Its Gram matrix is the scalar four. Hence unit Frobenius speed gives coefficient $1/4$ for the free cell. For the intrinsic position in a two-site particle chain the direction is $(1,-1)$ and its Gram matrix is two. Frobenius and free-coordinate speeds differ by a factor of two in that example.

\section{Three different rescalings}
Changing the denominator from $L$ to $aL$ divides the numerical time coefficient by $a^2$. Multiplying a continuous generator by $a$ divides the time by $a$. Replacing normalized volume by ordinary Lebesgue measure changes the density by the reciprocal volume and leaves the TV distance unchanged. These are separate transformations.

\tab{\begin{tabular}{@{}lcc@{}}
\toprule
Family&Total&$T/n^2$ divided by $T/N^2$\\\midrule
Triangle&$N=3n$&$9$\\
Hexagon&$N=6n$&$36$\\
Equal square&$N=kn$&$k^2$\\
Binary design&$N=8n$&$64$\\
\bottomrule\end{tabular}}{Here $n$ is the small row margin of the triangle, the common column margin divided by two in the hexagon, the common margin of the square, or half the design index.}

A useful check on the time convention comes from a Poisson number of steps with mean $t$. Its transition operator is $e^{-t(I-P)}$, by summing the Poisson series. At the diffusive scale this gives the same limiting operator as the discrete walk. The probability of holding at the current site should not be removed by conditioning on a successful step. The latter produces a state-dependent clock and generally changes equilibrium.

\section{Changing the accuracy}
A comparison at $\eps=1/4$ on a fixed geometry uses the full heat profile. For very small $\eps$ the leading coefficient of $\log(1/\eps)$ is determined by the positive spectral gap. The two are related but have different units as reported in numerical tables. For example, in the interval of Chapter~\ref{old22} the scaled relaxation time is $4/\pi^2$ and the scaled quarter time is $4H(1/4)$. The first-mode coefficient in the distance is $2/\pi$, which already changes the level equation if only that mode is retained.

A generator convention of $\Delta/2$ in place of $\Delta$ multiplies both continuous times by two. Using $L+1$ instead of $L$ for the number of lattice intervals leaves leading limits unchanged but introduces an error of relative order $L^{-1}$. Chapter~\ref{stripend} keeps this term in the error estimate.

\chapter{Numerical comparison for the triangle}\label{trianglecert}
On the time scale $N^2$, the torus obtained by six reflections has Fourier multipliers $\exp(-2\pi^2 t Q)$, with $Q=h^2+hl+l^2$. Its TV distance equals
\[
 \int_{[0,1]^2}\left|\sum_{(h,l)}e^{-2\pi^2tQ}
 \cos(2\pi(hu+lv))\right|\,du\,dv ,
\]
where one term per opposite pair of nonzero frequencies is taken. The factor two from pairing cancels the TV factor $1/2$. The accompanying program \texttt{check\_triangle.py} evaluates both sides of the bracket in Chapter~\ref{tri}. It retains the 30 pairs with $Q\le16$ and uses a periodic midpoint grid of side $2^{16}$.

\para{Tail.}
At both endpoints $q=e^{-2\pi^2 t}<1/4$. The excluded frequencies inside the box $\max(|h|,|l|)\le4$ have $Q\ge19$. On the shell of radius $a\ge5$, the $4a$ pairs have $Q\ge3a^2/4$. The ratio of successive shell bounds is below $10^{-3}$, so the tail is bounded by
\[
 40\cdot4^{-19}+20\cdot4^{-75/4}(1000/999)<2.49\cdot10^{-10}.
\]

\para{Quadrature.}
For a one-dimensional slice $g$ of the truncated sum, the distributional second derivative of $|g|$ has total variation at most $2\int|g''|$. Indeed its singular part consists of nonnegative jumps at zeros, and its total mass over the circle is zero. The periodic trapezoidal kernel on an interval $[a,b]$ between adjacent grid points is $(x-a)(b-x)/2$. Subtracting $1/(16R^2)$ from this kernel preserves the error integral and bounds its absolute value by $1/(16R^2)$, where $R=65536$. Summing $h^2 4^{-Q}$ over the retained pairs gives $84124969/134217728<0.627$. Applying the estimate in each variable gives a combined bound
\[
 4(2\pi)^2(0.627)/(16R^2)<1.45\cdot10^{-9}.
\]
\para{Evaluation.}
The program averages a square of grid points before taking the absolute value only if the block has constant sign. For a block of side $s$ grid points its oscillation is at most $2\pi(1.2)s/R$, by summing $(|h|+|l|)4^{-Q}$. The test uses the larger threshold $8s/R$. Signed block averages are products of cosine factors obtained by bisecting each coordinate.

The internal scale is $10^{32}$. For arguments of magnitude below 24 the Taylor remainder is bounded by $24^{121}/121!$. Each floor error in the recurrence propagates by at most $e^{24}$, so the 120 steps and argument rounding together cost less than $4\cdot10^{-20}$ per function evaluation. To make the rounding bound explicit, let $B=10^{32}$. Replacing $\pi$ by its lower prefix and flooring the argument changes a cosine argument by at most $2/B$ and an exponential argument by at most $16/B$, using $2dt\le 32(0.072)$ for $d=Q\le16$. Both functions have derivative bounded by one on the relevant arguments (using $e^{-x}$ for $x\ge0$). Thus the sum of argument, truncation and recurrence errors is at most
\[
 16/B+2\cdot10^{-34}+120e^{24}/B<4\cdot10^{-20}.
\]
The final table uses scale $10^{14}$. Allowing $2\cdot10^{-18}$ for the products of at most 32 cosine factors and rounding the table entries gives absolute error below $1.6\cdot10^{-13}$ in each block average, well inside the sign-test margin. The same bound holds after averaging the blocks by area. Adding the three error bounds gives less than $1.70\cdot10^{-9}$.
\section{Reconstructing the arithmetic}
The endpoint certificate consists of two integer sums and rational inequalities. For each integer $t_0$ in the first column below, $t=t_0/10^9$. The program forms an integer $S$ so the reported approximation to the distance minus the threshold is
\[
 D_{\rm grid}=\frac{S}{10^{14}10^{32}65536^2}-\frac14 .
\]
The final comparison uses this fraction exactly. The floating-point display is only for reading.

\begin{center}
\begin{tabular}{rr}
\toprule
$t_0$&$10^9 D_{\rm grid}$ rounded\\\midrule
71266462&$+2.9796321763$\\
71266463&$-1.8334769219$\\
\bottomrule
\end{tabular}
\end{center}

The test requires signed magnitude greater than $1.75\cdot10^{-9}$ at each end. After subtracting the analytic error allowance $1.70\cdot10^{-9}$, a positive margin remains even using only the rational assertion. The exact sums, split across lines after 28 digits, are
\begin{center}
\begin{tabular}{rl}
lower&\texttt{1073741836797422751448338346}\\
&\texttt{6484827197183709612272452608}\\
upper&\texttt{1073741816125276582626015867}\\
&\texttt{9644275431715161817481839312}
\end{tabular}
\end{center}

\section{Indexing the blocks}
Let $R=2^{16}$ and $M=2R$. A grid of midpoints in one coordinate is represented by the odd residues modulo $M$. A block of $s$ consecutive midpoints has center $i/M$. Its two children have centers $(i\pm s/2)/M$. The root has $s=R$ and $i=R$. After all subdivisions the centers are odd, so the leaves are exactly the desired grid. In two coordinates use four children with independent signs. A block of side $s$ contributes $s^2$ points.

For a frequency $h$ the average of the two complex phases in the children is the phase at the parent multiplied by $\cos(2\pi h(s/2)/M)$. Iteration produces the stored products of cosines. In two variables the factors multiply. The table $W$ contains the rounded product of the exponential multiplier and the phase cosine. Since $M$ is a power of two, reduction modulo $M$ can be implemented by a mask even for a negative frequency. Choosing the second frequency positive, or zero with positive first frequency, retains precisely one member per opposite pair.

\section{Why the early termination is safe}
Let $b$ denote the signed average over a block and $\widehat b$ its computed value. Every grid value differs from $b$ by at most the oscillation bound $2\pi(1.2)s/R$. If $|\widehat b|>8s/R$, the difference between the two thresholds is at least $(8-2.4\pi)/R$. This exceeds the rounding allowance. Every grid value has the same sign, hence the mean absolute value is $|b|$. A singleton requires no test. Splitting preserves the sum of block areas. The resulting absolute error is bounded by the maximum block error independently of the number of visited nodes.

The Taylor recurrence for the exponential uses the alternating series of $e^{-x}$ through degree 120. For cosine it advances by two degrees at a time. In an error starting at degree $j$, the product of subsequent ratios through the next $l$ degrees is at most $24^l/l!$. Summing these bounds gives the propagation factor used above. The first assertions enclose $\pi$ using the alternating arctangent expansions in Machin's identity. The identity follows from the tangent addition formula with the angles in the principal quadrant. Scaling down the certified integer prefix gives an error below one last unit at scale $10^{32}$.

\section{Executable certificate}
Run \texttt{python3 anc/check\_triangle.py} with assertions enabled. The code uses only the Python standard library. The finite grid comparison and the three analytic error estimates jointly certify the signs.
\begin{lstlisting}
from fractions import Fraction as F
from math import factorial
def atan(d,m):
    return sum(F((-1)**j,(2*j+1)*d**(2*j+1)) for j in range(m))
p=314159265358979323846264338327950288419716939937510
assert p < 10**50*(16*atan(5,80)-4*atan(239,81))
assert p+1 > 10**50*(16*atan(5,81)-4*atan(239,80))
assert F(24**121,factorial(121)) < F(2,10**34)
M=131072
A=10**14
B=10**32
pi=p//10**18
def series(x,step):
    s=a=B
    for j in range(1,121,step):
        a=(-a*x)//(B*j) if step==1 else (-a*x*x)//(B*B*j*(j+1))
        s+=a
    return s
C=[series(2*pi*i//M,2) for i in range(M//2+1)]
C+=C[-2:0:-1]
L=[]
for h in range(-4,5):
    for k in range(-4,5):
        d=h*h+k*k+h*k
        if k>0 or (k==0 and h>0):
            if d<=16: L.append((h,k,d))
            else: assert d>=19
print(len(L),sum(F(h*h,4**d) for h,k,d in L))
assert sum(F(abs(h)+abs(k),4**d) for h,k,d in L)<F(6,5)
R=M//2
# Rational bounds for the analytic allowances in the text.
assert len(L)==30
for j in (0,1):
    assert sum(F(v[j]**2,4**v[2]) for v in L)==F(84124969,134217728)
assert 1415**4 > 4*1000**4
tail=F(40,4**19)+F(20*1415,999*4**19)
assert tail < F(249,10**12)
assert p+1 < 31416*10**46
quad=4*(2*F(31416,10000))**2*F(627,1000)/(16*R**2)
assert quad < F(145,10**11)
assert tail+quad+F(16,10**14) < F(17,10**10)
# q < 1/4 follows from a lower Taylor sum for exp(x).
x=2*F(p,10**50)**2*F(71266462,10**9)
assert sum(x**i/factorial(i) for i in range(8)) > 4
assert 2*F(p+1,10**50)**2*16*F(71266463,10**9)<24
assert 2*F(31416,10000)*F(6,5)+R*F(16,10**14)<8
def rnd(x):
    return (x+B//2)//B
for t in (71266462,71266463):
    W={}
    for d in set(d for h,k,d in L):
        w=series(2*pi*pi*d*t//(B*10**9),1)
        W[d]=[rnd(w*c*A//B) for c in C]
    layers={}
    size=1
    weights=[B]*5
    while size<=R:
        layers[size]=[(h,k,W[d],rnd(weights[abs(h)]*weights[k])) for h,k,d in L]
        weights=[rnd(w*C[(j*size)%M]) for j,w in enumerate(weights)]
        size*=2
    def visit(i,j,s):
        z=0
        for h,k,v,w in layers[s]:
            z+=v[(h*i+k*j)&(M-1)]*w
        if s==1 or abs(z)>8*A*B*s//R:
            return abs(z)*s*s
        a=s//2
        return sum(visit(i+x,j+y,a) for x in (-a,a) for y in (-a,a))
    S=visit(R,R,R)
    delta=F(S,A*B*R*R)-F(1,4)
    print(t,S,float(delta))
    assert (1 if t==71266462 else -1)*delta>F(175,10**11)
\end{lstlisting}

\chapter{Exact arithmetic for finite label sets}\label{cellcode}
\section{A finite algorithm}
The cell problem can be solved directly over the rationals when the data and proposal probabilities are rational. In general first choose a basis of $V$ consisting of lattice vectors. Fix a covector $\xi$ in those coordinates. Extend $\lambda$ subject to $B^\top\lambda=\xi$ by rational elimination. Keep its remaining degrees of freedom as columns of the least squares matrix, together with the potential differences. Orthogonal projection can be computed by normal equations after deleting dependent columns. The residual is unique even if the minimizing parameters are not. Polarization on coordinate vectors and their pairwise sums gives all matrix entries.

For the complete tables in Chapter~\ref{transport} the equivariance argument permits setting $\lambda=A$. The code below exploits this simplification. It uses the test whose upper-left $2\times2$ block is
\[
 A=\begin{pmatrix}1&-1\\-1&1\end{pmatrix}
\]
with zeros elsewhere. Its squared Frobenius norm is four. Divide the minimized energy by four to recover $D$. A further division by four gives the coefficient for one free cell if the surviving block has size $2\times2$.

\section{The anchored equations}
For a list of triples $(u,v,d)$ the objective without proposal factor is
\[
 \sum_{(u,v,d)}(d+f_v-f_u)^2 .
\]
Put $G$ equal to the graph Laplacian with multiplicity. Each nonloop edge adds one to its two diagonal entries and minus one to the two cross entries. For the right hand side add $d$ at $u$ and $-d$ at $v$. A loop makes no contribution to this system but adds $d^2$ to the value. Fix the last coordinate of $f$ at zero. Delete its equation and variable, retaining the right hand side.

Connectedness gives a positive definite reduced matrix. Indeed a zero-energy vector has equal values along every edge and the anchor sets this constant to zero. For a singleton graph the reduced matrix is empty. After solving, compute the currents from scratch, including the anchor. The check of zero divergence at every vertex proves optimality by orthogonality to every potential difference. The value reported by the code divides by the number of labels before multiplying by $p$.

\section{Enumerating unit margins}
With $b$ extra unit rows and $b$ extra unit columns, enumerate their respective locations. In the intersection block a specified row and column must agree on the presence of their common unit. The Boolean test in the code is necessary and sufficient for this consistency. The remaining entries on $H$ are determined. Every possible label has a unique such description. For a separate count let $l$ be the number of intersection units. Then
\[
 |Y|=\sum_{l=0}^b {b\choose l}^2 l!\,(MN)^{b-l}.
\]
Choose the paired rows and columns, match them bijectively, then assign each remaining unit independently to a free index on the opposite side. Thus $b=2$, $M=N=2$ gives $16+16+2=34$ labels.

For each unsigned rectangle choose the orientation with positive northwest and southeast cells. At each label retain the type when its bounded increment produces another label. This counts every undirected edge once, including parallel types arising from different rectangles. A rectangle with zero bounded increment occurs once per label. No feasibility test on a particular filling of the free block is appropriate here. Those coordinates have already been eliminated through the common-interior argument.

\section{Two tables with identical limiting intervals}
Consider four rows and four columns with equal margin lists on the two sides. Set $h_L=\lfloor\sqrt L\rfloor$. The first two rows and columns have margins $L,L$ in both examples. The other margins are indicated in the first column.
\begin{center}
\begin{tabular}{lrrr}
\toprule
Extra margins&Labels&$D$&Speed of $X_{11}/L$\\\midrule
$1,1$&34&$33/646$&$33/2584$\\
$1,h_L$&10&$23/304$&$23/1216$\\
\bottomrule
\end{tabular}
\end{center}
Both limiting intervals have length one in the free cell and each has signed proposal probability $1/144$. Their leading times are $2584H(\eps)/33$ and $1216H(\eps)/23$. The difference therefore persists without changing the total number of proposals available. In the second example the diverging margin is counted among the free margins, even though it disappears under scaling.

\section{Executable calculation}
The following program checks the strip formula up to 32 layers, four sizes with zero and one extra margin per side, and the two interval examples. Run \texttt{python3 anc/check\_cells.py} with assertions enabled. The anchor check uses exact equality of fractions.
\begin{lstlisting}
"""Exact strip and table cell minima. Run with Python 3."""
from fractions import Fraction as F
from itertools import combinations, product

def solve(a):
    n = len(a)
    for i in range(n):
        k = next(j for j in range(i, n) if a[j][i])
        a[i], a[k] = a[k], a[i]
        d = a[i][i]
        a[i] = [v/d for v in a[i]]
        for j in range(n):
            if j == i or not a[j][i]:
                continue
            q = a[j][i]
            a[j] = [x-q*y for x,y in zip(a[j], a[i])]
    return [row[-1] for row in a]

def minimum(n, edges):
    # Each triple is one oriented representative.
    mat = [[F(0) for j in range(n+1)] for i in range(n)]
    for u,v,d in edges:
        if u == v:
            continue
        mat[u][u] += 1
        mat[v][v] += 1
        mat[u][v] -= 1
        mat[v][u] -= 1
        mat[u][-1] += d
        mat[v][-1] -= d
    f = solve([row[:-2] + row[-1:] for row in mat[:-1]]) + [F(0)]
    flux = [F(0)]*n
    value = F(0)
    for u,v,d in edges:
        q = d + f[v] - f[u]
        flux[u] += q
        flux[v] -= q
        value += q*q
    assert not any(flux)
    return value/n

def strip(h):
    edges = [(a,a,1) for a in range(h)]
    for a in range(h-1):
        edges.extend([(a,a+1,0), (a,a+1,-1)])
    return minimum(h,edges)/12

def table(M,N,b):
    # M,N free margins and b unit margins on each side
    R,S = M+b,N+b
    H = [(i,j) for i in range(R) for j in range(S)
         if i >= M or j >= N]
    states = {}
    for rows in product(range(S),repeat=b):
        for cols in product(range(R),repeat=b):
            if any((rows[i-M] == j) != (cols[j-N] == i)
                   for i in range(M,R) for j in range(N,S)):
                continue
            y = tuple(int(rows[i-M] == j if i >= M
                          else cols[j-N] == i) for i,j in H)
            states[y] = len(states)
    edges = []
    for i,k in combinations(range(R),2):
        for j,l in combinations(range(S),2):
            g = {(i,j):1,(k,l):1,(i,l):-1,(k,j):-1}
            d = sum(g.get((a,c),0)*(-1)**(a+c)
                    for a,c in product(range(2),repeat=2))
            for y,u in states.items():
                z = tuple(v+g.get(h,0) for v,h in zip(y,H))
                if z in states:
                    edges.append((u,states[z],d))
    p = F(1,R*(R-1)*S*(S-1))
    return len(states),p*minimum(len(states),edges)/4

if __name__ == "__main__":
    for h in range(1,33):
        assert strip(h) == F(3*h-1,24*h)
    for M,N in [(2,2),(2,3),(3,3),(3,4)]:
        K = M*N
        assert table(M,N,0) == (1,F(1,(M-1)*(N-1)))
        p = F(1,(M+1)*M*(N+1)*N)
        assert table(M,N,1) == (K+1,p*K*(2*K+5)/(2*K+1))
    for args in [(2,3,1),(3,4,1),(3,3,1),(2,2,2)]:
        h,D = table(*args)
        print(args,h,D,D/4)
    assert table(2,2,2)[1]/4 == F(33,2584)
    assert table(3,3,1)[1]/4 == F(23,1216)
\end{lstlisting}

\chapter{Dependencies and scope}\label{depend}
\section{Proof routes}
The following routes separate the estimates needed for a limit at fixed dimension from those used for a subsequent dimension limit.

\begin{center}
\begin{tikzpicture}[y=.81cm,node distance=6mm, every node/.style={draw=sea,rounded corners=2pt,align=center,inner sep=5pt,font=\small}]
\node (a) at (0,0) {Fixed moves and connected fibers};
\node (b) at (-2.7,-1.35) {Metric and volume\\Chs.~\ref{old10}--\ref{old13}};
\node (c) at (2.7,-1.35) {Coordinates and labels\\Chs.~\ref{structure}--\ref{columns}};
\node (d) at (-2.7,-2.8) {Gaussian bounds\\Ch.~\ref{old17}};
\node (e) at (2.7,-2.8) {Cell minimum\\Chs.~\ref{correct}--\ref{flux}};
\node (f) at (2.7,-4.3) {Compact forms\\Chs.~\ref{compact}--\ref{energy}};
\node (g) at (0,-5.8) {Semigroup and kernel\\Chs.~\ref{resolvent}--\ref{heat}};
\node (h) at (-2.7,-7.3) {Paths\\Ch.~\ref{paths}};
\node (i) at (2.7,-7.3) {Spectrum and inversion\\Chs.~\ref{spectra}--\ref{precision}};
\foreach \x/\y in {a/b,a/c,b/d,c/e,e/f,b/f,d/g,f/g,g/h,g/i}
\draw[->,thick,navy] (\x)--(\y);
\end{tikzpicture}
\end{center}

Theorem A ends with the closed-walk lower bound. Its proof uses the local replacement estimate to obtain coercivity. The matrix classification itself requires no heat-kernel theorem. In particular it can be used to compare quadratic forms before their probabilistic interpretation has been established.

Theorem B uses the analytic part of the diagram twice. Compactness for bounded energies follows from local Poincar\'e estimates. Uniform convergence for point starts needs additional regularity. The Gaussian estimates supply a coupling at scales small compared with $L$ and smoothing at times comparable to $L^2$. These steps use no spectral information about the particular polygon. For fixed levels the proof can stop after strict crossing. For arbitrarily small levels the first positive eigenvalue is needed.

Theorem C uses the kernel for convergence from the boundary and the compact form argument for multiplicities. The moment estimate in Chapter~\ref{paths} concerns paths on a fixed bounded time interval. The large-time estimate for the kernel has a different origin, the positive minorization at one fixed scaled time.

\section{A checklist for applying the results}
First identify the probability space. An ordered list, its unlabelled count vector and an orbit under relabeling may have different uniform distributions. The table calculations assume uniform count vectors. The label constructions in the connectivity proofs supply paths and feasible witnesses. Drawing those labels uniformly would generally weight tables according to the number of lists representing them.

Next choose the scale and translation. Compute the limit in the real kernel and verify approximation by integer points. For affine right hand sides Chapter~\ref{period} supplies shifts. For general offsets Chapter~\ref{structure} gives the geometry once Hausdorff convergence has been verified. A changing center can translate a body without changing its time. A changing span requires separate coordinate maps.

Then compute maxima, retaining the joint projection on bounded coordinates. For example, with one bounded row and column, the two independent choices of locations are available only away from their common intersection. The central configuration must be added separately. Counting the marginal supports independently would give an incorrect energy. Determine the cell matrix and check its metric by testing one linear coordinate. A factor of two from the sign convention and a factor of four from the $2\times2$ chart have different origins.

Finally specify the requested conclusion. For a common limit body with proportional forms take the inverse speed ratio. For a single numerical threshold a heat calculation is needed. For a next term one needs a convergence rate that is small relative to that term. The strip proof provides such a rate by estimating a residual in dual energy norm. Its cancellation uses the end geometry of a rectangle and has not been established here for arbitrary incomplete columns.

\section{What depends on dimension}
All constants in the graph argument may depend on $A$ and the move list. They are uniform over the right hand sides being considered. The square analysis from Chapter~\ref{ch:brown} to Chapter~\ref{ch:finish} works on a continuous family with increasing dimension and supplies an independent dimension estimate. Chapters~\ref{ch:paths}--\ref{ch:profile} verify the lattice clock directly at fixed size. Their constants may depend on $k$. None of the fixed-matrix assertions alone implies the increasing-square threshold.

For the obstruction at $L=k$ only counting and stationarity are needed. The proof works for extra margins of unequal sizes with common total $B$ on the two sides. It gives a lower bound without an upper estimate on the same joint scale. The two-limit conclusion and the diagonal lower bound therefore answer different asymptotic questions.

\clearpage
\section{Formal verification in Lean}\label{sec:lean}

In the namespace \texttt{ReflectedFiber.Main}, the proofs
\texttt{theoremA}, \texttt{theoremB} and \texttt{theoremC} correspond to the three main results of Chapters~4 and~6. The declaration \texttt{mainTheorem} proves their joint statement, \texttt{ReflectedFiber.MainTheorem}.

\para{Hypotheses.}
The matrix and moves are fixed. The scales are positive integers tending to infinity. Each fiber is finite, nonempty and connected. The translated, rescaled fibers converge in Hausdorff distance to a compact set with at least two points. The proof supplies a subsequence with the bounded-coordinate data of Theorem~A. All three conclusions hold on any such subsequence.

\para{Quantifiers.}
Theorem~A gives the effective matrix. For every such matrix, Theorem~B gives the heat kernel and proves both limits. In particular, given $0<\varepsilon_0<1$ and a relative error tolerance, one index suffices for all $0<\varepsilon\le\varepsilon_0$. Theorem~C covers paths from converging initial points, including vertices, eigenvalues with multiplicity, and projection kernels for isolated clusters.

\para{Verification.}
Run \texttt{lean/scripts/check.sh main} at the root of the \href{https://github.com/satoof2/reflected-diffusion-integer-fibers}{companion repository}. The proof uses Lean~4.36.0, mathlib and the Gaussian bounds from the FiberMix library accompanying \cite{fib}. The audit permits only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} as axiom dependencies.

\para{Scope.}
The repository lists further results of Chapter~6 separately. The main check covers A, B and C. Model-specific estimates and the numerical enclosure in Appendix~B require separate arguments.

\backmatter

\end{document}